\documentclass[10pt,a4paper]{article}
\newcommand{\runtitle}{Quantum addition and parallel Toffoli gates}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,mathtools,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor,fancyhdr,needspace}
\definecolor{Ink}{RGB}{25,49,65}
\definecolor{Link}{RGB}{0,69,166}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{CutBlue}{RGB}{29,77,125}
\definecolor{RuleGray}{gray}{0.40}
\tikzset{
   paper diagram/.style={font=\small,text=Ink,line width=.55pt,>=Stealth},
   map/.style={-{Stealth[length=1.7mm,width=1.25mm]},draw=CutBlue,line width=.7pt},
   partition/.style={line width=.8pt,draw=Ink},
   old cut/.style={draw=RuleGray,densely dashed,line width=.7pt}
}
\usepackage{aliascnt}
\usepackage[colorlinks=true,linkcolor=Link,citecolor=Link,urlcolor=Link,bookmarksnumbered=true]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\fancypagestyle{firstpage}{%
  \fancyhf{}%
  \fancyfoot[L]{\footnotesize
    \textit{School of Mathematical Sciences, University of Science and Technology of China, Hefei, China}\\
    \href{mailto:liuxizhi@ustc.edu.cn}{\texttt{liuxizhi@ustc.edu.cn}}}%
  \fancyfoot[R]{\small\color{Ink}\thepage}%
}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{4mm}
    {\Large\bfseries\@title\par}
    \vspace{2.5mm}
    {\large\@author\par}
    \vspace{2mm}
  \end{center}}
\makeatother

\newtheorem{theorem}{Theorem}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newcommand{\one}{\mathbf 1}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\cG}{\mathcal G}
\newcommand{\B}{\mathcal B}
\newcommand{\hh}{\mathsf H}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\F}{\mathbb F_2}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\E}{\mathbb E}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\br}[2]{\langle #1\mid #2\rangle}
\newcommand{\CC}{\mathrm{CCZ}}
\newcommand{\axref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cE}{\mathcal E}

\hypersetup{pdftitle={Optimal T-gate complexity of quantum addition and parallel Toffoli gates},pdfauthor={Xizhi Liu},
  pdfsubject={MSC 2020: 68Q12 (primary), 81P65, 81P47, 81P17 (secondary)},
  pdfkeywords={T-gate complexity, Toffoli gates, quantum addition, CCZ states, stabilizer operations, strong converse}}
\title{Optimal $T$-gate complexity of quantum addition and parallel Toffoli gates}
\author{Xizhi Liu}
\date{}
\begin{document}
\maketitle
\thispagestyle{firstpage}

\begin{abstract}
We prove that $k$ disjoint Toffoli gates and in-place addition modulo $2^{k+1}$ each require exactly $4k$ uses of $T$ under adaptive stabilizer operations without catalysts. At every per-run budget the two tasks have the same optimal entanglement fidelity, equal to one minus the infimum of the half diamond error. With $4k-D$ uses of $T$, this fidelity is $\exp(-\Theta(D))$ uniformly for $1\le D\le4k$. Thus a fixed half diamond error below one permits only a bounded total saving. The connection between the two tasks comes from a reversible change of coordinates that extracts $k$ independent controlled-controlled-$Z$ (CCZ) states from the Choi state of the adder. Even with $4k-D$ arbitrary single-qubit product inputs, the conditional fidelity of preparing these states is at most $\exp(-\Omega(D))$ for every positive acceptance probability. In any exact protocol using at most $4k$ inputs, almost every complete successful history converts disjoint quartets of $T$ states, up to local Cliffords, into individual CCZ states. The dimension of a Pauli orbit gives the exact lower bound. Its spectral weights give the strong converse.
\end{abstract}

\section{Introduction}\label{sec:intro}

A Toffoli gate can be implemented with four $T$ gates, Pauli measurements and Clifford corrections~\cite{HC,Jones}. Can several Toffoli gates share part of this cost? Gidney raised this question in the context of quantum addition~\cite[Discussion]{Gidney}. Even for disjoint triples, the circuit may couple the registers and choose subsequent gates according to the outcomes of joint measurements.

For the in-place adder $A_n\ket{x,y}=\ket{x,x+y\bmod 2^n}$, four $T$ gates per carry suffice~\cite{Gidney}. The carries form a chain, each depending on the preceding one. We show that for every budget of $T$ gates, addition has exactly the same optimal accuracy as $n-1$ disjoint Toffoli gates.

\paragraph{Model and error.}
We allow stabilizer ancillas, Clifford gates, adaptive Pauli measurements, randomness and discards, with no catalyst. A budget $t$ caps the number of uses of $T=\operatorname{diag}(1,e^{i\pi/4})$ on \emph{each execution}. Over trace-preserving circuits let $F_t(U)$ denote the supremum of the entanglement fidelity to $U$ and $\varepsilon_t(U)$ the infimum of the half diamond error. The former tests the ideal output on halves of Bell pairs. The latter measures the worst-case error on the entire register, allowing a reference system.

\Needspace{7\baselineskip}
\begin{theorem}[Circuit cost and accuracy]\label{th:circuit}
For $k\ge1$, let $U=\mathrm{Toffoli}^{\otimes k}$ and $V=A_{k+1}$. Both have exact $T$-gate complexity $4k$. For all integers $t\ge0$,
\[
 F_t(U)=F_t(V)=1-\varepsilon_t(U)=1-\varepsilon_t(V).
\]
For every integer $1\le D\le4k$,
\[
 F_{4k-D}(U)=F_{4k-D}(V)=\exp(-\Theta(D)),
\]
with absolute constants independent of $k$ and $D$.
\end{theorem}

For an individual circuit the half diamond error can exceed the entanglement infidelity. \Cref{th:circuit} identifies their infima. At fixed half diamond error $\varepsilon<1$, the total saving is $O(\ln(1/(1-\varepsilon)))$, independently of $k$. In fact, an error strictly below $3/800$ requires all $4k$ gates (\cref{cor:smallgap}). For $k=1$ the least error on saving one gate is $\sin^2(\pi/8)$ (\cref{prop:oneT}).

The exponential estimate gives a \emph{strong converse}. Whenever $D\to\infty$, the optimal global error tends to one, even if $D/k\to0$.

\subsection{CCZ preparation and equality at the optimal cost}

Write $\CC\ket{xyz}=(-1)^{xyz}\ket{xyz}$ and put
\[
 h\coloneqq\ket T=T\ket+=\frac{\ket0+e^{i\pi/4}\ket1}{\sqrt2},
 \qquad C_1\coloneqq\CC\ket{+++},\qquad C_k\coloneqq C_1^{\otimes k}.
\]
A $T$ gate prepares $h$ from $\ket+$, and gate injection recovers the gate from $h$. The same correspondence holds between a Toffoli gate and $C_1$. For the adder, the Choi state makes the input bits and their sum available at the same time. The three bits at position $i$ have parity equal to the incoming carry $c_i$. After a reversible linear change of coordinates, each successive difference of carries is the product of two fresh bits. These products give $n-1$ independent CCZ states (\cref{fig:add}).

\Cref{th:channel} identifies the common fidelity in \cref{th:circuit} with the optimal deterministic fidelity of preparing $C_k$ from $t$ copies of $h$. The identity holds also for joint circuits on disjoint adders and Toffoli gates and for a second budget of CCZ gates.

\paragraph{Postselection.}
For the lower bound we allow an arbitrary state at each request for a resource qubit. Its choice may depend on the classical record, and conditional on that record the fresh qubit must be in product with the current registers. We call these \emph{single-qubit product inputs}. A run may be rejected. We impose the same per-run cap and require only that the acceptance probability $p_{\rm acc}$ be positive. Every accepting run terminates after finitely many steps, with no uniform length bound required. The conditional squared fidelity $F=\langle C_k|\rho_{\rm acc}|C_k\rangle$ is the probability that the accepted output passes all $k$ tests for $C_1$.

\begin{theorem}[Preparation with postselection]\label{th:main}
Let $k\ge1$. Preparing $C_k$ exactly with positive probability requires at least $4k$ single-qubit product inputs. With $4k$ copies of $h$ it is possible with certainty. For $0\le t<4k$ put $D=4k-t$. For every such protocol using at most $t$ inputs per run and every acceptance event of positive probability,
\[
               F\le\exp\!\left(-\max\left\{2^{-26}D,\frac{D^2}{180k}\right\}\right).
\]
\end{theorem}

Omitting $\lceil D/4\rceil$ triples and returning $\ket{+++}$ on each gives $F=(9/16)^{\lceil D/4\rceil}$ since $\br{+++}{C_1}=3/4$. Hence the optimal $-\ln F$ has order $D$ in both models. For $F\ge f>0$ we get
\begin{equation}\label{eq:fixederror}
                  t\ge 4k-\min\{2^{26}\ln(1/f),\sqrt{180k\ln(1/f)}\}.
\end{equation}

\paragraph{Equality at the exact cost.}
Our construction measures one parity per quartet of inputs. To describe what all optimal protocols share, fix the classical choices, resolve stabilizer ancillas into pure components and record every outcome, measuring discarded wires in the computational basis. This \emph{complete history} gives a linear map $K_{\rm raw}$ from resource to output wires. Its input code is the support of $K_{\rm raw}^\dagger K_{\rm raw}$ (\cref{sec:transversal}).

\Needspace{7\baselineskip}
\begin{theorem}[Rigidity at equality]\label{th:exactrig}
Suppose a protocol with a cap of $4k$ single-qubit product inputs prepares $C_k$ exactly with positive probability. Almost surely on acceptance, hence on every complete accepting history of positive probability, all $4k$ inputs are used and each is pure and Clifford-equivalent to $h$. After local Cliffords sending them to $h$ and a permutation, the input code has one check $\pm Z^{\otimes4}$ on each of $k$ disjoint quartets. Up to a scalar the history map is the tensor product of the parity projections followed by separate four-to-three Clifford decoders, one per output triple.

Conversely every choice of signs admits such decoders. For fixed normalized inputs and signs any two successful Clifford decoders on a quartet differ on its code by an output Clifford fixing the ray of $C_1$.
\end{theorem}

A circuit may couple different quartets, and the partition itself can depend on the record. Conditional on the classical choices, each complete successful record has probability at most $2^{-k}$ (\cref{cor:historyweight}). For an exact circuit we can apply the theorem to the state preparation obtained from its Choi state.

\paragraph{A cap and a mean budget.}
The per-run cap in \cref{th:circuit} matters even when the saving is a vanishing fraction of the cost. Consider two ways to save $4s$ gates on average in a layer of $k$ Toffoli gates, where $1\le s\le k$ (\cref{fig:budgets}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper diagram,
  work/.style={draw=CutBlue,fill=CutBlue!11,minimum width=6.5mm,minimum height=5.6mm,inner sep=0pt},
  idle/.style={draw=RuleGray,densely dashed,minimum width=6.5mm,minimum height=5.6mm,inner sep=0pt},
  heading/.style={font=\small\bfseries,text=Ink}]
  \node[heading] at (0,0) {(a) Mean cost $16$};
  \node[heading] at (7.25,0) {(b) Cost at most $16$ per run};
  \foreach \j in {0,...,5}{
    \node[work] at ({.76*(\j-2.5)},-.78) {$U$};
    \node[idle] at ({.76*(\j-2.5)},-1.54) {$I$};
  }
  \node[anchor=east] at (-2.38,-.78) {$2/3$};
  \node[anchor=east] at (-2.38,-1.54) {$1/3$};
  \node[anchor=west] at (2.39,-.78) {$24\,T$};
  \node[anchor=west] at (2.39,-1.54) {$0\,T$};
  \foreach \j/\a/\b in {0/work/idle,1/idle/work,2/work/work,3/work/idle,4/idle/work,5/work/work}{
    \ifnum\j=1 \def\ga{I}\else\ifnum\j=4 \def\ga{I}\else\def\ga{U}\fi\fi
    \ifnum\j=0 \def\gb{I}\else\ifnum\j=3 \def\gb{I}\else\def\gb{U}\fi\fi
    \node[\a] at ({7.25+.76*(\j-2.5)},-.78) {$\ga$};
    \node[\b] at ({7.25+.76*(\j-2.5)},-1.54) {$\gb$};
  }
  \foreach \y in {-.78,-1.54}{
    \node[anchor=east] at (4.87,\y) {$1/15$};
    \node[anchor=west] at (9.64,\y) {$16\,T$};
  }
  \draw[RuleGray!55] (3.62,.21) -- (3.62,-2.83);
  \node at (0,-2.22) {Error on one triple $=1/3$};
  \node at (7.25,-2.22) {Error on one triple $=1/3$};
  \node[text=CutBlue] at (0,-2.70) {Global error $=1/3$};
  \node[text=CutBlue] at (7.25,-2.70) {Global error $=1$};
\end{tikzpicture}
\caption{Two strategies for six disjoint Toffoli gates, each saving eight $T$ gates on average. Each row gives a possible circuit and its probability. Here $U$ denotes a single Toffoli gate and $I$ its omission. Panel (b) shows two of fifteen equally likely choices. All errors are half diamond errors.}
\label{fig:budgets}
\end{figure}

Omit the whole layer with probability $s/k$ and otherwise implement it exactly. Convexity bounds the global error by $s/k$, and the input $\ket{110}^{\otimes k}$ attains this bound. Each triple has the same error.

Now omit a uniformly random set of $s$ gates on every run. Each triple still has error $s/k$. On the same input, every possible output is orthogonal to the ideal output $\ket{111}^{\otimes k}$, so the global error is one. The entanglement fidelity is $(9/16)^s$ since Toffoli has trace six in dimension eight.

For $s=\lfloor k^{1/3}\rfloor$ the first strategy has global error tending to zero. Under the cap $4k-4s$ even the best global error tends to one. We determine the optimal error at a mean budget for $k\ge3\,000$ in \cref{cor:meanchannel}.

\subsection{Comparison with earlier bounds}
For exact deterministic preparation from copies of $h$, the first two bounds in \cref{tab:bounds} leave a gap linear in $k$. At $k=3$ the second bound already rounds up to twelve. At $k=4$ both bounds still allow fifteen $T$ gates.

\begin{table}[!htb]
\centering
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}llcl@{}}
\toprule
Method & Inputs & Requirement & Lower bound on $t$\\
\midrule
Stabilizer extent~\cite{BCHK,BBC} & Copies of $h$ & $p_{\rm acc}=F=1$ & $\dfrac{\log(16/9)}{\log(\sec^2(\pi/8))}\,k\simeq 3.63356k$\\[5pt]
R\'enyi entropy $M_2$~\cite{LB,Maz,Zhu} & Copies of $h$ & $p_{\rm acc}=F=1$ & $\dfrac{\log(32/11)}{\log(4/3)}\,k\simeq 3.71188k$\\[3pt]
\midrule
\Cref{th:main} & Any product & $p_{\rm acc}>0,\ F=1$ & $4k$\\
\Cref{th:main} & Any product & $p_{\rm acc}>0,\ F\ge f$ & $4k-O_f(1)$\\
\bottomrule
\end{tabular*}
\caption{Preparing $k$ CCZ states with at most $t$ resource qubits per execution and no catalyst. Here $p_{\rm acc}$ is the acceptance probability, $F$ is the fidelity conditional on acceptance and $0<f<1$ is fixed.}
\label{tab:bounds}
\end{table}

For the second bound, $2^{-M_2(\psi)}=2^{-n}\sum_P|\langle\psi|P|\psi\rangle|^4$ over phase-free Paulis on $n$ qubits is $3/4$ for $h$ and $11/32$ for $C_1$ by \cref{sec:transversal}. Apply additivity and deterministic pure-state monotonicity~\cite[Theorem~1]{LB}. Zhu et al.~\cite[Theorem~15]{Zhu} also treat approximate adaptive synthesis.

\paragraph{Rare outcomes.}
For $t$ copies of $h$, the bound of~\cite[Theorem~13, Eq.~(73)]{Seddon} and the stabilizer fidelity of $C_k$~\cite{BBC} give
\[
        p_{\rm acc}F\le\sec^{2t}(\pi/8)(9/16)^k.
\]
This can be stronger for small $t$ and large $p_{\rm acc}$, but becomes trivial near $4k$ (\cref{cor:mixedbudget}). Even at small $t$, dividing by $p_{\rm acc}$ loses all information when acceptance is sufficiently rare. The bound on $F$ in \cref{th:main} holds uniformly in $p_{\rm acc}$.

For general bounds on deterministic and probabilistic conversions see~\cite[Eq.~(131)]{RT} and~\cite{Regula}, respectively. Two related problems impose different requirements on the protocol. Rizzo and Leone~\cite{RL} use a fixed protocol for copies of an unknown pure nonstabilizer qubit. In their study of approximate stabilizer rank, Labib and Russo~\cite[Sec.~5.2]{LR} use the four-to-one conversion on a branch where the rescaled error does not increase.

\paragraph{Circuit restrictions and error criteria.}
Without Hadamards or intermediate measurements and with clean ancillas, the $6k+1$ construction for disjoint CCZ gates~\cite{CH} is optimal~\cite{Maz}. In the adaptive model, Liu et al.~\cite[Theorem~8]{Liu} obtain bounds of order $k$ for maximum and mean costs at fixed half diamond error below $1/4$ per triple. As \cref{fig:budgets} illustrates, local accuracy alone cannot force a cost of $4k-O(1)$. The dependence on $k$ here is specific to a collection of gates. A single Toffoli gate with arbitrarily many controls admits a randomized implementation with $O(\log(1/\varepsilon))$ uses of $T$ at diamond error $\varepsilon$~\cite{GKZ}.

For the adder we also determine the exact CCZ cost $n-1$ (\cref{cor:register}). Gidney's lower bound~\cite{GidneyNote} assumed equiprobable nondeterministic Pauli outcomes~\cite[Sec.~6.2, footnote~5, and App.~A.6]{BCHK}. Removing this assumption answers Beverland, Campbell, Howard and Kliuchnikov~\cite[Sec.~7, question~3]{BCHK}.

\Needspace{10\baselineskip}
\subsection{Where the fourth input enters}

A nonzero history projects onto a stabilizer code and maps it isometrically, up to scale, onto an output code. With $r$ input checks and $d$ output checks, the codes have $t-r=3k-d$ free qubits. Exact preparation forces $d=0$ because no nonidentity Pauli fixes $C_k$. This accounts for $3k$ inputs. The other $k$ will be forced by checks that cross a suitable cut.

\paragraph{The space available on a cut.}
Fix a pure product input on an exact history. Divide the wires into $A,B$. Hold the factors on $B$ fixed and vary those on $A$. The resulting output subspace contains every translate of the actual output by a logical Pauli implementable on $A$. Let $M$ be the binary space of these logical labels, $m=\dim M$, and let $c$ count the independent input checks crossing the cut. The input code bounds the dimension of the available subspace by $2^{q_A}$, where $2q_A=m+c$.

\Cref{th:balancedcut} chooses a cut so that on any $j$ target triples at least $2j$ coordinates are independent and at most $3j$ independent labels are confined there. On this cut, basis exchange and finite differences give the lower bound on the orbit dimension below. Exact preparation gives the upper bound.
\[
 2^{(m+k)/2}\le R(M)\coloneqq\dim\operatorname{span}\{P_v C_k:v\in M\}\le 2^{(m+c)/2}.
\]
Hence $r\ge c\ge k$. In fact \cref{th:orbit} gives the exact minimum. At equality, moving one wire at a time determines the quartets (\cref{sec:quartets}).

\paragraph{From dimension to weight.}
A large orbit can still put almost all its weight in a few directions. Average the projectors onto $P_v C_k$ to form $\tau_M$. The largest $2^{q_A}$ eigenvalues give the most weight the available subspace could capture (\cref{fig:orbit-intro}). Write $H_0=\log_2\operatorname{rank}$, $H_1$ for the von Neumann entropy in bits, and $H_p$ for the R\'enyi entropy of order $p>1$. The excess over the logarithm of the available dimension is determined by a common quantity $\Delta_p(M)$.
\[
 \Delta_p(M)\coloneqq 2H_p(\tau_M)-m-k,
 \qquad
 H_p(\tau_M)-q_A=\tfrac12\big(k-c+\Delta_p(M)\big).
\]
At order zero, $H_0(\tau_M)=\log_2 R(M)$. At order $p>1$, a positive excess over $q_A$ bounds the captured weight by H\"older's inequality. At order one, near equality constrains the structure of $M$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[paper diagram,
  head/.style={font=\small\bfseries},
  flow/.style={draw=CutBlue,line width=.65pt,-{Stealth[length=1.45mm]}}]
 \node[head] at (0,2.51) {Last two bits};
 \node[head] at (2.05,2.51) {Weight};
 \node[head] at (4.4,2.51) {Signs of $X_1,Z_2$};
 \node[head,anchor=west] at (6.11,2.51) {Eigenvalues of $\tau_M$};
 \foreach \yy/\bits in {1.93/00,1.38/01,.65/10,-.08/11}{
   \node at (0,\yy) {$\bits$};
   \node at (2.05,\yy) {$1/4$};
 }
 \draw[flow] (2.52,1.93) -- (3.65,1.69);
 \draw[flow] (2.52,1.38) -- (3.65,1.62);
 \draw[flow] (2.52,.65) -- (3.65,.65);
 \draw[flow] (2.52,-.08) -- (3.65,-.08);
 \foreach \yy/\sg in {1.655/{++},.65/{+-},-.08/{--}}{
   \node at (4.40,\yy) {$\sg$};
   \draw[flow] (5.15,\yy) -- (5.98,\yy);
 }
 \foreach \yy/\ww/\val/\clr in {1.655/3.60/{1/2}/CutBlue!72,.65/1.80/{1/4}/CutBlue!72,-.08/1.80/{1/4}/RuleGray!18}{
   \draw[draw=Ink,fill=\clr] (6.17,\yy-.18) rectangle (6.17+\ww,\yy+.18);
   \node[anchor=west] at (6.25+\ww,\yy) {$\val$};
 }
 \draw[CutBlue,decorate,decoration={brace,amplitude=3.2pt}] (10.84,1.91)--(10.84,.4);
 \node[text=CutBlue,align=center] at (12.05,1.155) {Top two\\$3/4$};
\end{tikzpicture}
\caption{The orbit of one CCZ state under $X_1,Z_2$ spans three dimensions. The best two-dimensional subspace captures three quarters of its weight. Each value of the last two bits gives a component of squared norm $1/4$. Averaging over the orbit preserves coherence within each joint eigenspace. For last bits $u,v$ the signs are $(-1)^{uv}$ and $(-1)^u$, respectively (\cref{sec:orbit}). Thus $00$ and $01$ together give one eigenvalue $1/2$.}
\label{fig:orbit-intro}
\end{figure}

For approximation, adjoin $d$ zero wires before making the cut. If $t=4k-D$ and $d<D/8$, the radical of $M$ (the labels in $M$ commuting with all of $M$) satisfies
$\dim\rad M\le c\le r=k-D+d$.
This lets us prove $\Delta_p(M)\ge0$ for $1<p\le(1-2^{-24})^{-1}$ (\cref{th:renyi}). The history fidelity is then at most $2^{-(1-1/p)(k-c)/2}$. If $d\ge D/8$, the output checks alone give exponential decay (\cref{sec:mixed}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[paper diagram,
  block/.style={align=center,text width=43mm,inner sep=2.6pt,minimum height=10mm,draw=CutBlue!53,rounded corners=2pt,fill=CutBlue!4},
  result/.style={align=center,text width=43mm,inner sep=2.6pt,minimum height=9mm,draw=CutBlue,rounded corners=2pt,fill=CutBlue!10},
  arrow/.style={-{Stealth[length=1.45mm]},draw=CutBlue,line width=.65pt}]
  \node[block] (tasks) at (0,0) {Disjoint Toffoli gates\\or in-place addition};
  \node[block] (prep) at (5.28,0) {Prepare $C_k$\\(\cref{th:channel})};
  \node[block] (cut) at (10.56,0) {Choose a cut and form\\the orbit (\cref{th:balancedcut})};
  \draw[arrow] (tasks)--(prep);
  \draw[arrow] (prep)--(cut);
  \node[block] (rank) at (0,-1.91) {\textbf{Dimension} \quad $H_0$\\\Cref{th:orbit}};
  \node[block] (mass) at (5.28,-1.91) {\textbf{Spectral mass} \quad $H_p$\\\Cref{th:renyi}, $p>1$};
  \node[block] (stability) at (10.56,-1.91) {\textbf{Stability} \quad $H_1$\\\Cref{th:rigidity}};
  \draw[draw=CutBlue,line width=.65pt] (cut.south)--(10.56,-.96)--(0,-.96);
  \foreach \x/\n in {0/rank,5.28/mass,10.56/stability}{
    \draw[arrow] (\x,-.96)--(\n.north);
  }
  \node[result] (exact) at (0,-3.42) {Exact cost $4k$\\and rigidity (\cref{sec:quartets})};
  \node[result] (decay) at (5.28,-3.42) {Strong converse\\$F\le \exp(-\Omega(D))$};
  \node[result] (one) at (10.56,-3.42) {One missing input\\$F\le1-3/800$};
  \draw[arrow] (rank)--(exact);
  \draw[arrow] (mass)--(decay);
  \draw[arrow] (stability)--(one);
\end{tikzpicture}
\caption{Three uses of a single Pauli orbit. The dimension bound detects the exact cost. The two entropy arguments share the single-triple estimate of \cref{lem:local}. The stability argument gives the stronger numerical gap used for the mean cost in \cref{sec:gap}.}
\label{fig:proofmap}
\end{figure}

\Cref{sec:channels,sec:cuts} give the exact cost, and \cref{sec:quartets} recovers the quartets by tracing equality in the dimension bound (\cref{fig:proofmap}). For the strong converse one can go directly from \cref{sec:cuts} to \cref{sec:mixed}, where we deduce the circuit bounds from the two entropy estimates in \cref{th:renyi}.

In \cref{sec:direct} we prove those estimates by exposing the triples in a random order and measuring the rank of the coupling between them. Both use \cref{lem:local}, proved in \cref{sec:rowproof} with the single-triple calculations of Appendix~\ref{sec:localforms}. The sharper bound for one missing input in \cref{sec:rigidity} leads to the mean-cost formula in \cref{sec:gap}.

\Needspace{10\baselineskip}

\section{From quantum addition to CCZ states}\label{sec:channels}

To compare the two tasks, we first feed each circuit half of a maximally entangled state. In dimension $d$ write $\ket\Phi=d^{-1/2}\sum_x\ket{x,x}$, $\ket{J_U}=(I\otimes U)\ket\Phi$ and $\mathcal U(\rho)=U\rho U^\dagger$. For a trace-preserving channel $\mathcal M$ the two measures of accuracy are
\[
 F_{\rm e}(\mathcal M,U)=\langle J_U|(\operatorname{id}\otimes\mathcal M)(\ket\Phi\langle\Phi|)|J_U\rangle,
 \qquad \varepsilon_\diamond(\mathcal M,U)=\tfrac12\|\mathcal M-\mathcal U\|_\diamond .
\]
A budget of at most $t$ uses of $T$ and $q$ of $\CC$ per run is equivalent to supplying $h^{\otimes t}\otimes C_q$. The gates prepare the resources from plus states. Conversely apply CNOTs from data to resource wires and measure the latter in the computational basis~\cite{GC}. For $h$ the maps are proportional to $T,T^\dagger$ and $S=\operatorname{diag}(1,i)$ corrects the latter. For $C_1$ outcome $s$ gives phase $(-1)^{f(x+s)}$ on $\ket x$, where $f(x)=x_1x_2x_3$. The correction is Clifford since $f(x+s)+f(x)$ has degree at most two. Hadamards on the target turn CCZ into Toffoli.

\subsection{The exact operational correspondence}
Let $U$ be a tensor product of $b$ Toffoli gates and adders of widths $n_i$, all on disjoint registers, and set $k=b+\sum_i(n_i-1)$. We allow joint circuits on all these registers. Write $P_k(t,q)$ for the supremal deterministic squared fidelity of preparing $C_k$ at the stated budgets, and put $P_0(t,q)=1$, with $C_0$ the empty product. Deterministic preparation allows measurements and mixed outputs, with all outcomes accepted.

\Needspace{5\baselineskip}
\begin{theorem}[One preparation problem for both circuit tasks]\label{th:channel}
Let $t,q\ge0$ be integers. For the above unitary $U$, with the same budgets in all three optimizations,
\begin{equation}\label{eq:channel}
 \sup_{\mathcal M} F_{\rm e}(\mathcal M,U)
 =1-\inf_{\mathcal M}\tfrac12\|\mathcal M-\mathcal U\|_\diamond
 =P_k(t,q).
\end{equation}
\end{theorem}

\begin{proof}
With $U$ and the budgets fixed, we prove
\[
  1-\inf_{\mathcal M}\varepsilon_\diamond(\mathcal M,U)
  \le \sup_{\mathcal M} F_{\rm e}(\mathcal M,U)
  \le P_k(t,q)
  \le 1-\inf_{\mathcal M}\varepsilon_\diamond(\mathcal M,U).
\]
\emph{Bell test.}
On the Bell input the projector onto $\ket{J_U}$ accepts the ideal output with certainty and the actual output with probability $F_{\rm e}$. Hence $1-F_{\rm e}\le\varepsilon_\diamond$ for each circuit.

\emph{Extracting the resource from the Choi state.}
We can recover $C_k$ from $\ket{J_U}$ by a Clifford and discards. Applying the same operation to the actual output can only increase fidelity. For Toffoli, pass to the CCZ Choi state and clear the reference with CNOTs, leaving $C_1$.

For the $n$-bit adder, Gidney extracted a single phase gate on $n+1$ qubits~\cite{GidneyNote}. We keep all $n-1$ changes of carry. In the new coordinates each change is the product of two fresh independent bits (\cref{fig:add}).

After applying $A_n$ to halves of $2n$ Bell pairs, clear the redundant copy of $x$ with CNOTs. This leaves the uniform superposition of $(x,y,z)$ with $z=x+y\bmod 2^n$. Starting at the least significant bit, replace $z_i$ by the incoming carry $c_i=x_i\oplus y_i\oplus z_i$. Retain $c_0$ as a coordinate and replace the remaining coordinates by
\[
 a_i=x_i\oplus c_i,\quad b_i=y_i\oplus c_i\quad(0\le i<n),\qquad
 d_i=c_i\oplus c_{i+1}\quad(0\le i<n-1).
\]
This linear change is reversible on the whole space since $c_0$ and the $d_i$ recover every carry. On the support of the Choi state we have $c_0=0$, and the majority identity gives $c_{i+1}=c_i\oplus a_ib_i$, so $d_i=a_ib_i$. This relation is triangular. Every pair $a,b$ determines the carries successively starting from $c_0=0$ and hence determines a unique $x,y$. Thus all $a,b$ occur once.

Apart from the cleared wires and $c_0$, the state therefore consists of $n-1$ copies of $\frac12\sum_{a,b}\ket{a,b,ab}$ and two plus states. A Hadamard on each product bit $ab$ converts its triple to $C_1$.
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[paper diagram,
  carry/.style={inner sep=2pt},
  triple/.style={draw=CutBlue,line width=.6pt,fill=CutBlue!5,
                 minimum width=2.72cm,minimum height=.68cm,inner sep=1.8pt}]
  \node[carry] (c0) at (0,0) {$c_0=0$};
  \foreach \i in {1,2,3}{
    \node[carry] (c\i) at (3.44*\i,0) {$c_{\i}$};
  }
  \foreach \i/\j in {0/1,1/2,2/3}{
    \draw[map] (c\i) -- node[above=1pt] {$(x_{\i},y_{\i})$} (c\j);
  }
  \node[carry] (last) at (13.45,0) {$z_3$};
  \draw[map] (c3) -- node[above=1pt] {$(x_3,y_3)$} (last);
  \node[fill=white,inner xsep=8pt,text=Ink] (change) at (6.87,-.64)
       {Reversible linear change of Choi coordinates};
  \draw[RuleGray!72,line width=.4pt] (-.22,-.64) -- (change.west)
                          (change.east) -- (13.89,-.64);
  \foreach \i in {0,1,2}{
    \begin{scope}[xshift={(1.72+3.44*\i)*1cm}]
      \node[triple] (ab\i) at (0,-1.42)
                      {$(a_{\i},b_{\i},a_{\i} b_{\i})$};
      \node[text=CutBlue] (cc\i) at (0,-2.89) {$C_1$};
      \draw[map] (ab\i.south) -- node[right=1pt] {$H_{d_{\i}}$} (cc\i);
    \end{scope}
  }
  \foreach \x in {3.44,6.88,10.32} {
    \node at (\x,-2.89) {$\otimes$};
  }
  \node at (12.07,-1.42) {$(a_3,b_3)$ and five zeros};
  \node at (12.07,-2.89) {$\ket{+}^{\otimes 2}\ket{0}^{\otimes 5}$};
  \draw[map] (12.07,-1.76) -- (12.07,-2.50);
\end{tikzpicture}
\caption{Four-bit addition. The carries form a chain in the depicted circuit. The transformed Choi state factors. Each box gives one copy of $\frac12\sum_{a,b}\ket{a,b,ab}$. A Hadamard on its last qubit produces $C_1$. The five zeros are $c_0$ and the cleared copy of $x$.}
\label{fig:add}
\end{figure}

\emph{Turning state fidelity into worst-case accuracy.}
The ideal resource $C_k$ supplies one triple per Toffoli or carry. Compute $c_1,\ldots,c_{n-1}$ on fresh wires. Write $y_{n-1}\gets y_{n-1}\oplus x_{n-1}\oplus c_{n-1}$. Work downwards. Before overwriting $y_i$ we still have both parities $a_i,b_i$ available by CNOTs. Adding $c_i$ to $c_{i+1}$ leaves $a_ib_i$ on the carry wire, which we measure in the $X$ basis. A minus outcome adds the sign $(-1)^{a_i b_i}$, cancelled by a CZ on the two parities. Now write $y_i\gets y_i\oplus x_i\oplus c_i$. This works coherently on superpositions~\cite{Gidney}.

Now suppose a feasible preparation has squared fidelity $f$ to $C_k$. On each triple average over the group generated by the commuting Cliffords $\CC X_i\CC=X_i\mathrm{CZ}_{jl}$ for $\{i,j,l\}=\{1,2,3\}$. Their joint eigenbasis is $\{Z^a C_1\colon a\in\F^3\}$. This dephasing preserves the diagonal, giving weight $f$ to the ideal resource. Injection and the carry circuit therefore implement $f\mathcal U+(1-f)\mathcal N$ for some channel $\mathcal N$. The half diamond error is at most $1-f$, proving the last inequality by taking the supremum over preparations, even if no optimizer exists.
\end{proof}
\subsection{A complete measurement history}\label{sec:transversal}
It remains to bound the fidelity of preparing $C_k$. A bound for a single accepting history suffices, provided it holds uniformly over the choices made along that history. Conditioning on acceptance merely reweights the histories.

Fix a complete terminating history $\gamma$ as in \cref{sec:intro}. Given the record, fresh inputs and ancillas are in product with the current registers, so we may supply them at the start. Pad unused slots by zeros measured in the computational basis. Write $K_{\rm raw}$ for the resulting map from $t$ to $3k$ qubits. Every nonzero such map projects onto a stabilizer code and, up to scale, maps it isometrically onto another. See~\cite[Theorem~5.3]{BCHK} and~\cite[Theorem~4]{HHG} for related normal forms.

Recall the stabilizer formalism~\cite{Gott}. Pauli labels $(x,z)\in\F^{2n}$ represent $X^xZ^z$ up to phase. Orthogonality for $x\cdot z'+x'\cdot z$ means commutation and defines all label complements. A space $W\le W^\perp$ is isotropic. For Hermitian representatives $P_v$, $P_0=I$, we have $\rho=2^{-n}\sum_v\tr(\rho P_v)P_v$.

A stabilizer code fixes $r$ independent commuting signed Paulis to $+1$. Its projector averages their $2^r$ products and hence has rank $2^{n-r}$. A Clifford, a unitary normalizing the Paulis, can send the checks to single-wire $Z$'s. Indeed pair the first label with a dual partner orthogonal to the rest and recurse in the pair's complement to obtain a symplectic basis. Acting on the common positive eigenvector of the commuting half, the partners generate an orthonormal basis of sign patterns. Each flips its own bit, so the basis change is Clifford.

If $K_{\rm raw}\ne0$, applying the history to halves of Bell pairs gives a stabilizer vector proportional to $\sum_x\ket x\otimes K_{\rm raw}\ket x$. Indeed a nondeterministic Pauli measurement replaces one anticommuting generator by the signed outcome after multiplying it into the other anticommuting generators. Measured computational wires factor out. Only checks confined to one side survive partial trace, so $(K_{\rm raw}^\dagger K_{\rm raw})^{\mathsf T}$ and $K_{\rm raw}K_{\rm raw}^\dagger$ are proportional to code projectors. Transposition only changes Pauli signs. Normalizing gives a partial isometry $K$ between codes with $r,d$ checks and the same number of free qubits,
\begin{equation}\label{eq:freedim}
                   \ell=t-r=3k-d.
\end{equation}

For Clifford decoders $D_{\rm in},D_{\rm out}$ we therefore have
\[
 D_{\rm out}K D_{\rm in}^\dagger
       =(\ket0^{\otimes d}\otimes I_\ell)\,V\,
         (\langle 0|^{\otimes r}\otimes I_\ell)
\]
with $V$ unitary on $\ell$ qubits. Applying $\overline{D_{\rm in}}\otimes D_{\rm out}$ to the vectorization and removing zeros leaves the stabilizer vector of $V$ with maximally mixed marginals after normalization. Its $2\ell$-dimensional check space projects bijectively to either side since no nonzero check is local. Each reference Pauli $P$ thus has a partner $Q$ satisfying $QVP^{\mathsf T}=V$, so $V$ is Clifford.

\emph{Conditioning on success.} For $\chi$ pure with $K\chi\ne0$ write $F_K(\chi)$ or $F_K$ for the squared fidelity of $K\chi/\|K\chi\|$ to $C_k$. For fixed classical choices let $w_{\gamma,i}$ be the product of the mixing probabilities for pure components $\chi_{\gamma,i}$ of the successive inputs on path $\gamma$. Put $p_{\gamma,i}=w_{\gamma,i}\|K_{{\rm raw},\gamma}\chi_{\gamma,i}\|^2$. Then
\[
 p_{\rm acc}=\E\sum_{\gamma,i}p_{\gamma,i},\qquad
 p_{\rm acc}F=\E\sum_{\gamma,i}p_{\gamma,i}F_{K_\gamma}(\chi_{\gamma,i}),
\]
summing over accepting paths and positive weights and averaging over classical choices. For unbounded lengths truncate and use monotone convergence. Dividing by $p_{\rm acc}>0$ gives the claimed posterior average, even for arbitrarily rare acceptance. At $F=1$ almost surely every component of positive posterior weight gives the target ray.

\emph{Pauli expectations of the target.} For one triple put $w_1(x,z)=|\langle C_1|P_{x,z}|C_1\rangle|^2$. At $x=0$ this is $\one_{\{z=0\}}$. Otherwise translation by $x$ changes the signs only at $v=(1,1,1)$ and $v+x$. Their Walsh contribution gives
\[
 w_1(x,z)=\left|\mathbf1_{z=0}-\tfrac14(-1)^{z\cdot v}(1+(-1)^{z\cdot x})\right|^2
 =\tfrac14\mathbf1_{z\cdot x=0}\qquad(x\ne0).
\] Expectations factor across triples, so every nonidentity Pauli has absolute expectation at most $1/2$.

\section{The exact cost of CCZ preparation}\label{sec:cuts}

No nonidentity Pauli fixes $C_k$. An exact history therefore has $d=0$ and $t=3k+r$ by~\eqref{eq:freedim}. To find the missing $k$ input checks we cut the inputs in two. We allow $d>0$ in the construction for later use in approximation.

\subsection{Logical Paulis on the two sides of a cut}\label{sec:purcut}
Let $S$ be the input check space, retaining signs for its projector $\Pi_S$. Adjoin $d$ wires on which $S$ acts trivially, giving $t+d=3k+r$ wires. Apply $D_{\rm in}$, then $V$ to the free wires, then $D_{\rm out}^\dagger$ using the added wires for output checks. The resulting Clifford $U$ maps the enlarged code to $r$ zero wires and the unrestricted logical register. Thus
\[
 \widetilde K\coloneqq(\langle0|^{\otimes r}\otimes I)U,\qquad
 \widetilde K^\dagger\widetilde K=\Pi_S,\qquad
 \widetilde K(\chi\otimes\ket0^{\otimes d})=K\chi .
\]
If a Hermitian Pauli $P$ commutes with $S$, $UPU^\dagger$ acts by $Z$'s or identities on check wires and a Pauli $Q$ on logical wires. Hence $\widetilde KP=\pm Q\widetilde K$. The induced surjection $S^\perp\to\bigoplus_{j=1}^k H_j$ has kernel $S$ and preserves the pairing, where $H_j=\F^3\oplus\F^3$ labels triple $j$.

Cut the enlarged physical input into $A,B$. Write $H_A$ for the labels supported on $A$. For a space $W$ distinguish $W[A]=W\cap H_A$, whose elements vanish off $A$, from $W|_A$, the projection of all of $W$ onto $A$. Let $L_A,L_B$ be the logical images of $S^\perp[A],S^\perp[B]$. Put $a=\dim S[A]$, $b=\dim S[B]$ and $c=c_A=r-a-b$, the number of independent crossing checks. Projection $S|_A$ has dimension $r-b$, the rank of the commutation constraints on $A$. Subtracting also the kernel dimension $a$ gives
\begin{equation}\label{eq:cutdim}
 \dim L_A=2(|A|-a)-c,\qquad \dim L_B=2(|B|-b)-c,\qquad L_B=L_A^\perp .
\end{equation}
Indeed opposite sides commute and the dimensions sum to $6k$~\cite[Theorem~1]{YC}.

A logical label realizable on both sides gives a check by multiplying its two representatives. Specifically, take $v\in\rad L_A=L_A\cap L_B$ with representatives $x,y$ on the two sides. The class of $x+y\in S$ modulo $S[A]\oplus S[B]$ is independent of the choices. This linear map is injective since the zero class forces $x\in S[A]$. Thus
\begin{equation}\label{eq:radcut}
                  \dim\rad L_A=\dim\rad L_B\le c_A .
\end{equation}

This will give the radical bound needed in \cref{th:renyi}.

On the logical output use the same support and projection notation for sets $J\subseteq[k]$ of triples. The annihilator of $M|_J$ on $J$ is $M^\perp[J]$, so $\dim(M|_J)=6|J|-\dim M^\perp[J]$. Call a logical subspace $M$ \emph{balanced} if for every set $J$ of target triples,
\begin{equation}\label{eq:balance}
     \dim M[J]\le4|J|,\qquad \dim M^\perp[J]\le4|J|.
\end{equation}
We want $L_A$ to project onto at least $2|J|$ independent coordinates on each $J$, while at most $3|J|$ independent labels are confined to $J$.

\Needspace{7\baselineskip}
\begin{theorem}[An asymmetric cut for logical Pauli operators]\label{th:balancedcut}
Every nonzero history admits a cut $A,B$ of the enlarged system such that
\begin{equation}\label{eq:asymcut}
 \dim L_A[J]\le3|J|,\qquad \dim L_B[J]\le4|J|
                 \qquad(J\subseteq[k]).
\end{equation}
In particular $L_A$ is balanced and $\dim(L_A|_J)\ge2|J|$ for all $J$.
\end{theorem}
\begin{proof}
Start with $A=\varnothing$. While the second bound fails choose an inclusion-minimal violating $J$. Since an isotropic space on $J$ has dimension at most $3|J|$, two labels in $L_B[J]$ anticommute. Their representatives on $B$ anticommute at some wire $i$, spanning its two-dimensional label space. Move $i$ to $A$, giving $A',B'$ (\cref{fig:move}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram,
    freewire/.style={circle,draw=Ink,minimum size=4.3mm,inner sep=0pt,fill=white},
    moving/.style={freewire,draw=CutBlue,fill=CutBlue,minimum size=5.2mm,text=white}]
  \foreach \offset in {0,9.90}{
    \begin{scope}[xshift=\offset cm]
      \draw[old cut] (-.405,-.58) -- (-.405,1.15);
      \foreach \x in {-1.62,-.81,.81,1.62}{
        \node[freewire] at (\x,0) {};
      }
      \node[moving] at (0,0) {$i$};
    \end{scope}
  }
  \node at (-1.21,.78) {$A$};
  \node at (.81,.78) {$B$};
  \node at (0,-1.02) {$\dim L_B[J]>4|J|$};
  \draw[map] (2.02,.05) -- (2.81,.05);
  \begin{scope}[xshift=4.95cm]
    \node at (0,1.06) {Labels on $B$};
    \fill[CutBlue!10] (-.36,-.63) rectangle (.36,.65);
    \foreach \row/\sym in {.34/P,-.33/Q}{
       \node at (-1.07,\row) {$\sym$};
       \node[text=CutBlue] at (0,\row) {$\sym_i$};
       \node at (1.14,\row) {$\sym_{B'}$};
    }
    \node at (0,-1.02) {$P_iQ_i=-Q_iP_i$};
  \end{scope}
  \draw[map] (7.09,.05) -- (7.88,.05);
  \begin{scope}[xshift=9.90cm]
    \draw[partition] (.405,-.58) -- (.405,1.15);
    \node at (-1.06,.78) {$A'$};
    \node at (1.21,.78) {$B'$};
    \node at (0,-1.02) {$A'\cap B=\{i\}$};
  \end{scope}
\end{tikzpicture}
\caption{The old side $B$ and the new side $A'$ share only wire $i$. Their representatives pair through its two Pauli coordinates, so the pairing has rank at most two regardless of how many triples are involved.}
\label{fig:move}
\end{figure}

If the move breaks the first bound, choose a minimal violating $F$ on $A'$. If $I=F\cap J\ne\varnothing$, minimality gives
\[
 \dim(L_B[J]|_I)=\dim L_B[J]-\dim L_B[J\setminus I]\ge4|I|+1,\qquad
 \dim(L_{A'}[F]|_I)\ge3|I|+1.
\]
Only $I$ contributes to the pairing. By nondegeneracy its rank is at least $(4|I|+1)+(3|I|+1)-6|I|>2$, impossible since linear lifts to the two sides pair only at $i$.

Thus $F$ misses $J$. Each representative on $A'$ of a label in $L_{A'}[F]$ commutes with both chosen representatives, so vanishes at $i$. Hence $L_{A'}[F]\subseteq L_A[F]$, also impossible. The first bound persists and $|B|$ decreases at every step.
\end{proof}

\subsection{A sharp bound for Pauli orbits}\label{sec:orbit}

Fix a cut and write $M=L_A$, $q_A=|A|-a=(\dim M+c)/2$. Suppose the enlarged pure input has Schmidt rank at most $2^j$. Let $E$ be the support of its reduction to $B$. Then $\dim E\le 2^j$, and every translate of the input by a Pauli supported on $A$ lies in $\mathcal H_A\otimes E$. Its image belongs to
\[
 \mathcal W=\widetilde K(\mathcal H_A\otimes E),\qquad \dim \mathcal W\le 2^{q_A+j},
\]
since $\widetilde K$ first projects onto the common eigenspace of the $a$ local checks on $A$, of dimension $2^{q_A}$. Every $v\in M$ has a representative $P$ on $A$ preserving $\mathcal H_A\otimes E$. Thus $\widetilde KP=\pm P_v\widetilde K$ puts the whole orbit of the normalized output $\phi$ in $\mathcal W$. For exact preparation from a product input ($j=0$) this gives
\begin{equation}\label{eq:orbitupper}
 R(M)\le 2^{q_A}=2^{(\dim M+c)/2}.
\end{equation}
For approximation we use the \emph{same} subspace. Since $P_v\phi\in\mathcal W$, the projected weight of each target orbit vector is at least the fidelity,
\begin{equation}\label{eq:orbitproject}
 \|\Pi_{\mathcal W} P_v C_k\|^2\ge|\langle P_v\phi,P_v C_k\rangle|^2=F_K
                      \qquad(v\in M).
\end{equation}
We will average this in \cref{sec:reduced}. First we minimize the complex dimension $R(M)$ under the binary dimension constraints from \cref{th:balancedcut}.

\Needspace{8\baselineskip}
\begin{theorem}[Minimum dimension of a Pauli orbit]\label{th:orbit}
Let $2k\le m\le3k$. Among all $m$-dimensional spaces $M\le\bigoplus_{j=1}^k H_j$ satisfying
\begin{equation}\label{eq:orbitconditions}
       \dim M[J]\le3|J|,\qquad \dim(M|_J)\ge2|J|
                       \qquad(J\subseteq[k]),
\end{equation}
we have
\begin{equation}\label{eq:orbitminimum}
       \min_M R(M)=3^{3k-m}4^{m-2k}.
\end{equation}
\end{theorem}

For one triple $C_1=\tfrac12\sum_{u,v}Z_1^{uv}\ket+\ket{uv}$. The summands have signs $((-1)^{uv},(-1)^u,(-1)^v)$ under $X_1,Z_2,Z_3$. The first two signs distinguish three classes (\cref{fig:orbit-intro}). All three distinguish four. Each joint projector is a linear combination of the commuting Paulis, so these counts are the orbit ranks of $U_2=\langle X_1,Z_2\rangle$ and $U_3=\langle X_1,Z_2,Z_3\rangle$. Take $3k-m$ copies of $U_2$ and $m-2k$ of $U_3$ for equality, since orbit spans tensor.

For the lower bound the blocks may be correlated. We construct integer-valued combinations of rows with an odd minor, certifying independence over $\mathbb C$. In the matrix with columns $P_v C_k$, take $P_v=Z^zX^x$ and omit the common normalization. This choice changes only the column phases. Each row is a product over triples, restricted to $M$. Its factor for $w\in\F^3$ is
\[
 f_w(x,z)=(-1)^{z\cdot w+(x_1+w_1)(x_2+w_2)(x_3+w_3)}.
\]
For every permutation $(i,j,l)$ of $(1,2,3)$ we have
\begin{equation}\label{eq:orbderiv}
 \begin{aligned}
 f_0&\equiv1,\\
 (f_0-f_{e_i})/2 &\equiv z_i+x_jx_l,\\
 (f_0-f_{e_j}-f_{e_l}+f_{e_j+e_l})/2&\equiv x_i
 \end{aligned}
 \qquad\pmod 2 .
\end{equation}
The division by two precedes reduction modulo two. Since $(-1)^b=1-2b$ for a bit $b$, the last two rows take first and mixed second differences of the exponent. This recovers translations $x_i$ directly. To make the phase $z_i$ dominate its quadratic correction we need a basis in which $x_j,x_l$ involve phases only from later triples. We choose the basis in two steps. First we balance the numbers of coordinates among the blocks. Keeping these numbers fixed, we then maximize the number of translations. The second choice gives the required order.

\Needspace{8\baselineskip}
\begin{lemma}[Choosing coordinates in blocks]\label{lem:coordinates}
Let $W\le\bigoplus_{j=1}^k V_j$, where each $V_j$ is a finite-dimensional binary vector space with fixed coordinates. Let $0\le p\le q$ be integers. If
\[
 \dim W[J]\le q|J|,\qquad \dim(W|_J)\ge p|J|
                  \qquad(J\subseteq[k]),
\]
then the coordinate functionals restricted to $W$ contain a basis of $W^*$ with between $p$ and $q$ members from each block.
\end{lemma}
\begin{proof}
Choose a coordinate basis minimizing $\sum_j m_j^2$, where $m_j$ counts choices from block $j$. Draw $u\to v$ if a coordinate from $u$ uses a chosen coordinate from $v$ in its expansion. If $v$ is reachable from $u$ then $m_v\le m_u+1$.

Indeed take a shortest path $u=u_0,\ldots,u_s=v$ for $v\ne u$. For each edge choose a coordinate at the tail whose expansion uses a chosen coordinate at the head. Simultaneously replace each such head coordinate by its tail coordinate. The matrix on removed columns is lower triangular with unit diagonal since any entry above it gives a shortcut (\cref{fig:exchange}). Thus we have a basis, and only $m_u,m_v$ change by $+1,-1$. Minimality gives $2(m_u-m_v+1)\ge0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\begin{scope}[x=1.26cm]
\foreach \i in {0,...,3} {
  \node[draw=Ink,circle,inner sep=2.5pt,minimum size=7.5mm,fill=black!3] (a\i) at (\i,0) {$u_{\i}$};
}
\foreach \i/\j in {0/1,1/2,2/3} {\draw[map] (a\i) -- (a\j);}
\draw[map,RuleGray,densely dashed] (a0.north) to[bend left=38] node[midway,above]{shortcut} (a2.north);
\node[below=2pt,CutBlue] at (a0.south) {$+1$};
\node[below=2pt,CutBlue] at (a3.south) {$-1$};
\end{scope}
\begin{scope}[shift={(7.25,0)},x=.62cm,y=.48cm]
\foreach \i in {1,2,3}{
 \node at (\i,2) {$u_{\i}$};
 \pgfmathtruncatemacro{\prev}{\i-1}
 \node[anchor=east] at (.06,2-\i) {$u_{\prev}$};
 \foreach \j in {1,2,3}{
   \ifnum\j>\i \node[RuleGray] at (\j,2-\i) {$0$};\else
   \ifnum\j=\i \node[CutBlue] at (\j,2-\i) {$\mathbf{1}$};\else
   \node at (\j,2-\i) {$*$};\fi\fi
 }
}
\draw (.53,1.52)--(.37,1.52)--(.37,-1.52)--(.53,-1.52);
\draw (3.47,1.52)--(3.63,1.52)--(3.63,-1.52)--(3.47,-1.52);
\draw[RuleGray,densely dashed] (2,1) circle [radius=2.1mm];
\end{scope}
\end{tikzpicture}
\caption{A simultaneous exchange along a shortest path. Rows come from the tails of the three edges and removed columns from their heads. A one at the circled position would give the dashed shortcut. Only the two endpoints change their counts.}
\label{fig:exchange}
\end{figure}

If $m_u<p$, the set $J$ reachable from $u$ has $m_j\le p$ throughout, strictly at $u$. Its coordinates use only these basis elements, contradicting $\dim(W|_J)\ge p|J|$. If $m_v>q$, take the set $J$ reaching $v$. Now $m_j\ge q$ throughout, strictly at $v$. Coordinates outside $J$ use only chosen elements outside $J$, so $\dim W[J]=\dim W-\dim(W|_{J^c})=\sum_{j\in J}m_j>q|J|$.
\end{proof}
For $p=q=1$ we have $\dim W=k$ and the projection bound is Rado's independent transversal condition~\cite{Rado}.

\begin{proof}[Proof of the lower bound in \cref{th:orbit}]
Fix the counts $m_j\in\{2,3\}$ given by \cref{lem:coordinates} and choose a coordinate basis of $M^*$ maximizing the number of translations with these counts. Draw $u\to v$ when a translation from $u$ uses a chosen phase from $v$. A shortest directed cycle, possibly a loop, would allow a simultaneous exchange as in \cref{fig:exchange}. For each edge replace the phase at its head by a translation witnessing the edge at its tail. In the coordinates being removed, the witnesses form a permutation matrix. Indeed, any further nonzero entry would give a shorter directed cycle. The resulting basis preserves every $m_j$ and has more translations, a contradiction. Hence we can order the blocks topologically.

Choose in each block the constant or one chosen coordinate and multiply the corresponding row combinations of~\eqref{eq:orbderiv}. Expansion shows that each product is integer-valued and lies in the rational row span even on restriction to $M$. Identify $M$ with $\F^m$ in our basis. Modulo two, functions have unique multilinear forms by evaluation on subset indicators. Order squarefree monomials lexicographically ($1>0$), listing phases in block order before all translations.

The leading monomial is the product of the selected variables. Indeed consider the first selected phase replaced by its quadratic correction. All such corrections use phases only from later blocks. No earlier phase changes and the lost variable cannot reappear even after imposing $v^2=v$, since we use one factor per block. Thus distinct choices give distinct leading monomials. The products are therefore independent modulo two. A square minor using all these rows has odd determinant and remains nonsingular over $\mathbb C$, giving
\[
                 R(M)\ge\prod_j(1+m_j)=3^{3k-m}4^{m-2k}.\qedhere
\]
\end{proof}

\Needspace{9\baselineskip}
\subsection{Counting the checks}\label{sec:exact}
\begin{proof}[Proof of the exact assertions in \cref{th:circuit,th:main}]
Fix a successful history and pure component as in \cref{sec:transversal}. On \emph{any} cut from \cref{th:balancedcut}, $M=L_A$ satisfies~\eqref{eq:orbitconditions}. For $m=\dim M$, \eqref{eq:orbitupper} and \cref{th:orbit} give
\[
  2^{(m+c)/2}\ \ge\ R(M)\ \ge\
  3^{3k-m}4^{m-2k}
     =2^{(m+k)/2}(3/\sqrt8)^{3k-m}.
\]
Since $t=3k+r$ and $r=a+b+c$, taking logarithms gives
\begin{equation}\label{eq:slack}
           t-4k\ \ge\ a+b+(3k-m)\log_2(9/8)\ \ge\ 0.
\end{equation}
This proves necessity. Equality forces $a=b=0$ and $m=3k$. For example, if $k=2$ and $t=7$, then $r=1$. A local check would give $c=0<k$. For a crossing check $c=1$, so $m=2|A|-1$ is odd and $4\le m\le6$. Thus $m=5$, giving the contradiction $12\le R(M)\le8$.

\emph{Achievability by a parity measurement.} Measure $Z^{\otimes4}$ on $h^{\otimes4}$. Both outcomes have probability $1/2$. For odd parity apply $SX$ on the first wire, interchanging the parity spaces while $SXh=e^{i\pi/4}h$. Parametrize even strings by $(z,z\oplus x,z\oplus y,z\oplus x\oplus y)$. After $S^\dagger$ on wires two and three the exponent of $\zeta=e^{i\pi/4}$ is
\[
 z-(z\oplus x)-(z\oplus y)+(z\oplus x\oplus y)=-2xy+4xyz.
\]
An invertible linear change extracts $x,y,z$ and a zero. Given $x,y$, the $z$ qubit is $(-i)^{xy}H\ket{x\land y}$, where $x\land y$ is a single bit. Applying $H,S,H$ gives $C_1$. Repeat on disjoint quartets and use \cref{th:channel} for the circuit costs.
\end{proof}

We next trace equality in~\eqref{eq:slack}. Readers interested in approximation can proceed to \cref{sec:mixed}. There we revisit the seven-input example and ask how much weight lies outside the allowed subspace.

\Needspace{8\baselineskip}
\section{Rigidity at the exact cost}\label{sec:quartets}
\subsection{Recovering the quartets from one cut}
For a successful history and pure component at equality, \eqref{eq:slack} forces the use of all $4k$ inputs even before padding. By~\eqref{eq:slack} and~\eqref{eq:cutdim}, \emph{every} cut satisfying~\eqref{eq:asymcut} has
\begin{equation}\label{eq:exactcut}
        a=b=0,\quad c=k,\quad \dim L_A=3k,\quad |A|=|B|=2k.
\end{equation}
Choose one such cut and put $M=L_A$. We recover two wires on each side for every triple, then show that the four wires support a check. Since $a=0$ each label in $M$ has a unique representative on $A$. In $M^*$ let $E_i$ be spanned by the two physical coordinates on wire $i\in A$ and $F_j$ by the six logical coordinates on triple $j$. For $F(J)=\sum_{j\in J}F_j$ we have $\dim F(J)=3k-\dim M[J^c]\ge3|J|$.

Move $i$ to $B$. The new logical space $M'=L_{A\setminus\{i\}}$ is the common kernel of $E_i$. As $M'\le M$, the first bound of~\eqref{eq:asymcut} persists. The second must fail since $2k-1$ wires cannot satisfy~\eqref{eq:exactcut}. Thus for some nonempty $J$,
\[
 2|J|>\dim(M'|_J)=\dim F(J)-\dim(E_i\cap F(J))\ge3|J|-2.
\]
Indeed restriction to $M'$ kills exactly $E_i$. Hence $J=\{j\}$, $\dim F_j=3$ and $E_i$ is a plane in $F_j$. Assign wire $i$ to this triple (\cref{fig:remove}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram]
\begin{scope}
\node[anchor=east] at (0,.48) {$|J|=1$};
\node[anchor=east] at (0,-.6) {$|J|=2$};
\foreach \x in {0,1,2}{
  \draw[fill=CutBlue!12,draw=CutBlue] (.2+.43*\x,.26) rectangle ++(.4,.44);
}
\foreach \x in {0,...,5}{
  \draw[fill=CutBlue!12,draw=CutBlue] (.2+.43*\x,-.82) rectangle ++(.4,.44);
}
\foreach \y in {.48,-.6}{
  \foreach \x in {0,1}{
   \draw[Ink,line width=.9pt] (.25+.43*\x,\y-.16) -- ++(.3,.32);
  }
}
\node at (1.5,1.12) {projection before deletion};
\draw[map] (3.1,.48)--(3.9,.48);
\draw[map] (3.1,-.6)--(3.9,-.6);
\node at (4.92,.48) {$1<2$};
\node at (4.92,-.6) {$4=4$};
\node at (4.92,1.12) {after};
\draw[RuleGray] (6,-1.02)--(6,1.33);
\end{scope}
\begin{scope}[shift={(8.6,0)}]
\node at (-.88,1.12) {$A$};
\node at (.88,1.12) {$B$};
\draw[partition] (0,.94)--(0,-1);
\foreach \y/\j in {.48/1,-.6/2}{
  \draw[rounded corners=3pt,draw=CutBlue,fill=CutBlue!5] (-1.7,\y-.34) rectangle (1.7,\y+.34);
  \foreach \x in {-1.22,-.56,.56,1.22}{
    \draw[draw=Ink,fill=white] (\x,\y) circle (3.1pt);
  }
  \node[anchor=west] at (1.83,\y) {triple $\j$};
}
\draw[partition] (0,.94)--(0,-1);
\end{scope}
\end{tikzpicture}
\caption{Deleting a wire removes at most two dimensions. The bars start at the minimum $3|J|$ and show the largest possible loss. Only one triple can fall below $2|J|$. On the right, the two pairs assigned to each triple for $k=2$ give the support of one check.}
\label{fig:remove}
\end{figure}

The $E_i$ span $M^*$ since the physical coordinates separate representatives. Each assigned $F_j$ has dimension three, so we need all $k$ of them to span the $3k$-dimensional space $M^*$. Their sum is direct. In particular no plane $E_i$ can lie in two of them. The planes assigned to a given $F_j$ must span it, so each triple needs at least two wires. There are $2k$ wires on $A$, giving exactly two per triple.

Put $M_j=M|_{\{j\}}$. Since $\dim M_j=\dim F_j=3$, the inclusion $M\subseteq\bigoplus_j M_j$ is an equality of spaces of dimension $3k$. Since $E_i\le F_j$ on the assigned pair, representatives of $M_j$ are supported there, forming a hyperplane in its four-dimensional Pauli space. Now $L_B=\bigoplus_j M_j^\perp$ with complements in $H_j$. The reversed cut satisfies~\eqref{eq:asymcut}, so deletion on $B$ assigns another pair to each triple.

Each hyperplane has a radical line, its orthogonal complement. The generator uses both wires since otherwise one projection has rank at most one, contradicting $\dim E_i=2$. The pairing is preserved, so the two generators for triple $j$ represent the same nonzero label in $M_j\cap M_j^\perp$. Their sum is a check of weight four. These $k=r$ disjoint checks form a basis and are the only weight-four checks. Thus they determine the partition. Local Cliffords take each signed check to $+Z^{\otimes4}$.

\Needspace{9\baselineskip}
\subsection{The inputs and the decoder}
\begin{proof}[Completion of the proof of \cref{th:exactrig}]
\emph{Uniform input probabilities.} On a fixed quartet we have the normalized even part of a product. Each $Z_i$ commutes with the checks and is supported on one assigned pair, so acts on its triple. Modulo the check these four labels generate a three-dimensional isotropic space $W$. Both amplitudes on each input wire are nonzero since no nontrivial Pauli on $C_1$ has a deterministic outcome.

For an even string $s$ let $p_s$ be its projected probability. These are the probabilities of measuring three generators of $W$ on $C_1$. Expanding the joint projectors gives $1/8$ plus seven terms in $\{0,\pm1/16\}$. Also $p_s p_{\bar s}$ is constant by the product form, where $\bar s$ complements all bits. Thus
\[
         n_s=16p_s\in\mathbb Z_{>0},\qquad
         \sum_s n_s=16,\qquad n_s n_{\bar s}=D_0 .
\]
AM--GM gives $8\sqrt{D_0}\le16$. For $D_0=1,2$ every pair sums to less than four, and for $D_0=4$ equality forces uniformity. If $D_0=3$ every pair is $\{1,3\}$. With $s_0$ the number of nonzero labels in $W$ of nonzero expectation, character orthogonality gives
\[
 (1+s_0/4)/8=\sum_s p_s^2=4(1^2+3^2)/16^2=5/32 .
\]
This would give $s_0=1$. To rule it out, observe that the quadratic form $Q(x,z)=x\cdot z$ is linear on $W$ by isotropy. By \cref{sec:transversal}, $s_0$ is $|\ker(Q|_W)|$ (four or eight) minus the size of the translation kernel (a power of two).

The difference can be one only if the translation kernel has size three or seven, both impossible. Thus $D_0=4$ and all eight even strings are equally likely.

Let $r_i$ denote the input odds of one on wire $i$. Comparing each weight-two string with the all-zero string gives $r_i r_j=1$ for all distinct $i,j$. Hence all four odds equal one.

\emph{Fixing the phases.} Write the inputs as $(\ket0+e^{i\theta_i}\ket1)/\sqrt2$. For $i\ne j$ projection preserves the expectations of $XX,XY,YX,YY$ since multiplying by the check inserts $Z$'s of mean zero on both untouched wires. These expectations form the matrix
\[
         \begin{pmatrix}\cos\theta_i\\ \sin\theta_i\end{pmatrix}
         \begin{pmatrix}\cos\theta_j & \sin\theta_j\end{pmatrix}.
\]
Their squares sum to one and each modulus is at most $1/2$ since the logical images are nontrivial. Thus all moduli equal $1/2$. Row norms give $\cos^2\theta_i=\sin^2\theta_i=1/2$. Powers of $S$ now send every input to $h$ while preserving $Z$.

This also rules out mixed inputs. On a successful history the image of the support of the product state under $K$ is the target line, since the normalized output is pure. Fix successful pure components on all but one wire. If the remaining factor were mixed, its support would be the entire qubit space. At least one of $\ket0,\ket1$ on this wire would then have nonzero image, and that image would lie on the target line. This contradicts the pure case, since neither basis state is Clifford-equivalent to $h$.

\emph{Factoring the decoder.} The expectation of $X_iX_j$ has modulus $1/2$. Its logical image therefore acts on exactly one triple, for two nontrivial factors would give modulus at most $1/4$. This image anticommutes with the image of $Z_i$, so the triple must be the one assigned to the quartet. The argument applies even when $i$ and $j$ lie on opposite sides of the cut. The $Z_i$ and $X_iX_j$ generate the centralizer on this quartet since translations have even parity. Modulo the check their span has dimension six, filling the assigned triple's Pauli space.

Identify each code with three qubits by a Clifford decoder. Realize the remaining unitary's signed action on each triple by a local Clifford as in \cref{sec:transversal}. Dividing out their tensor product leaves a scalar by Pauli commutation. The history map vanishes off the code, proving factorization. The construction in \cref{sec:exact} allows either sign independently. Two successful decoders on the same code with fixed inputs differ by an output Clifford preserving the target ray.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}[History probability and Schmidt coefficients]\label{cor:historyweight}
Conditional on the classical choices, any one complete record giving exact preparation at cost $4k$ has probability at most $2^{-k}$.
In the coordinates of \cref{th:exactrig}, let $K$ be the normalized partial isometry on a complete successful history. The encoded target $\Omega=K^\dagger C_k$ is locally unitarily equivalent to $k$ copies of the four-qubit state $(\ket{0000}+\ket{1111})/\sqrt2$. Across a cut splitting $c$ quartets, either reduced state has $2^c$ nonzero eigenvalues, all equal to $2^{-c}$.
\end{corollary}
\begin{proof}
Projecting $h^{\otimes4}$ onto either parity has probability $1/2$ and gives $(h^{\otimes4}\pm(Zh)^{\otimes4})/\sqrt2$ after normalization. Since $K^\dagger K$ projects onto the code and $Kh^{\otimes4k}$ is proportional to $C_k$, these are the factors of $\Omega$ up to phase. Now $\br h{Zh}=0$, so each split quartet gives two equal Schmidt coefficients and one crossing check. The others give Schmidt rank one. Finally $\|K_{\rm raw}\|\le1$, so the record probability is at most the projection probability $2^{-k}$. The construction in \cref{sec:exact} attains this on each of its $2^k$ records and hence succeeds with certainty.
\end{proof}

\section{Approximate preparation and spectral mass}\label{sec:mixed}

In the exact case the subspace $\mathcal W$ contains every vector in the orbit. For an approximate output,~\eqref{eq:orbitproject} bounds the fidelity by the fraction of the orbit's weight in $\mathcal W$. The dimension available to $\mathcal W$ depends on the number of input checks. By~\eqref{eq:freedim}, increasing this number at fixed cost also increases the number of output checks. We first bound the overlap with the resulting output code.

\subsection{The loss from output checks}\label{sec:outputchecks}
Let $W$ be the space of output checks, of dimension $d$. Since $W[J]$ is isotropic, $\dim W[J]\le|J|$ on every wire set $J$. By \cref{lem:coordinates} with bounds $0,1$, a uniform label in $W$ therefore gives $d$ independent uniform bits on distinct wires.

Suppose $j_i$ selected bits lie on triple $i$. They all vanish with probability $2^{-j_i}$, and otherwise the absolute Pauli expectation there is at most $1/2$. The resulting bounds depend on disjoint sets of independent bits. Averaging the checks gives the output projector, so with $f(j)=(1+2^{-j})/2$,
\begin{equation}\label{eq:outputtest}
 F_K\le\langle C_k|KK^\dagger|C_k\rangle
 \le\prod_i f(j_i)\le(9/16)^{d/3}.
\end{equation}
Here $\log f$ is convex, so $f(j)\le f(3)^{j/3}$ for $0\le j\le3$. Even one check gives $F_K\le f(1)=3/4$.

\Needspace{5\baselineskip}
\begin{corollary}[An arbitrary joint resource register]\label{cor:register}
Suppose the resource is an arbitrary joint state on $m$ qubits, chosen to maximize the conditional squared fidelity to $C_k$. Write $(3k-m)_+=3a+b$ with $0\le b<3$, where $x_+=\max\{x,0\}$. The maximum, even allowing postselection, is
\[
                   (9/16)^a\,\frac{1+2^{-b}}{2}.
\]
In particular, with $q$ CCZ states and no $T$ states the deterministic optimum is
\begin{equation}\label{eq:cczonly}
                   P_k(0,q)=(9/16)^{(k-q)_+}.
\end{equation}
\end{corollary}
\begin{proof}
By~\eqref{eq:freedim}, $d\ge3a+b$. Since $f$ decreases and $\log f$ is convex, the product in~\eqref{eq:outputtest} is at most $f(3)^af(b)$. Indeed first reduce the sum to $3a+b$, then transfer a unit from the smaller of any two entries in $\{1,2\}$ to the larger, breaking ties arbitrarily.

Project $C_k$ onto $\ket+$ on all wires of $a$ triples and on $b$ wires of another if $b>0$. Every nonempty product of $X$'s on one triple has expectation $1/2$, so the squared projection norm is $f(3)^af(b)$. Supply the normalized remainder and append the plus states. This attains the bound deterministically. For $m=3q\le3k$ the remainder is $C_q$. For $q>k$ discard excess triples.
\end{proof}

The deterministic upper bound in~\eqref{eq:cczonly} also follows from the distillation bound of~\cite{Seddon} and product formulas of~\cite{BBC}. Here it holds on every history for arbitrary joint inputs on $3q$ wires. With \cref{th:channel} this gives the exact CCZ cost $n-1$ of $A_n$ for unrestricted Pauli outcome probabilities. At $m=3k$ a joint input can supply $C_k$ itself. Product inputs face an additional restriction across the cut.

\subsection{The spectrum of the Pauli orbit}\label{sec:reduced}
Let $\Lambda_q(\rho)$ be the sum of the largest $2^q$ eigenvalues of $\rho$ for an integer $q\ge0$, padding with zeros. It equals the maximum of $\tr(P\rho)$ over orthogonal projectors of rank at most $2^q$. Let $E_M$ retain the Pauli coefficients in $M$. By character orthogonality it averages conjugation by $M^\perp$. The orbit state is
\begin{equation}\label{eq:orbitstate}
 \tau_M\coloneqq\frac1{|M|}\sum_{v\in M}P_v|C_k\rangle\langle C_k|P_v^\dagger
      =E_{M^\perp}(|C_k\rangle\langle C_k|),\qquad
 \rk\tau_M=R(M).
\end{equation}
Its support is the orbit span. The average over $M$ retains precisely the coefficients in $M^\perp$. To interpolate in \cref{sec:direct} we will instead retain those in $M$. The following identity relates the two spectra.

\paragraph{Spectral duality.}
For a pure state $\psi$ on $N$ qubits put $\omega=\ket\psi\bra\psi$, $m=\dim M$, $R=2^NE_M(\omega)$ and $B=2^m E_{M^\perp}(\omega)$. Their Pauli supports are symplectically orthogonal, so $R,B$ commute. Pauli expansion gives $R\psi=\sum_{x\in M}P_x\psi\langle\psi,P_x^\dagger\psi\rangle=B\psi$. Hence in a joint eigenbasis $\psi$ is supported where the eigenvalues agree. For every function on their spectra,
\begin{equation}\label{eq:projectdual}
                         f(R)\psi=f(B)\psi .
\end{equation}
Every spectral projection $P$ of $R$ lies in the Pauli algebra of $M$, so $\tr(P\omega)=2^{-N}\tr(PR)$. Applying this and the analogous identity for $B$ to a level $\lambda>0$ gives
\[
  2^{-N}\lambda\,\mathrm{mult}_R(\lambda)
  =\|\one_{\{\lambda\}}(R)\psi\|^2
  =2^{-m}\lambda\,\mathrm{mult}_B(\lambda).
\]
Thus the positive levels agree, with multiplicities in fixed ratio.

Write $H_0(\rho)=\log_2\rk\rho$, let $H_1=S_{\rm vN}$ denote von Neumann entropy in bits, and put $H_p(\rho)=(1-p)^{-1}\log_2\tr\rho^p$ for $p>1$. The multiplicity formula gives $H_p(E_{M^\perp}(\omega))-H_p(E_M(\omega))=m-N$ in all three cases. For the target $C_k$ put $A_M=E_M(\ket{C_k}\bra{C_k})=\tau_{M^\perp}$. Thus
\begin{equation}\label{dual}
  H_p(\tau_M)=H_p(A_M)+m-3k,\qquad
  \Delta_p(M)=2H_p(\tau_M)-m-k=\Delta_p(M^\perp).
\end{equation}
For $g(M)\coloneqq 3k-H_1(A_M)$, increasing from zero to $3k$ under inclusion by Pauli averaging, this gives
\begin{equation}\label{eq:gdual}
 g(M)-g(M^\perp)=m-3k,\qquad \Delta_1(M)=2k-g(M)-g(M^\perp).
\end{equation}

\paragraph{The same spectrum on the physical wires.}
On a physical cut $A,B$ write $\Omega=\widetilde K^\dagger C_k$. Then $F_K$ is its squared overlap with the normalized projection of $\chi\otimes\ket0^{\otimes d}$ onto the input code. Each crossing check at most doubles Schmidt rank, as its projector is a sum of two product operators. Local checks cannot increase it. The largest Schmidt weights of $\Omega$ at this rank give exactly the orbit bound in~\eqref{eq:orbitproject}.

\Needspace{5\baselineskip}
\begin{proposition}[The orbit on a physical cut]\label{prop:physicalentropy}
Let $\rho_A,\rho_B$ be the two reductions of $\Omega$. Put $M=L_A$, $c=c_A$ and $q_A=|A|-a=(\dim M+c)/2$. For an integer $j\ge0$, if the input has Schmidt rank at most $2^j$ across the cut, then
\begin{equation}\label{eq:physicalmass}
 F_K\le \Lambda_{c+j}(\rho_A)=\Lambda_{q_A+j}(\tau_M).
\end{equation}
The equality of masses holds for all integers $j\ge0$. Moreover,
\begin{equation}\label{eq:physicalentropy}
 2\big(H_p(\rho_A)-c-j\big)=2\big(H_p(\tau_M)-q_A-j\big)
 = k-c-2j+\Delta_p(M)
\end{equation}
for $p=0$ or $p\ge1$. In particular we may take $j=0$ for product inputs.
\end{proposition}

\begin{proof}
Averaging~\eqref{eq:orbitproject} gives $F_K\le\tr(\Pi_{\mathcal W}\tau_M)\le\Lambda_{q_A+j}(\tau_M)$. To see why the same bound comes from the physical Schmidt rank allowance $2^{c+j}$, average $\ket\Omega\bra\Omega$ over all Paulis on $A$. This gives $I_A/2^{|A|}\otimes\rho_B$.

In the coordinates of $U$ a uniform Pauli on $A$ acts on $\ket0^{\otimes r}\otimes C_k$. The check bits flip according to its commutators with $S$. This map has rank $\dim(S|_A)=r-b$ and kernel $S^\perp[A]$. Conditional on any flip pattern the logical label is therefore uniform on a coset of $M$. The average consists of $2^{r-b}$ equally weighted Pauli conjugates of $\tau_M$ in orthogonal blocks.

Writing $\mu_s=I_{2^s}/2^s$ and $\sim$ for equality of nonzero spectra with multiplicities, we have $\rho_A\sim\rho_B$, so
\begin{equation}\label{eq:orbitcopies}
       \rho_A\otimes\mu_{|A|}\ \sim\ \tau_M\otimes\mu_{r-b}.
\end{equation}
Each eigenvalue splits into $2^s$ equal parts under tensoring with $\mu_s$. Summing the largest $2^{c+j+|A|}$ entries gives~\eqref{eq:physicalmass} since $c+|A|-(r-b)=q_A$. Taking entropies gives $H_p(\rho_A)-c=H_p(\tau_M)-q_A$, proving~\eqref{eq:physicalentropy} by~\eqref{dual}. At $p=1$, $j=0$ its right side is $3k-c-g(L_A)-g(L_B)$ by~\eqref{eq:gdual}. Also, using $2q_A=\dim M+c$,
\begin{equation}\label{eq:twirlentropy}
                 g(L_A)=|A|-a-S_{\rm vN}(\rho_A).\qedhere
\end{equation}
\end{proof}

In particular, the rank budget on the physical wires is $2^{c+j}$, whereas the corresponding orbit budget is $2^{q_A+j}$. \Cref{tab:states} records the three states used in passing from one bound to the other.

\begin{table}[!htb]
\centering
\caption{States associated with the cut $A,B$. Here $\omega_k=C_k C_k^\dagger$ and $M=L_A$.}
\label{tab:states}
\small
\begin{tabular}{@{}lp{.32\linewidth}p{.40\linewidth}@{}}
\toprule
State & Construction & Use in the proof\\
\midrule
$\rho_A$ & Trace out $B$ from $\Omega$. & Bound fidelity by Schmidt weights.\\[3pt]
$\tau_M=E_{M^\perp}(\omega_k)$ & Average over Paulis in $M$. & Estimate the mass of the orbit in a subspace of given dimension.\\[3pt]
$A_M=E_M(\omega_k)$ & Keep Pauli coefficients in $M$. & Interpolate, then recover $H_p(\tau_M)$ by~\eqref{dual}.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Two triples on seven inputs.}
In \cref{fig:mass} ($k=2,t=7$) encode the first triple by even parity as in \cref{sec:exact}. Across the $2+2$ split, the normalized even part of $h^{\otimes4}$ has two equal Schmidt weights, for even-even and odd-odd parities. The uncoded triple splits as $1+2$ with marginal $(I+X/2)/2$ of spectrum $(3/4,1/4)$. Thus $\rho_A$ has spectrum $(3/8,3/8,1/8,1/8)$ up to zeros. With $c=1$, $|A|=q_A=3$,~\eqref{eq:orbitcopies} splits each weight into four equal parts in $\tau_M$. Its rank is $16$ and its eight largest entries sum to $3/4$, bounding $F_K$ for product inputs. The rank bound $12$ in \cref{sec:exact} excludes exact preparation but gives no mass estimate.

A different encoding keeps the first triple exact and uses parity on three copies of $h$ and one free $\ket+$ for the second. It achieves $\cos^2(\pi/8)>3/4$ (\cref{prop:oneT}). A converse must therefore control the cut of \cref{th:balancedcut} for \emph{every} encoding.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[paper diagram,
    wire/.style={circle,draw=Ink,fill=white,inner sep=0pt,minimum size=5.2mm},
    first/.style={wire,draw=CutBlue,line width=.7pt,fill=CutBlue!7}]
  \node[anchor=east] at (-.53,1.70) {$Z_1 Z_2 Z_3 Z_4$};
  \node[anchor=east] at (-.53,.45) {Uncoded $C_1$};
  \draw[CutBlue,line width=.85pt] (0,1.70) -- (3.42,1.70);
  \foreach \x/\i in {0/1,1.14/2,2.28/3,3.42/4}{
    \node[first] at (\x,1.7) {$\i$};
  }
  \foreach \x/\i in {.57/5,2.28/6,3.42/7}{
    \node[wire] at (\x,.45) {$\i$};
  }
  \draw[old cut] (1.71,-.02) -- (1.71,2.32);
  \node at (.57,2.43) {$A$};
  \node at (2.85,2.43) {$B$};
  \node at (1.71,-.37) {One crossing check, $c_A=1$};
  \draw[RuleGray!60,line width=.38pt] (4.6,-.45) -- (4.6,2.64);
  \node[anchor=east] at (6.45,.86) {$\rho_A$};
  \foreach \x in {7.11,8.32}{
    \draw[draw=CutBlue,fill=CutBlue!75] (\x-.4,0) rectangle (\x+.4,1.50);
    \node at (\x,1.82) {$3/8$};
  }
  \foreach \x in {9.53,10.74}{
    \draw[draw=RuleGray,fill=black!10] (\x-.4,0) rectangle (\x+.4,.50);
    \node at (\x,.82) {$1/8$};
  }
  \draw[Ink] (6.45,0) -- (11.4,0);
  \draw[CutBlue,decorate,decoration={brace,amplitude=3pt}]
                       (6.66,2.10) -- (8.77,2.10);
  \node[text=CutBlue] at (7.715,2.51) {$\Lambda_1=3/4$};
  \node at (8.93,-.37) {Nonzero eigenvalues};
\end{tikzpicture}
\caption{The spectral bound for one encoding of two triples on seven wires. The crossing check allows a Schmidt rank of at most two from a product input. The two dark bars give the largest weight a rank-two approximation can capture. The bound $3/4$ applies only to this encoding.}
\label{fig:mass}
\end{figure}

\subsection{Two orders of the R\'enyi entropy}

The better exponent in \cref{th:main} depends on the deficit. When $D=o(\sqrt{k})$ the quadratic bound tends to one. The linear bound still gives a gap for $D=1$ and tends to zero whenever $D\to\infty$. The quadratic exponent is larger precisely when $D/k>180\cdot 2^{-26}$. We derive the two bounds from the same spectrum at different entropy orders.

All logarithms below are binary except $\ln$. Set $V=\F^3\oplus(\F^3)^*$, $\psi=C_1$, $\omega=\ket\psi\bra\psi$. For $M\le V^k$ write $m=\dim M$ and $\rad M=M\cap M^\perp$. With $p=p(u)=1/(1-u)$ for $0<u<1$, the Schatten norm of a density operator satisfies $\|\rho\|_p=2^{-uH_p(\rho)}$. On the cut in \cref{th:balancedcut} we will use the following estimate.

\Needspace{8\baselineskip}

\begin{theorem}[Two entropy bounds for a Pauli orbit]\label{th:renyi}
Let $M\le V^k$ have dimension $m$ and satisfy the orbit conditions~\eqref{eq:orbitconditions}. Then $H_p(\tau_M)\ge (m+k)/2-2uk$ for $0<u\le1/32$. If in addition
$\dim\rad M\le k$, then
\begin{equation}\label{direct}
                  H_p(\tau_M)\ge (m+k)/2\qquad (0<u\le 2^{-24}).
\end{equation}
\end{theorem}

The first estimate permits a loss of $2uk$. Optimizing the order of the entropy yields an exponent proportional to $D^2/k$. The second estimate lets us fix $u>0$ independently of $k$, so that the exponent is proportional to $D$ even for small savings.

\Cref{lem:round} extends the first estimate to every balanced space, allowing $\dim M[J]\le4|J|$ in place of $3|J|$.
The radical condition in~\eqref{direct} is essential. For the commuting plane $U=\langle X_1,Z_2\rangle$ in \cref{fig:orbit-intro}, $\dim\rad U=2$ and the eigenvalues $1/2,1/4,1/4$ give $H_1=3/2$ but $H_p<3/2$ for $p>1$.

\begin{proof}[Completion of the proof of \cref{th:main,th:circuit}, assuming \cref{th:renyi}]
Fix a complete accepting history on $t$ wires and a pure component with $F_K>0$. Let $D=4k-t$. On the cut of \cref{th:balancedcut}, allow the input to have Schmidt rank at most $2^j$ as in \cref{prop:physicalentropy}. We prove both exponents with the effective deficit $\widehat D=D-2j>0$. The case $j=0$ gives the product-input bound, and the general case will be used in \cref{cor:extra}.

\emph{Many output checks.}
For $d\ge \widehat D/8$,~\eqref{eq:outputtest} gives $-\ln F_K\ge \widehat D\ln(16/9)/24>4\widehat D/180$ since $\ln(16/9)>8/15$, enough as $\widehat D\le4k$.

\emph{Few output checks.}
Now $M=L_A$ satisfies~\eqref{eq:orbitconditions}. By~\eqref{eq:radcut} and~\eqref{eq:freedim},
\[
 \dim\rad M\le c=c_A,\qquad c+2j\le r+2j=k-\widehat D+d<k-7\widehat D/8.
\]
In particular $\dim\rad M<k$, as required in~\eqref{direct}. Also $c+2j\ge0$ gives $\widehat D<8k/7$. With $q_A=(m+c)/2$,~\eqref{eq:physicalmass} and H\"older give
\begin{equation}\label{eq:massgap}
 F_K\le\Lambda_{q_A+j}(\tau_M)\le 2^{-u(H_p(\tau_M)-q_A-j)}.
\end{equation}
The difference between $(m+k)/2$ and $q_A+j$ is $(k-c-2j)/2>7\widehat D/16$. At $u=2^{-24}$,~\eqref{direct} gives at least this much entropy above $q_A+j$. For the quadratic bound take $u=\widehat D/(40k)<1/35$. The first part of \cref{th:renyi} allows a loss of $2uk=\widehat D/20$, leaving at least $31\widehat D/80$. Applying~\eqref{eq:massgap} at both orders and using $\ln2>2/3$ gives
\[
 -\ln F_K\ge\max\left\{2^{-24}\frac{7\ln2}{16}\widehat D,\frac{31\ln2}{3200}\frac{\widehat D^2}{k}\right\}
 >\max\left\{2^{-26}\widehat D,\frac{\widehat D^2}{180k}\right\}.
\]
For $j=0$ we have $\widehat D=D$. Average as in \cref{sec:transversal} over the pure product inputs and accepting histories. By \cref{th:channel} with $q=0$ and the deterministic construction after \cref{th:main},
$(9/16)^{\lceil D/4\rceil}\le F_{4k-D}(U)=P_k(4k-D,0)\le e^{-2^{-26}D}$, as required.
\end{proof}

For example, when $D=1$, $j=d=0$ and $c=k-1$, we have $(m+k)/2-q_A=1/2$. A loss of $2uk$ would exceed this margin for large $k$ at fixed $u$. The radical bound lets us avoid that loss.

\section{A direct bound for the orbit entropy}\label{sec:direct}
The quantity to estimate is the entropy in excess of the threshold in \cref{th:renyi},
\[
 \B_u=\tfrac12\Delta_p(M)=H_p(\tau_M)-(m+k)/2=H_p(A_M)-(7k-m)/2.
\]
Expose the triples in an order chosen so that each triple contributes two or three new coordinates on average. The first estimate,~\eqref{first}, gives a gain proportional to the total distance of the increments from $[2,4]$. It allows a loss of at most $2u$ per block.

Consider $k$ copies of the commuting plane $U$ in \cref{fig:orbit-intro}. Every increment is two, yet $H_p(\tau_{U^{\oplus k}})<3k/2$ for $p>1$. Here $\dim\rad U^{\oplus k}=2k$. If $\dim\rad M\le k$, a large number of such planes must be accompanied by other blocks with a strict entropy gain or by linear relations coupling the triples. The second estimate,~\eqref{second}, measures both contributions. It can lose entropy on dimensions outside $[2,4]$, precisely where the first bound gives a gain. We combine the bounds at the end of the section.

\paragraph{A common interpolation argument.}
For a bounded analytic matrix family $X$ on $0\le\Re z\le1$ (continuous up to the boundary), write $M_j=\sup_\gamma\|X(j+i\gamma)\|_{a_j}$ for $j=0,1$. For $0<\theta<1$ and $1\le a_j\le\infty$ we use
\begin{equation}\label{eq:strip}
 \|X(\theta)\|_q\le M_0^{1-\theta}M_1^\theta,\qquad
 1/q=(1-\theta)/a_0+\theta/a_1 .
\end{equation}
For finite $q$ normalize the positive singular values $s_i$ of $X(\theta)$ by its $q$-norm, assuming it is nonzero. With corresponding singular vectors $v_i,w_i$, apply three-lines to
$\sum_i s_i^{q(1-(1-z)/a_0-z/a_1)}v_i^\dagger X(z)w_i$.
At $\theta$ this equals $\|X(\theta)\|_q$. On boundary $j$ the coefficients have dual $\ell_{a_j'}$ norm one since $\sum_i s_i^q=1$, so Schatten duality gives the bound $M_j$. For $q=\infty$ use a leading singular pair.

Both estimates take $X(z)=E_M(\bigotimes_j D_j(z))$ with $D_j(2u)=\omega$. Then
\[
 2^{-uH_p(A_M)}=\|A_M\|_p\le M_0^{1-2u}(M_1^2)^u,\qquad (a_0,a_1)=(1,2).
\]
Pauli averaging contracts the trace norm on the left boundary. On the right, Pauli orthogonality gives a sum over $M$. The two estimates use different choices of $D_j$ to bound this sum.

\subsection{Exposing the triples in random order}

By \cref{lem:coordinates} with bounds two and three, some basis of $M^*$ consists of $m_j\in\{2,3\}$ coordinates from block $j$ for each $j$. For an order $\sigma$ define the space of new coordinates at $j$ by
\[
 U_j^\sigma=\{v_j:v\in M,\ v_i=0\text{ for }i\text{ preceding }j\text{ in }\sigma\}.
\]

Write $U_j$ for $U_j^\sigma$ when the order is understood. Although the counts $m_j$ come from a single basis, an individual order need not give $\dim U_j=m_j$.

\begin{lemma}[Matching the mean dimensions]\label{lem:order}
There is a rational probability distribution on the orders with $\E\dim U_j=m_j$ for all $j$.
\end{lemma}
\begin{proof}
The dimension of $U_j$ is the increase of $\dim(M|_J)$ when $j$ is added to a prefix $J$. Given real weights $w_j$, expose the blocks in decreasing weight order. On each prefix the sum of the increments is at least the number of chosen basis elements there, with equality at the end. Summation by parts shows that the weighted sum of the increments is at least $\sum_j w_jm_j$. Hence no hyperplane separates $(m_j)_j$ from the convex hull of the increment vectors. The resulting convex combination can be taken rational since the system is rational.
\end{proof}

Under the distribution in \cref{lem:order}, write $\mu_j$ for the law of $U_j^\sigma$. To measure the deviations of the dimensions from $[2,4]$, put
\[
 \eta(s)=\operatorname{dist}(s,[2,4]),\qquad \mathcal L_\sigma(M)=\sum_j\eta(\dim U_j^\sigma).
\]
For the diagonal space $\{(v,v,v):v\in V\}$, the first block determines both others. In exposure order the increments are $(6,0,0)$, so $\mathcal L_\sigma(M)=6$. Under a uniform order, each $U_j$ is $V$ with probability $1/3$ and zero otherwise. Thus the mean dimension is two at every block, even though no increment has dimension two. In contrast, a mixture of dimensions two and four contributes zero to the sum.

\paragraph{Setting aside flat blocks.}
Call a three-dimensional space $W$ \emph{flat optimal} if $\tau_W$ is a normalized projector of rank four. If $m_j=3$, set aside every such entry of $\mu_j$. Write $\beta_j$ for the remaining probability, taking $\beta_j=1$ when $m_j=2$. When $\beta_j>0$ the conditional mean dimension of the remaining entries is still $m_j$. For the entries set aside, the unit circle already gives the desired estimate for any projection used on the other entries.

\paragraph{Reducing to pairs of nested spaces.}
When $\beta_j>0$, represent the conditional law of the remaining entries by a uniform list, repeating each space according to its rational weight. Replace incomparable entries $A,B$ by $A\cap B,A+B$ until some $m_j$-space $R_j$ is comparable with every entry. This terminates since the decreasing list of dimensions grows lexicographically and any chain admits such an intermediate space. Each step preserves the mean dimension and increases or preserves the expectation of every supermodular function $f$, that is, one satisfying $f(A)+f(B)\le f(A\cap B)+f(A+B)$.

Restore the flat entries set aside and call the resulting law $\nu_j$. In its modified part, matching deficits and excesses about $m_j$ gives a mixture of the point mass at $R_j$ and two-point laws
\begin{equation}\label{pair}
 A<R_j<B,\qquad \Pr(B)=\theta=\frac{m_j-\dim A}{\dim B-\dim A},\qquad \Pr(A)=1-\theta .
\end{equation}
If no entries remain, choose any three-space $R_j$. Each replacement spreads two dimensions at fixed sum, so convexity of $\eta$ gives
\[
 \sum_j\E_{\nu_j}\eta(\dim W)\ge \E \mathcal L_\sigma(M).
\]

For $Z\sim\pi$ on $V$, $h_\pi(W)\coloneqq\hh(Z\mid Z\bmod W)$ is supermodular, where $\hh$ denotes Shannon entropy in bits. Indeed the cosets modulo $A,B$ jointly specify the coset modulo $A\cap B$ and conversely. Their mutual information dominates the entropy of the common function $Z\bmod(A+B)$.

Let $X$ have any law on $M$ with marginals $\pi_j$. For each fixed order, two labels agreeing on the earlier blocks differ at $j$ by an element of $U_j$. Thus the earlier blocks determine $X_j\bmod U_j$, and the chain rule gives $\hh(X)\le\sum_j h_{\pi_j}(U_j)$. Averaging over the orders and then using supermodularity in each block gives
\begin{equation}\label{shannon}
        \hh(X)\le\sum_j\E_{\mu_j}h_{\pi_j}(W)\le\sum_j\E_{\nu_j}h_{\pi_j}(W).
\end{equation}
Only the first inequality uses a common random order. The laws $\nu_j$ in the second are auxiliary and may be chosen separately for each $j$. We return to the actual orders, with marginals $\mu_j$, when we count independent shifts in \cref{sec:local}.

\subsection{A single-triple inequality and the first entropy bound}

For weights $w\ge0$ of sum $Z>0$ we use
\begin{equation}\label{eq:variational}
 \log Z=\max_P\big\{\hh(P)+\E_P\log w\big\}.
\end{equation}
The gap at a probability law $P$ is $D_{\rm KL}(P\|w/Z)$ in bits, so $w/Z$ attains the maximum. On $M$ we bound $\hh(P)$ by~\eqref{shannon} and form the weights by rescaling one component of $\psi$ on each triple.

Call a label $v\ne0$ \emph{active} if $|\langle\psi,P_v\psi\rangle|=1/2$. These are precisely the $28$ labels $(x,z)$ with $x\ne0$ and $x\cdot z=0$ by \cref{sec:transversal}. Their nonzero expectation lets us detect shifts that reverse its sign. Write $\mathcal A$ for their set and $N(U)$ for their number in $U$. A plane with three active labels is called full. For the amplitudes we take real representatives $P_{x,z}=X^xZ^z$. The squared moduli are independent of the phase convention.

\Needspace{12\baselineskip}
For a law $\xi$ put $\cG(\xi)=\E_\xi\eta(\dim W)/13$. We choose one projection for the middle space $R_j$ and a radius for each component of $\nu_j$. The projection must be chosen before the component is known. Only then do the estimates on the different circles concern a single analytic family, to which we can apply convexity in $\ln|z|$.

\begin{lemma}[A common projection for nested subspaces]\label{lem:local}
Fix $R_j\le V$ of dimension $m_j\in\{2,3\}$. There is a real orthogonal projection $\Pi_j$ depending only on $R_j$. For $m_j=3$ we can take $\Pi_j=0$ if neither $R_j$ nor $R_j^\perp$ contains a full plane. Put
\[
 \psi_j^{\parallel}=\Pi_j\psi,\quad q_j=\|\psi_j^{\parallel}\|^2,\quad
 w_z(v)=|\langle P_v\psi,\psi+(z-1)\psi_j^{\parallel}\rangle|^2 .
\]

Let $\xi$ be the point mass at $R_j$ or any two-point law in~\eqref{pair}. There exists a radius $\rho=\rho(\xi)\in[1/3,1]$ such that for every law $\pi$ on $V$ and every $z$ with $|z|=\rho$,
\begin{equation}\label{local}
 \E_\xi h_\pi(W)+\sum_v\pi(v)\log w_z(v)
 \le 2q_j\log\rho+(m_j-1)/2-\cG(\xi) .
\end{equation}
For a two-point law we may take $\rho\in\{3/5,1\}$. We use $0\log0=0$ and $\log0=-\infty$.
\end{lemma}

\paragraph{Why flat blocks can be set aside.}
Suppose $m_j=3$. For any orthogonal projection and $|z|=1$, the vector $\varphi=\psi+(z-1)\Pi_j\psi$ has norm one. For a flat optimal $W$ and any $y$,
\[
 \sum_{v\in y+W} w_z(v)
 =8\langle\varphi,P_y\tau_WP_y^\dagger\varphi\rangle\le2 .
\]
Applying~\eqref{eq:variational} within each coset gives~\eqref{local} at radius one for this point mass. In particular it places no constraint on the choice of $R_j$.

\paragraph{Interpolating the radii.}
We prove \cref{lem:local} in \cref{sec:rowproof}. To apply it here, fix the projection for $R_j$ and write $\nu_j=\sum_\xi a_\xi\xi$, including any flat point masses set aside. Choose a radius $\rho_\xi$ for each component, taking radius one for those flat point masses. Put
\[
 \rho_j=\prod_\xi\rho_\xi^{a_\xi},\qquad |\ln\rho_j|\le\beta_j\ln3 .
\]
We claim that~\eqref{local} holds for the mixture $\nu_j$ at radius $\rho_j$.

Fix $\pi$ and put $f(z)=\sum_{\pi(v)>0}\pi(v)\log w_z(v)$. If any of these weights vanishes identically the bound is automatic. Otherwise $f$ is harmonic off the zeros of the amplitudes and tends to $-\infty$ at each zero. On an annulus subtract the affine function of $\ln|z|$ interpolating the two boundary maxima of $f$. The maximum principle gives $f$ below this interpolant. Thus $\ell_\pi(s)=\max_{|z|=\exp s}f(z)$ is convex.

Since the projection is the same for all components, the same function $\ell_\pi$ occurs at every radius. Jensen's inequality and~\eqref{local} give
\[
 \begin{aligned}
 \E_{\nu_j} h_\pi(W)+\ell_\pi(\ln\rho_j)
 &\le \sum_\xi a_\xi\bigl(\E_\xi h_\pi(W)+\ell_\pi(\ln\rho_\xi)\bigr)\\
 &\le 2q_j\log\rho_j+(m_j-1)/2-\cG(\nu_j).
 \end{aligned}
\]
Here $\cG$ is linear in the law and $\log\rho_j=\sum_\xi a_\xi\log\rho_\xi$.

To apply the resulting bounds to the sum over $M$, write $\varphi_j(z)=\psi+(z-1)\psi_j^{\parallel}$, denote the corresponding weight by $w_{j,z}$ and put
\[
 \mathcal X(\boldsymbol\zeta)=E_M\left(\bigotimes_j\ket{\varphi_j(\zeta_j)}\bra\psi\right),
 \qquad D_M=(7k-m)/2+\sum_j \cG(\nu_j) .
\]
For arbitrary $|\zeta_j|=\rho_j$, Pauli orthogonality gives
\begin{equation}\label{eq:torus}
 \|\mathcal X(\boldsymbol\zeta)\|_2^2
 =2^{-3k}\sum_{x\in M}\prod_j w_{j,\zeta_j}(x_j)
 \le 2^{-D_M}\prod_j\rho_j^{2q_j}.
\end{equation}
Indeed if the sum is positive, take the maximizing law in~\eqref{eq:variational}. Apply~\eqref{shannon} to its entropy and the mixture bound to each marginal. The logarithm of the sum is then at most $2\sum_j q_j\log\rho_j+(m-k)/2-\sum_j \cG(\nu_j)$.

We now interpolate back to $A_M$. The exponential factor in $Y$ cancels $\prod_j\rho_j^{2q_j}$ in~\eqref{eq:torus} on the right boundary. Put
\[
 t_j(z)=\frac{z-2u}{1-2u}\ln\rho_j,\qquad
 Y(z)=\exp\Big(-\sum_jq_j t_j(z)\Big) \mathcal X\big((e^{t_j(z)})_j\big).
\]
Then $Y(2u)=A_M$ and $\|Y(1+i\gamma)\|_2^2\le 2^{-D_M}$. On the other boundary set $s_j=\Re t_j(i\gamma)=-2u\ln\rho_j/(1-2u)$. Pauli averaging contracts the trace norm and $\psi_j^{\parallel}\perp\psi-\psi_j^{\parallel}$, so
\[
 \|Y(i\gamma)\|_1^2\le\prod_j e^{-2q_js_j}(1-q_j+q_je^{2s_j})
 \le\exp\Big(\tfrac12\sum_{j:\Pi_j\ne0}s_j^2\Big).
\]
Indeed for a Bernoulli variable $B$ of mean $q$, the function $\ln\E e^{v(B-q)}$ and its derivative vanish at zero and its second derivative is at most $1/4$. Applying~\eqref{eq:strip} with $(1,2)$ at $2u$ and using $|\ln\rho_j|\le\beta_j\ln3$ with $B_\beta=\sum_j\beta_j^2$ gives
\[
 2^{-uH_p(A_M)}\le 2^{-uD_M}
 \exp\left(\frac{u^2B_\beta(\ln3)^2}{1-2u}\right)\le 2^{-u(D_M-2uB_\beta)}.
\]
By~\eqref{dual} this yields
\begin{equation}\label{first}
 \boxed{\ \B_u\ge \tfrac1{13}\E \mathcal L_\sigma(M)-2u\sum_j\beta_j^2\ }\qquad(0<u\le1/32).
\end{equation}
Since $B_\beta\le k$, this proves the first assertion of \cref{th:renyi}. For a small deficit $D$, the loss $2uk$ can exceed the entire surplus in~\eqref{eq:massgap}. To keep $u$ fixed we need to bound $B_\beta$ itself. In the example of $k$ commuting planes we have $\mathcal L_\sigma(M)=0$ and $B_\beta=k$. We next quantify the cost of coupling such planes to reduce the radical.

\subsection{The entropy gain from coupling the triples}\label{sec:local}
Fix any order $\sigma$ and number the blocks accordingly. Write $n_j=\dim U_j$ and choose a complement $W_j$ of $U_j$ in $V$. The first nonzero block of any nonzero $v\in M$ lies in its $U_j$, so projection onto $U_*=\bigoplus_j U_j$ preserves that block and its position. Since $\sum_j n_j=m$ this gives an isomorphism on $M$. If the projection vanishes through block $j-1$, the complementary part vanishes through block $j$. Thus for a strictly lower triangular block map $\mathsf A$,
\begin{equation}\label{eq:tri}
 M=\{x+\mathsf A x:x\in U_*\},\qquad
 \mathsf A\colon U_*\longrightarrow\bigoplus_j W_j,\qquad r_{\mathsf A}=\rk\mathsf A.
\end{equation}
We can therefore draw a uniform label in $M$ by choosing the $x_j\in U_j$ independently and uniformly, then shifting each by $y_j=(\mathsf A x)_j$ determined by the earlier choices. The rank $r_{\mathsf A}$ counts independent shift bits.

\paragraph{One shift on two triples.}
Take $U_1=U_2=\langle X_1,Z_2\rangle$ as in \cref{fig:orbit-intro}, using additive Pauli labels within each triple. Write $x_1=aX_1+bZ_2$ and shift the second block by $y_2=aZ_1$. For $a=0$ the first block misses the active direction $X_1$. For $a=1$ the active label $X_1\in U_2^\perp$ detects the shift by anticommutation. Thus each value of $a$ gives a restriction that we can use in a bound on the mass (\cref{fig:shift}). With several shifts we will use pivots to count independent restrictions.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[paper diagram,
  hit/.style={draw=CutBlue,fill=CutBlue!6,rounded corners=2pt,minimum width=3.55cm,minimum height=.84cm},
  textcell/.style={minimum width=3.55cm,minimum height=.84cm}]
  \node[anchor=east] (a) at (0,0) {$y_2=aZ_1$};
  \node[font=\small\bfseries] at (3.65,1.25) {First triple};
  \node[font=\small\bfseries] at (8.45,1.25) {Second triple};
  \node[hit] (az) at (3.65,.56) {$x_1\in\langle Z_2\rangle$};
  \node[textcell] at (8.45,.56) {$x_2\in U_2$};
  \node[textcell] (ao) at (3.65,-.56) {$x_1\in X_1+\langle Z_2\rangle$};
  \node[hit] at (8.45,-.56) {$x_2+y_2\in Z_1+U_2$};
  \draw[map] (a.east) -- (.45,.56) -- node[above,font=\footnotesize] {$a=0$} (az.west);
  \draw[map] (a.east) -- (.45,-.56) -- node[below,font=\footnotesize] {$a=1$} (ao.west);
\end{tikzpicture}
\caption{A single coupling bit. The box marks the restriction used for each value of $a$. In the upper row the first triple loses a direction. In the lower row the shift reverses the sign read by $X_1$ on the second triple.}
\label{fig:shift}
\end{figure}

The distance $d(M,W)=\dim(M+W)-\dim(M\cap W)$ counts one-dimensional additions and deletions along a shortest path, for instance through $M\cap W$. For $p=0$ or $p\ge1$,
\begin{equation}\label{eq:lipschitz}
               \max\{|\Delta_p(M)-\Delta_p(W)|,\,
                  |\dim\rad M-\dim\rad W|\}\le d(M,W).
\end{equation}
Indeed each step changes distance by one and the rank of the alternating form by zero or two. Adjoining a generator averages the state with a Pauli conjugate, so $H_p$ cannot decrease by support inclusion, entropy concavity or Schatten norm convexity. Applying this to the reverse inclusion of complements and using~\eqref{dual} bounds the increase by one.

In~\eqref{eq:tri} the product $U_*$ meets $M$ in $\ker\mathsf A$, of codimension $r_{\mathsf A}$ in each. Thus
\begin{equation}\label{eq:graphdistance}
                   d(M,U_*)=2r_{\mathsf A}.
\end{equation}
For instance, if each $U_j$ is the plane in \cref{fig:orbit-intro}, then $\dim\rad U_*=2k$. Hence $\dim\rad M\le k$ forces $r_{\mathsf A}\ge k/2$.

\paragraph{Single-triple equality cases.}
Write $S$ for von Neumann entropy in bits. For $s=\dim U$ put
\[
 \delta(U)=2S(\tau_U)-s-1=s-1-2g(U)=2-g(U)-g(U^\perp)
\]
by~\eqref{eq:gdual}. Let $\cE$ consist of the spaces with $2\le s\le4$ and $\delta(U)=0$. Call a block \emph{good} if $U_j\in\cE$ and write $b_0$ for the number of bad blocks. In this dimension range call a block \emph{deficient in span} if the active labels in $U$ fail to span $U$ or those in $U^\perp$ fail to span $U^\perp$. A spectrum is \emph{flat} if its positive entries are equal.

\begin{lemma}[The single-triple entropy gap]\label{lem:locgap}
\Cref{tab:optimal} lists the members of $\mathcal E$. For $2\le s\le4$ the minimum of $\delta(U)$ outside $\mathcal E$ is $3-\tfrac54\log_2 5>1/12$. A block deficient in span has $\delta(U)>1/4$. For each nonisotropic flat member of dimension three, the radical is an inactive line.
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{@{}clccr@{}}
\toprule
$\dim U$ & Condition & Positive spectrum of $\tau_U$ & $\dim\rad U$ & Number\\
\midrule
2 & Two active labels, commuting & $1/2,1/4,1/4$ & 2 & 42\\
3 & Six active labels & $1/2,1/8,1/8,1/8,1/8$ & 3 & 14\\
3 & Four active labels forming an affine plane & $1/4,1/4,1/4,1/4$ & $1$ or $3$ & 49\\
4 & $U^\perp$ in the first row & $1/4,1/4,1/8,1/8,1/8,1/8$ & 2 & 42\\
\bottomrule
\end{tabular}
\caption{Equality spaces on one triple. All four types are good. Only the third has flat spectrum, so its entropy is independent of the order $p$. The others each contribute at least two radical dimensions.}\label{tab:optimal}
\end{table}

Appendix~\ref{sec:localrigidity} proves \cref{lem:locgap}. For $U\in\cE$, both $U$ and $U^\perp$ are spanned by their active labels. Orthogonal complementation exchanges the first and last rows of \cref{tab:optimal} and preserves the flat row by~\eqref{dual}. In the flat case neither space contains a full plane, so we take $\Pi_j=0$ in \cref{lem:local} whenever $R_j$ is of this type.

For any $U$ of dimension $s$,
\begin{equation}\label{bad}
 S(\tau_U)-(s+1)/2
 \ge \tfrac1{24}\one_{\{U\notin\cE\}}-\tfrac13\operatorname{dist}(s,[2,4]).
\end{equation}
For $2\le s\le4$ this is \cref{lem:locgap}. The left side is invariant under orthogonal complementation. It is $-1/2$ for $s=0,6$ and at least $h_2(1/4)-1>-1/4$ for $s=1,5$, where $h_2$ is binary entropy.

\paragraph{Independent shifts and their pivots.}
In $U_j$ and $U_j^\perp$, extend maximal independent sets of active labels to bases by adding $d_j$ and $e_j$ labels, respectively. The first basis gives coordinates of $x_j$. The second reads $y_j$ via the perfect pairing of $U_j^\perp$ with $W_j$. Scan these shift bits in block order, retaining each bit independent of its predecessors. The $r_{\mathsf A}$ retained bits $B_1,\ldots,B_{r_{\mathsf A}}$ determine all shifts, also within each prefix.

Order the input coordinates block by block, fixing any order within each block. Write the retained bits as linear forms in these coordinates and eliminate from right to left. Call a pivot active if its column corresponds to an active basis label. Let $d_{\rm piv}\le\sum_jd_j$ count inactive pivot columns and let $e_{\rm read}\le\sum_je_j$ count retained bits read by inactive labels. The pivot columns form an image basis, so the shifts and the nonpivot inputs determine the pivot bits.

We will also impose subsets of the retained equations. For a row space $L$ the pivot positions in this elimination are precisely
\[
 \mathcal P(L)=\{\max\supp v\colon 0\ne v\in L\},
\]
where the support here consists of individual coordinates. Indeed the rightmost pivot among the rows used in a nonzero combination of echelon rows survives in the sum. Thus $L'\le L$ implies $\mathcal P(L')\subseteq\mathcal P(L)$. Any $\ell$ retained equations are independent, so eliminating them alone still gives at least $\ell-d_{\rm piv}$ active pivots.

\begin{lemma}[Entropy gain from independent shifts]\label{lem:shiftgain}
Fix $M\le V^k$, an order of the blocks and any choice of complements in~\eqref{eq:tri}. With the pivots and shift bits above, the excess $\Gamma_p=H_p(\tau_M)-\sum_j H_p(\tau_{U_j})$ satisfies
\begin{equation}\label{rank}
 \boxed{\quad
 \begin{aligned}
 \Gamma_p &\ge 2^{-16}(r_{\mathsf A}-2d_{\rm piv}-e_{\rm read})_+ &&(1\le p\le2),\\
 \Gamma_1 &\ge \tfrac2{91}\big(r_{\mathsf A}-8\max\{d_{\rm piv},e_{\rm read}\}\big)_+ . &&
 \end{aligned}\quad}
\end{equation}
\end{lemma}
We prove the first inequality here and use it for the strong converse. The sharper inequality at $p=1$ enters the proof of stability. Its proof in \cref{sec:shiftbit} uses the same shifts and pivots.

Good blocks have active bases, so $2d_{\rm piv}+e_{\rm read}\le12b_0$. This can overestimate the loss. If all $U_j$ are full planes, then $b_0=k$ but $d_{\rm piv}=e_{\rm read}=0$ since the active labels span both a full plane and its orthogonal complement (Appendix~\ref{sec:localforms}).

\begin{proof}[Proof of the first inequality in \cref{lem:shiftgain}]
Take $1<p<2$, $u=1-1/p$. To make interpolation exact for $M=U_*$ put $B=E_U(\omega)$, $T_U=\tr B^p$ and
\[
 D_U(z)=B^{\alpha(z)}\omega B^{\alpha(z)},\qquad
 1+2\alpha(z)=p(1-z/2).
\]
Take powers on the support and zero on the kernel. As $B$ commutes with the averaging Paulis, $E_U(D_U(z))=B^{p(1-z/2)}$. After averaging, the left trace norm and right squared Hilbert--Schmidt norm thus both equal $T_U$. Even before averaging, the rank-one formula gives $\|D_U(i\gamma)\|_1=\langle\psi,B^{p-1}\psi\rangle=T_U$.

Put $Y(z)=E_M(\bigotimes_j D_{U_j}(z))$ and $T_*=\prod_j T_{U_j}$. Then $Y(2u)=A_M$ since $\psi\in\supp B$, and $\|Y(i\gamma)\|_1\le T_*$. For $w_U(v)=|\tr(P_v^\dagger D_U(1+i\gamma))|^2/(8T_U)$,
Pauli orthogonality and~\eqref{eq:tri} give
\begin{equation}\label{sum}
 Z_\gamma:=\frac{\|Y(1+i\gamma)\|_2^2}{T_*}
 =\sum_{x\in U_*}\prod_j w_{U_j}(x_j+y_j),\qquad y=\mathsf A x.
\end{equation}
Thus $\|A_M\|_p\le T_*^{1-u}(\sup_\gamma Z_\gamma)^u$. Since $T_*^{1-u}=\prod_j\|E_{U_j}(\omega)\|_p$, taking logarithms and using~\eqref{dual} gives
\begin{equation}\label{eq:ranktransfer}
 \Gamma_p\ge -\log\sup_\gamma Z_\gamma .
\end{equation}

\paragraph{Detecting a shift and restricting an input.}
Fix $z=1+i\gamma$. For any subspace $H\le U$ let $R_H(y)=\sum_{x\in H}w_U(x+y)$. We need the following bounds.
\begin{equation}\label{eq:rowcaps}
\begin{aligned}
 R_U(y)&\le31/32 &&\text{if some active label in $U^\perp$ pairs nontrivially with $y$,}\\
 R_H(y)&\le63/64 &&\text{if $H$ misses an active label of $U$.}
\end{aligned}
\end{equation}
In all cases $R_U(y)\le R_U(0)=1$.

Both bounds follow by reversing an active Pauli coefficient in a state $\rho$. To detect a shift take $\rho=\tau_U$, which retains labels in $U^\perp$. To detect a missing input direction take $\rho=B$, which retains labels in $U$. For $\lambda=p/2$ put
\[
 c_\rho(y)=\frac{\tr(\rho^\lambda P_y\rho^\lambda P_y^\dagger)}{\tr\rho^{2\lambda}}
 =1-\frac{\|\rho^\lambda-P_y\rho^\lambda P_y^\dagger\|_2^2}{2\tr\rho^{2\lambda}}.
\]
If $P_y$ anticommutes with an active Pauli retained in $\rho$, its coefficient changes sign. Thus $\|\rho-P_y\rho P_y^\dagger\|_2^2\ge1/8$. For two distinct eigenvalues $a,b$ of $\rho$ we have $a+b\le1$. Averaging the convex derivative of $s^\lambda$ between them gives
\[
 \frac{|a^\lambda-b^\lambda|}{|a-b|}
 \ge\lambda\big((a+b)/2\big)^{\lambda-1}\ge 1/\sqrt2.
\]
Expand the two squared norms in the eigenbases of $\rho$ and its translate, weighting squared differences by squared overlaps. Since $\tr\rho^{2\lambda}\le1$, we get $c_\rho(y)\le31/32$.

Write $D_U(z)=\ket{\xi_z}\bra{\xi_{\bar z}}$, where $\xi_z=B^{\alpha(z)}\psi=(|U|/8)^{\alpha(z)}\tau_U^{\alpha(z)}\psi$ by~\eqref{eq:projectdual}. Let $S_{z,H}$ be the average of $\ket{\xi_z}\bra{\xi_z}$ over $H$. Since $\tau_U$ commutes with the Paulis in $H$, varying $\gamma$ only conjugates $S_{z,H}$ by an imaginary power of $\tau_U$ on its support. Averaging and applying Cauchy--Schwarz gives
\begin{equation}\label{eq:affinerow}
 \frac{8T_U}{|H|}R_H(y)
 =\tr(S_{z,H}P_y S_{\bar z,H}P_y^\dagger)
 \le\tr S_{1,H}^2 .
\end{equation}
Indeed the trace is unchanged if we replace $S_{z,H}$ by $\ket{\xi_z}\bra{\xi_z}$, since the other factor commutes with the averaging Paulis.

For $H=U$ both averages equal $(|U|/8)^{2\Re\alpha(z)}\tau_U^\lambda$. Also $R_U(0)=\|E_U(D_U(z))\|_2^2/T_U=1$. Dividing by the value at zero gives $R_U(y)=c_{\tau_U}(y)$, proving the first bound.

For the second bound,~\eqref{eq:affinerow} reduces us to $t=0$, $y=0$. Enlarge $H$ to a hyperplane of $U$ still missing the given active label. Write its equation as $[x,v]=0$. Since $E_U(D_U(1))=B^\lambda$, Pauli orthogonality gives
\[
 \sum_{x\in U}(-1)^{[x,v]}w_U(x)
 =\tr(B^\lambda P_vB^\lambda P_v^\dagger)/T_U=c_B(v)\le31/32 .
\]
The mass of the hyperplane is therefore at most $(1+31/32)/2$.

\paragraph{Counting independent constraints.}
Let $f_j$ collect the retained active bits in block $j$ and put $h_j=\rk f_j$, so $\sum_j h_j=r_{\mathsf A}-e_{\rm read}$. Set $a=2^{-1/48}$, so $63/64\le a$ and $31/32\le a^2$ by $\ln2<3/4$. When $f_j(x)\ne0$ the row has mass at most $a^2$ by~\eqref{eq:rowcaps}. Take one factor $a$ out of each such row in~\eqref{sum}, writing
\[
 Z_\gamma=\sum_{x\in U_*} K(x)a^{s(x)},\qquad s(x)=\#\{j:f_j(x)\ne0\}.
\]
In $K(x)$ a rescaled row has total mass at most $a$. Any other row has mass at most one and at most $a$ on an affine subspace whose direction misses an active label, by~\eqref{eq:rowcaps}. Since $y_j$ depends only on $x_{<j}$, summing backwards gives $\sum_xK(x)\le1$. Assign any missing mass to the value zero. Jensen's inequality for the $96$th power, applied to the values $a^{s(x)}$, now gives a sum over zero constraints since $a^{96}=1/4$.
\begin{equation}\label{eq:constraintpower}
 Z_\gamma^{96}\le\sum_x K(x)4^{-s(x)}
 =\sum_x K(x)\prod_{j=1}^k\frac{1+3\cdot\one_{\{f_j(x)=0\}}}{4}.
\end{equation}
Fix $J\subseteq[k]$ and impose $f_j(x)=0$ for $j\in J$. These $\sum_{j\in J}h_j$ equations are a subset of the retained equations. By the pivot observation above, at least $\sum_{j\in J}h_j-d_{\rm piv}$ of their pivots are active. Each block contains at most six pivots.

Group the echelon equations by the block containing their rightmost nonzero coordinate. The equations assigned to block $i$ involve only $x_1,\ldots,x_i$. With the earlier inputs fixed, they restrict $x_i$ to an affine subspace or leave no solution. If one of these equations has an active pivot, changing just that coordinate violates the equation. The direction of the affine subspace therefore misses an active basis label.

Now sum over $x_k,x_{k-1},\ldots,x_1$ in this order. At step $i$ the earlier row weights and equations are independent of $x_i$, and $y_i$ is already fixed. The sum of the allowed weights in row $i$ is at most $a$ if the block has an active pivot and at most one otherwise. Counting each block with an active pivot once gives
\begin{equation}\label{eq:pivotmass}
 \sum_{x:\, f_j(x)=0\ (j\in J)}K(x)\le a^{(\sum_{j\in J}h_j-d_{\rm piv})/6}.
\end{equation}
Expand~\eqref{eq:constraintpower} over $J$ and apply~\eqref{eq:pivotmass}. Since $(1+3v)/4\le\sqrt v$ for $1/2\le v\le1$ and $h_j\le6$,
\[
 Z_\gamma^{96}\le a^{-d_{\rm piv}/6}\prod_j\frac{1+3a^{h_j/6}}4
 \le a^{(r_{\mathsf A}-e_{\rm read}-2d_{\rm piv})/12}.
\]
Now $48\cdot96\cdot12<2^{16}$ and $Z_\gamma\le1$. This proves the first line of~\eqref{rank} by~\eqref{eq:ranktransfer}, with the endpoints following by continuity.
\end{proof}

\Needspace{8\baselineskip}
\paragraph{The cost of increasing the entropy order.}
Let $x_i$ be the eigenvalues of a density matrix in dimension eight. Taylor expansion at $p=1$, with $x(\ln x)^2\le4/\mathrm e^2$ on $[0,1]$, gives
\[
 \sum_i x_i^p\le1-(p-1)S\ln2+16(p-1)^2/\mathrm e^2 .
\]
Using $\ln y\le y-1$ we obtain $S-H_p\le16u/[(1-u)\mathrm e^2\ln2]\le4u$ for $u\le1/32$. Flat spectra have zero loss. Write $a_0$ for the number of nonflat good blocks. Summing~\eqref{bad} and using~\eqref{rank} gives
\begin{equation}\label{second}
 \boxed{\ \B_u\ge b_0/24-\mathcal L_\sigma(M)/3-4u(a_0+b_0)+2^{-16}(r_{\mathsf A}-12b_0)\ } .
\end{equation}
Here $\sum_j n_j=m$. After averaging~\eqref{second} over orders, its dimension term has the opposite sign from the one in~\eqref{first}. To combine the bounds we still need to compare $\sum_j\beta_j^2$ with the number of bad blocks and the rank of the shift map.

\begin{proof}[Completion of the proof of \cref{th:renyi}]
Assume $\dim\rad M\le k$. Good blocks contribute at least one radical dimension each, nonflat ones at least two. Hence $k-b_0+a_0\le\dim\rad U_*\le k+2r_{\mathsf A}$ by~\eqref{eq:lipschitz} and~\eqref{eq:graphdistance}. Thus $a_0+b_0\le2(r_{\mathsf A}+b_0)$.

Average over the orders in \cref{lem:order}. The marginal law of $U_j$ is $\mu_j$, and $\beta_j$ was defined under this law before the replacements leading to $\nu_j$.

A flat good block is precisely a flat optimal three-space. For $m_j=3$ the probability of a nonflat good block or a bad block is therefore $\beta_j$. For $m_j=2$ we took $\beta_j=1$, and $\E\dim U_j=2$ implies $\Pr(\dim U_j=3)\le2/3$. Thus in either case $\beta_j^2$ is at most three times the probability that block $j$ is nonflat good or bad. Summing gives
\[
 \sum_j\beta_j^2\le3\E(a_0+b_0)\le6\E(r_{\mathsf A}+b_0).
\]
Add six times~\eqref{first} to the expectation of~\eqref{second}. Since $6/13>1/3$, the combined dimension term is nonnegative. The two losses proportional to $u$ satisfy
\[
 4u\,\E(a_0+b_0)+12u\sum_j\beta_j^2
 \le (8+72)u\,\E(r_{\mathsf A}+b_0).
\]
For $0<u\le2^{-24}$ it follows that
\[
 7\B_u\ge (6/13-1/3)\E \mathcal L_\sigma(M)
 +(2^{-16}-80u)\E(r_{\mathsf A}+b_0)+(1/24-13\cdot2^{-16})\E b_0\ge0 .
\]
This proves~\eqref{direct}. The dimension estimate controls atypical increments, while the shift estimate and the single-triple gap control the loss in passing from $S$ to $H_p$.
\end{proof}

\section{One projection for all groupings}\label{sec:rowproof}

To prove \cref{lem:local}, fix the middle space $U=R_j$ of dimension $m\in\{2,3\}$. The projection $\Pi$ must work for every law in~\eqref{pair} with this $U$. Optimizing~\eqref{local} over $\pi$ gives a power sum over groups of Pauli labels. The subspaces below and above $U$ determine the grouping. We need a projection that controls the largest groups without knowing this grouping in advance.

\subsection{From conditional entropy to grouped weights}\label{sec:localprojection}
Write $W_+$ for the larger space $B$ in~\eqref{pair}. For $A<U<W_+$ put $i=\dim A$, $\ell=\dim W_+-m$. Each $W_+$-coset $Y$ consists of $2^\ell$ rows (cosets of $U$). Each row splits into groups $C$ (cosets of $A$) of size $G=2^i$. Set
\[
 x_C(z)=\sum_{v\in C}w_z(v),\qquad
 S_\alpha(z;Y)=\sum_{C\in Y/A}x_C(z)^\alpha,\qquad
 \alpha=\frac1\theta=1+\frac{\ell}{m-i}.
\]
For example, take $U=\langle X_1,X_2,X_3\rangle$ and $W_+=\langle X_1,X_2\rangle^\perp$. With $A=\langle X_1\rangle$ we have $\theta=2/3$. We add the weights in each pair, raise the sum to the power $3/2$ and sum over the eight pairs (\cref{fig:groupings}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[paper diagram]
\foreach \offset/\sizegroup/\lastgroup/\expo in {0/1/7/{4/3},5.15/2/3/{3/2},10.3/4/1/{2}}{
  \begin{scope}[xshift=\offset cm,x=.555cm,y=.52cm]
    \node at (4,1.06) {$G=\sizegroup\qquad\alpha=\expo$};
    \foreach \row in {0,1}{
      \foreach \g in {0,...,\lastgroup}{
        \draw[draw=CutBlue,fill=CutBlue!8,rounded corners=1.4pt]
         ({\g*\sizegroup+.065},{-\row-.38}) rectangle ({(\g+1)*\sizegroup-.065},{-\row+.38});
      }
      \foreach \v in {0,...,7}{
        \fill[CutBlue] ({\v+.5},-\row) circle[radius=1.85pt];
      }
    }
  \end{scope}
}
\end{tikzpicture}
\caption{Three groupings of the same sixteen labels. Each row is a $U$-coset and each box an $A$-coset, with $A=0,\langle X_1\rangle,\langle X_1,X_2\rangle$ from left to right. The projection stays fixed and $W_+^\perp$ is full, so all three use $\rho=3/5$ by the radius rule below.}
\label{fig:groupings}
\end{figure}

To see why $\alpha$ appears, let $C,Y$ denote the cosets containing $Z\sim\pi$. Since $C$ determines $Y$, the chain rule gives $\E_\xi h_\pi(W)=\hh(Z\mid C)+\theta\hh(C\mid Y)$. For each group $C$ of positive weight, maximizing over laws within $C$ gives $\log x_C(z)$ by~\eqref{eq:variational}. If $x_C(z)=0$ and $\pi(C)>0$, the objective is $-\infty$. For a fixed $Y$ with at least one positive weight, a second application of~\eqref{eq:variational} gives
\[
 \max_{\lambda}\left\{\theta\hh(\lambda)+\sum_{C\in Y/A}\lambda_C\log x_C(z)\right\}
 =\theta\log\sum_{C\in Y/A}x_C(z)^{1/\theta}
 =\alpha^{-1}\log S_\alpha(z;Y),
\]
where $\lambda$ ranges over laws on the groups in $Y$. If all weights in $Y$ vanish, the required upper bound on $S_\alpha(z;Y)$ is automatic. Finally $\pi$ can concentrate on any one coset $Y$.

With $q_U=\|\Pi\psi\|^2$ and $\kappa_m=2^{(m-1)/2}$, \eqref{local} is therefore equivalent to requiring that for every $Y$ and $|z|=\rho$ we have
\begin{equation}\label{eq:rows}
 \boxed{\quad S_\alpha(z;Y)\le (\kappa_m\rho^{2q_U})^\alpha\,2^{-b},\qquad
 b=\alpha\cG(\xi)=\frac{(\alpha-1)(2-i)_++(m+\ell-4)_+}{13}.\quad}
\end{equation}
For the point mass at $U$ take $A=W_+=U$, $\alpha=1$, $\ell=b=0$.

\paragraph{Choosing the projection.}

A large group can dominate $S_\alpha$ when $\alpha>1$. On a circle of radius less than one, the vector $\psi+(z-1)\Pi\psi$ has a smaller component in the range of $\Pi$. The point mass suggests which component to shrink. If the largest eigenvalue of the orbit sum exceeds $\kappa_m$, we can reduce it by projecting onto the corresponding eigenspace. The spectrum depends only on $U$.
By~\eqref{eq:projectdual} the positive levels $\lambda_1>\lambda_2>\cdots$ of $L_U=8E_U(\omega)$ and $B=2^m\tau_U$ agree, as do their projections on $\psi$. Appendix~\ref{sec:localspectra} gives at most three positive levels. If $\lambda_1>\kappa_m$, there are at least two and we let $\Pi_{\rm sp}$ select all positive levels of $L_U$ except $\lambda_2$. Otherwise put $\Pi_{\rm sp}=0$.

For $m=3$, $\Pi_{\rm sp}\ne0$ exactly when $U$ contains a full plane. Sign active Paulis to have expectation $1/2$. We take $\Pi=\Pi_{\rm sp}$ with one exception. Suppose $m=N(U)=3$ and the active labels form a full plane. Fix any one of its signed generators $R$ and put $\Pi=(I+R)/2$. Replacing $z$ by $-z$ then translates the weights by the label of $R$. We keep this choice for the point mass and for every pair $A<U<W_+$.

For $\Pi\ne0$ let $F$ be the active span, except that for $m=3$, $3\le N=N(U)\le5$ take an active line in $\rad U$ (the chosen one for $N=3$). Then $\Pi\psi$ is the top component for $L_F$. For anticommuting generators $R,S$ use $\Pi=(I+(R+S)/\sqrt2)/2$. Otherwise extend signs multiplicatively to the one missing term $J$ if needed. Then $\Pi\psi=H_F\psi$, $H_F=|F|^{-1}\sum_{v\in F}P_v$, $q_U=(2+N(F))/(2|F|)$.

\paragraph{Choosing the radius.}
Put $\varphi_z=\psi+(z-1)\Pi\psi$. For the point mass use $\rho=1$ if $\Pi=0$ by~\eqref{eq:walshtranslate} and $\rho=3/5$ for an active line in dimension three by Appendix~\ref{sec:readprojection}. In the remaining point-mass cases there are two positive levels. Scaling the top component down to the second level makes the orbit sum a multiple of a projector. Indeed, the top projection $P$ of $B$ commutes with all $P_x$ for $x\in U$ and $P\psi=\Pi\psi$. Thus for $\rho^2=\lambda_2/\lambda_1\ge1/9$,
\[
 \sum_{x\in U}P_x\ket{\varphi_z}\bra{\varphi_z}P_x^\dagger
 =B(I+(\rho^2-1)P)=\lambda_2\one_{(0,\infty)}(B).
\]
Its expectation in $P_y\psi$ is the mass of $y+U$, maximal at zero since $\psi\in\supp B$. Now $q_U=\tr(\Pi L_U)/8$, so $\log(\lambda_2/\rho^{2q_U})=q_U\log\lambda_1+(1-q_U)\log\lambda_2=g(U)\le\log \kappa_m$ by \cref{lem:locgap}.

For two-point laws take $\rho=1$ unless $\ell=1$ and
\[
 (m=2,\ N(W_+)\ge5)\qquad\text{or}\qquad (m=3,\ W_+^\perp\text{ full}).
\]
In these two cases take $\rho=3/5$. Both have $1<\alpha\le2$, so only the first two integer moments enter the estimates below. The choice $3/5$ reduces the large spectral component while keeping $\rho$ above $1/\sqrt3$, the threshold for the Walsh comparison in \cref{lem:groupmom}. It works for every group size. The point-mass calculation above does not use this comparison and allows smaller radii.

We check which projections can occur on this smaller circle. For $m=2$ the four labels in $W_+\setminus U$ account for at most four active labels, so $N(U)\ge1$. For $m=3$ put $H=W_+^\perp$. The full plane $H$ lies in $U^\perp$. Since $\dim U=3$, spectral duality in~\eqref{eq:projectdual} gives the first equality below. Averaging Pauli conjugations contracts the operator norm, so
\[
 \|L_U\|_\infty=\|L_{U^\perp}\|_\infty
 \ge \|E_H(L_{U^\perp})\|_\infty=\|L_H\|_\infty=\tfrac52 .
\]
Here $E_H$ retains precisely the coefficients in $H$, and the last equality is the full-plane spectrum in Appendix~\ref{sec:localspectra}. Without a full plane in $U$ the same appendix gives $L_U\preceq2I$. Hence $U$ contains a full plane as well. This leaves exactly the active line cases $N(U)=3,4,5$ and the two cases $N(U)=6,7$ treated in Appendix~\ref{sec:readprojection}.

\subsection{Integer moments and the unit circle}
For fixed $|z|=\rho$ each $w_z(v)$ is affine in $\Re z$ since the amplitudes have real coefficients. Convexity therefore reduces~\eqref{eq:rows} to the two endpoints $z=\pm\rho$. For integer powers the next lemma reduces the comparison to the positive endpoint and the central coset $W_+$. Use $S_\alpha(\chi,\beta;Y)$ for the sum with weights $|\langle P_v\chi,\beta\rangle|^2$ and $\widehat f(h)=\sum_v(-1)^{[v,h]}f(v)$.

\Needspace{11\baselineskip}
\begin{lemma}[Walsh comparison]\label{lem:groupmom}
For either $\Pi$ or $\Pi_{\rm sp}$, let $1/\sqrt3\le \rho\le1$. Then
\[
 \boxed{\quad |\widehat w_z(h)|\le\widehat w_\rho(h)
             \qquad (h\in V,\ |z|=\rho).\quad}
\]
Consequently, for every $A\le W_+\le V$, integer $j\ge1$ and $0\le s\le1$,
\[
 \max_{|z|=\rho,\,Y\in V/W_+} S_j(z;Y)=S_j(\rho;W_+),\qquad
 S_{j+s}(z;Y)\le S_j(\rho;W_+)^{1-s}S_{j+1}(\rho;W_+)^s .
\]
For arbitrary vectors we also have
$S_j(\chi,\beta;Y)^2\le S_j(\chi,\chi;W_+)S_j(\beta,\beta;W_+)$.
\end{lemma}
\begin{proof}
\emph{From Fourier coefficients to moments.}
Choose Hermitian Pauli representatives, which leaves the weights unchanged, and put $m_\chi(h)=\langle\chi,P_h\chi\rangle$. Pauli expansion gives $\widehat w_z(h)=8m_\psi(h)m_{\varphi_z}(h)$. Inverting and writing $H=\sum_l h_l$ gives
\[
 S_j(\chi,\beta;y+W_+)=\frac{|W_+|}{|A|}\left(\frac{|A|}{8}\right)^j
 \sum_{\substack{h_1,\ldots,h_j\in A^\perp\\ H\in W_+^\perp}}
 (-1)^{[y,H]}\prod_{l=1}^j m_\chi(h_l)m_\beta(h_l).
\]
The sums over $A,W_+/A$ impose the two restrictions. Use Cauchy--Schwarz for the last assertion. For $\psi,\varphi_z$ the Fourier bound maximizes each term at $z=\rho,y=0$. Interpolate by H\"older.

\emph{The coefficient comparison.}
At $h=0$ use $\|\varphi_z\|^2=1-q_U+q_U\rho^2$. Inactive nonzero labels give zero. For signed active $P=P_h$ put $\beta=(I-2\Pi)\psi$, $a=m_\psi(h)=1/2$, $\nu=m_\beta(h)$ and $x=\langle P\psi,\beta\rangle$.

Since $2\varphi_z=(1+z)\psi+(1-z)\beta$ and $x$ is real, $m_{\varphi_z}(h)$ is affine in $\Re z$ with endpoints $m_\pm=m_{\varphi_{\pm \rho}}(h)$. Now $m_+-m_-=\rho(a-\nu)$ and $m_++m_-=\tfrac12(1+\rho^2)(a+\nu)+(1-\rho^2)x$. Since $1+\rho^2\ge2(1-\rho^2)$ it suffices to show $|\nu|\le a$ and $x\ge-(a+\nu)$.

If $P$ commutes with the reflection then $\nu=a$ and $x\ge-1$. If it anticommutes then $\nu=-a$ and $x=0$. This covers the zero and line choices, since only $\beta$ matters. For a commuting average with $P$ not commuting with $F$, we have $H_FPH_F=0$. In $u=\langle P\psi,H_F\psi\rangle$ half the terms vanish by skew symmetry. The rest have magnitude at most $1/2$ before averaging since $h\notin F$. By the sign rule in Appendix~\ref{sec:localspectra}, a negative term can come only from the missing label. Its magnitude is at most the contribution of the identity. Thus $0\le u\le1/4$, and expanding $\beta=\psi-2H_F\psi$ gives $\nu=a-4u$ and $x=a-2u\ge0$.

For $\beta=-(R+S)\psi/\sqrt2$ it remains to consider $P$ commuting only with $R$, say. Then $\nu=\langle PRS\rangle$ and $x=-\langle PR\rangle/\sqrt2$, with expectations in $\psi$. Here $|\nu|\le a$ since $PRS$ is a nonidentity Hermitian Pauli. If $P=R$ then $\nu=a$. Otherwise either $x=0$ or $PR$ is signed active and commutes with $S$, giving $\nu\ge0$ and $x=-a/\sqrt2$ by the sign rule.
\end{proof}

The threshold is sharp since $\Pi=(I+R)/2$ gives $\langle\varphi_\rho,R\varphi_\rho\rangle=(3\rho^2-1)/4$ for signed active $R$.

\paragraph{The unit circle.}
At $z=1$ the weights are $1$ at zero, $1/4$ at active labels and zero elsewhere. By~\eqref{eq:walshtranslate} and the radius rule the total on $W_+$ is at most $c$, where in increasing order of $\ell$ we may take
\[
 c=(2,7/2,5,8)\quad(m=2),\qquad c=(3,5,8)\quad(m=3).
\]
A full plane has three active labels and will need a separate estimate. For every other $A$ the mass of the group at zero is at most $a=1+i/4$. All other groups have mass at most $h=G/4\le a$. Fill one group to $a$, then as many as possible to $h$. This maximizes every prefix of the decreasing rearrangement. Hence for integers $j\ge1$,
\[
 S_j(1;W_+)\le a^j+n h^j+v^j,\qquad c-a=nh+v,\qquad 0\le v<h .
\]
For $j=\lfloor\alpha\rfloor$ and $s=\alpha-j$, \cref{lem:groupmom} bounds $S_\alpha(z;Y)$ by the product of the bounds at $j,j+1$, raised to powers $1-s,s$. The table compares the resulting upper bound on $S_\alpha(z;Y)/\kappa_m^\alpha$, maximized over the allowed $i$, with the smallest target for the same $m,\ell$. The decimal upper bounds in both tables are rounded upwards.
\[
\begin{array}{c|cccc|ccc}
m & \multicolumn{4}{c|}{2}&\multicolumn{3}{c}{3}\\
\ell &1&2&3&4&1&2&3\\ \hline
\text{upper bound} &0.941&0.873&0.721&0.612&0.945&0.855&0.740\\
\min_i 2^{-b}&2^{-1/13}&2^{-2/13}&2^{-4/13}&2^{-6/13}&2^{-2/39}&2^{-7/39}&2^{-4/13}
\end{array}
\]
For example, at $m=3,\ell=1,i=0$ we have $a=1$, $h=1/4$, $n=8$ and $v=0$. The first two bounds are $3$ and $3/2$, giving $3^{2/3}(3/2)^{1/3}/2^{4/3}<0.945<2^{-2/39}$.

If $A$ is full, $m=3$ and $\alpha=1+\ell$ is an integer. In units of $1/4$ the group at zero has mass seven. For $\ell=1$ no other group can have four active labels. Otherwise it and $A$ span a totally isotropic three-space $B$ with seven active labels, forcing $W_+^\perp\le B^\perp=B$ to be full. Thus $S_2(1;W_+)/\kappa_m^2\le(7^2+3^2+2^2)/8^2<1$. For $\ell\ge2$ the mass in $A^\perp$ is at most $14$ by~\eqref{eq:walshtranslate}. Outside $A^\perp$ the quadratic form $Q(x,z)=x\cdot z$ is nonconstant affine on each group, giving cap two. Packing first up to four inside $A^\perp$ gives
\[
 S_\alpha(1;W_+)/\kappa_m^\alpha\le (7^\alpha+4^\alpha+3^\alpha+(4c-14)2^{\alpha-1})/8^\alpha
 <2^{-(\ell-1)/13}.
\]
Indeed the list with entries $7,4,3$ followed by twos up to total $4c$ dominates every prefix. This proves~\eqref{eq:rows} on the unit circle.

\subsection{Two moments suffice at radius \texorpdfstring{$3/5$}{3/5}}\label{sec:smallcircle}
Here $\rho=3/5$ and $\ell=1$. A single large entry makes interpolation between the first two moments wasteful. We keep its group separate. The other entries in that group already account for part of each moment, which we subtract before bounding the remaining groups.

\paragraph{A grouping inequality.}
Let $y_v\ge0$ be grouped in sets $C$ of size $G$, with sums $X_C$. Designate one entry $y_0$ in group $A$. Put $M_j=\sum_{v\ne0}y_v^j$. If $y_0\le a$ and $s=(X_A-a)_+$, then for $1<\alpha\le2$ and $d>0$,
\begin{equation}\label{eq:twomoment}
\boxed{\displaystyle \sum_C X_C^\alpha\le (a+s)^\alpha
 + (dG)^{\alpha-2}G\left[(2-\alpha)d(M_1-s)
 +(\alpha-1)\left(M_2-\frac{s^2}{G-1}\right)\right].}
\end{equation}
For $G=1$ take the fraction to be zero. The other entries of $A$ have sum at least $s$, hence sum of squares at least $s^2/(G-1)$. On each remaining group use $X_C^2\le G\sum_{v\in C}y_v^2$ and the tangent to $x^{\alpha-1}$ at $dG$, multiplied by $x=X_C$. This proves~\eqref{eq:twomoment}.

\paragraph{The central coset.}
Apply this to $y_v=60\rho^{-2q_U}w_\rho(v)$ on $W_+$. Write $\widetilde S_j(z;Y)=(60\rho^{-2q_U})^j S_j(z;Y)$ for the rescaled sums. The target is $\widetilde S_\alpha(z;Y)\le(60\kappa_m)^\alpha2^{-b}$. Appendix~\ref{sec:readprojection} gives the following bounds before any grouping outside $A$. In both dimensions $y_0\le a=257/4$.
\[
\begin{array}{c cc cc}
 &\multicolumn{2}{c}{\text{bounds on the remaining entries}}&
 \multicolumn{2}{c}{\text{upper bounds on }X_A}\\
  m & & &G=2&G=4\\ \hline
 2 & 12M_1+M_2\le1550 & M_2\le820 &73&\text{---}\\
 3 & M_1\le126 & M_2\le1580 &84&96
\end{array}
\]
Use $d=12$ in~\eqref{eq:twomoment}. The bound increases up to each indicated cap. Indeed for $\alpha=2$ its derivative in $s$ is $2(a-s/(G-1))$. The only other case with $G>1$ has $\alpha=3/2$, $G=2$, when the derivative is $\tfrac32\sqrt{a+s}-(12+2s)/\sqrt{24}>0$ for $0\le s\le84-a$. The resulting bounds on $\widetilde S_\alpha(\rho;W_+)/(60\kappa_m)^\alpha$ are as follows.
\[
\begin{array}{c|cc|ccc}
m &\multicolumn{2}{c|}{2}&\multicolumn{3}{c}{3}\\
G & 1&2&1&2&4\\
\alpha&3/2&2&4/3&3/2&2\\ \hline
\text{upper bound}&0.946&0.947&0.931&0.970&0.987\\
2^{-b}&2^{-1/13}&2^{-1/13}&2^{-2/39}&2^{-1/26}&1
\end{array}
\]

For instance, when $m=G=2$ we have $\alpha=2$ and $s\le73-257/4=35/4$. At this endpoint~\eqref{eq:twomoment} gives
\[
 \frac{\widetilde S_2(\rho;W_+)}{(60\sqrt2)^2}
 \le\frac{73^2+2\bigl(820-(35/4)^2\bigr)}{7200}
 <0.947<2^{-1/13}.
\]

\paragraph{Changing sign or coset.}
Only fractional powers remain by \cref{lem:groupmom}. For $\widetilde S_1$ the central bounds are $130,190$ in dimensions two and three respectively. At $-\rho$ a line reflection, including a missing label, only translates $W_+$ by a label of $U$, permuting its groups. In all other cases Appendix~\ref{sec:readprojection} gives $\widetilde S_2(-\rho;W_+)\le4100$ for $m=2$ and $\le2600G$ for $m=3$.

For $Y=y+W_+\ne W_+$, put $H=W_+^\perp$. The linear form $[y,\cdot]$ on $H$ is nonzero. At least two active labels $h\in H$ have $[y,h]=1$, since $N(H)\ge5$ for $m=2$ and $H$ is full for $m=3$. For each signed active $P_h$ in $H$, commutation with the projection gives
\[
 m_{\varphi_z}(h)=\tfrac12-(1-\rho^2)\langle P_h\psi,\Pi\psi\rangle .
\]
The sum of these expectations $m_{\varphi_z}(h)$ over active $h$ with $[y,h]=1$ is at least $1/5$. Indeed the overlap is at most $q_U\le5/8$ for commuting averages with $|F|\ge4$, and at most $1/4+1/(2\sqrt2)$ for an anticommuting pair by Pauli expansion. For a line it is at most $1/2$ except at its generator, where it is $3/4$. The latter two bounds give $9/50$ and $1/50$ for the corresponding lower bounds on $m_{\varphi_z}$.
Fourier inversion as in \cref{lem:groupmom} now gives
\[
 S_1(\rho;W_+)-S_1(z;Y)=\frac{|W_+|}{8}\sum_{\substack{h\in H\cap\mathcal A\\{}[y,h]=1}}m_{\varphi_z}(h)\ge |W_+|/40 .
\]
Since $q_U\ge1/2$, the exterior bounds for $\widetilde S_1$ are $110,150$. For $\widetilde S_2$ use \cref{lem:groupmom} and~\eqref{eq:twomoment} at exponent two. This gives $4950$ for planes with $G=1$ and $5710,9440$ in dimension three with $G=1,2$. For either change, $\widetilde S_\alpha\le \widetilde S_1^{2-\alpha}\widetilde S_2^{\alpha-1}$ gives the required bound.

For example, on an exterior coset with $m=2$ and $G=1$, the exponent is $3/2$ and the two moment bounds give
\[
  \frac{\widetilde S_{3/2}(z;Y)}{(60\sqrt2)^{3/2}}
  \le\frac{\sqrt{110\cdot4950}}{(60\sqrt2)^{3/2}}<0.945<2^{-1/13}.
\]

Convexity in $\Re z$ extends the endpoint estimates to the whole circle. This proves~\eqref{eq:rows} for the projection fixed before the choice of $A,W_+$, as required in \cref{lem:local}. The two estimates of \cref{th:renyi}, and hence the strong converse, now follow by the arguments in \cref{sec:direct,sec:mixed}.\hfill\qedsymbol

\section{Stability and the loss from one missing input}\label{sec:rigidity}

For one missing $T$ gate the strong converse leaves a large gap between the construction and the upper bound. For deterministic preparation from prescribed $T$ states we will obtain
\[
 \underbrace{\cos^2(\pi/8)}_{\text{construction}}
 \ \le\ P_k(4k-1,0)\ \le\
 \underbrace{1-3/800}_{\text{stability}}
 \ <\ \underbrace{\exp(-2^{-26})}_{\text{uniform term in \cref{th:main}}}.
\]
The construction prepares $k-1$ triples exactly and uses three $T$ states for the last (\cref{prop:oneT}). Its optimality for general $k$ is open. Both upper bounds hold for all $k$, even with arbitrary product inputs and postselection. The sharper bound gives the exact mean cost for $k\ge3\,000$ (\cref{cor:mean}). 

A state of high fidelity would place almost all the spectral mass in the allowed Schmidt rank. To rule this out we must bound the number of eigenvalues in the remaining tail. We do so by proving a stability theorem for the logical space $M$ on a single cut. The conclusion of \cref{th:rigidity} concerns distance in binary dimensions. It gives no approximation to the input states or to the decoder in the exact rigidity theorem (\cref{th:exactrig}).

\subsection{Distance to a product}
We work under the symmetric balance condition~\eqref{eq:balance}, which is invariant under $M\mapsto M^\perp$. It relaxes $\dim M[J]\le3|J|$ in~\eqref{eq:orbitconditions} to $\dim M[J]\le4|J|$ and keeps $\dim(M|_J)\ge2|J|$. Write $H$ for entropy in bits, $\Delta=\Delta_1$ as in~\eqref{dual}, and $\cE_k$ for products of $k$ members of \cref{tab:optimal}. We use the metric in~\eqref{eq:lipschitz}. Even for balanced $M$, some increments $\dim U_j$ may lie outside $[2,4]$. We first choose an order to limit their total deviation.

\Needspace{11\baselineskip}
\begin{lemma}[Ordering a balanced space]\label{lem:round}
Every balanced $M$ admits an order $\sigma$ with
\begin{equation}\label{eq:roundbetter}
 \mathcal L_\sigma(M)=\sum_j\eta(\dim U_j)\le\tfrac{13}{2}\Delta(M),\qquad
 \eta(n)=(2-n)_++(n-4)_+ .
\end{equation}
In particular $\Delta(M)\ge0$, or equivalently
\begin{equation}\label{eq:logicalentropy}
             g(M)+g(M^\perp)\le2k,\qquad \dim M/2-g(M)\ge k/2 .
\end{equation}
The first bound of \cref{th:renyi}, $H_{p(u)}(\tau_M)\ge(\dim M+k)/2-2uk$ for $0<u\le1/32$, holds for every balanced $M$.
\end{lemma}
\begin{proof}
Under~\eqref{eq:orbitconditions}, letting $u\downarrow0$ in~\eqref{first} gives $\Delta(M)\ge2\E \mathcal L_\sigma(M)/13$. Some order therefore satisfies~\eqref{eq:roundbetter}.

For a general balanced space, we separate the coordinates where the upper bound in~\eqref{eq:orbitconditions} fails. Choose $J$ maximizing $\dim M[J]-3|J|$ over all subsets. Put $I=[k]\setminus J$, $P=M[J]$ on $J$, $Q=M|_I$ on $I$. Deleting $L\subseteq J$ or adjoining $K\subseteq I$ gives
\[
 \dim(P|_L)=\dim M[J]-\dim M[J\setminus L]\ge3|L|,\quad
 \dim Q[K]=\dim M[J\cup K]-\dim M[J]\le3|K|.
\]
Thus $\dim P^\perp[L]\le3|L|$. Both $P^\perp$ and $Q$ satisfy~\eqref{eq:orbitconditions} since the projection lower bounds follow from balance. For any such split, even without maximality, and $p\ge1$,
\begin{equation}\label{eq:split}
 \Delta_p(M)\ge\Delta_p(Q)+\Delta_p(P)=\Delta_p(Q)+\Delta_p(P^\perp).
\end{equation}
Indeed, conditional on the uniform label $q\in Q$, the state on $J$ is a Pauli conjugate $D_q$ of $\tau_P$. Let $X$ have columns $|Q|^{-1/2}P_q C_{|I|}$. Then $\tau_Q=XX^\dagger$ and $\tau_M=(X\otimes I_J)D(X^\dagger\otimes I_J)$ with $D=\bigoplus_qD_q$. Put $W=X^\dagger X\otimes I_J$. For $p>1$ apply~\eqref{eq:strip} to $W^{pz/2}D^{pz/2}$ at $1/p$ with boundary norms $\infty,2$. Imaginary powers are isometries on the supports, giving
\[
 \tr\tau_M^p=\|W^{1/2}D^{1/2}\|_{2p}^{2p}
 \le\tr(W^pD^p)=\tr\tau_Q^p\,\tr\tau_P^p
\]
since all $\tr D_q^p$ agree. Now use $\dim M=\dim Q+\dim P$ and~\eqref{dual}. Continuity gives $p=1$, also by strong subadditivity~\cite{LiebRuskai} conditioning on $q$.

By~\eqref{eq:split} the losses $2u|I|,2u|J|$ from \cref{th:renyi} add. For~\eqref{eq:roundbetter} order $I$ as for $Q$, then $J$ in reverse order for $P^\perp$. After zeroing $I$ we are left with $P$. Differencing $\dim P[L]=6|L|-\dim(P^\perp|_L)$ shows that the new dimensions there are six minus the corresponding ones for $P^\perp$. Thus $\eta(6-n)=\eta(n)$ and~\eqref{eq:split} give the claim.
\end{proof}

\begin{theorem}[Stability of the orbit entropy on a balanced cut]\label{th:rigidity}
For every balanced $M$,
\begin{equation}\label{eq:stability}
          200^{-1}d(M,\cE_k)\le\Delta(M)\le d(M,\cE_k).
\end{equation}
Among balanced spaces, precisely the $147^k$ members of $\cE_k$ have $\Delta(M)=0$. Every other balanced space has $\Delta(M)\ge4/91$.
\end{theorem}
\begin{proof}[Proof assuming \cref{lem:trigap} below]
The upper bound follows from \eqref{eq:lipschitz} and additivity on products. Use the order in \cref{lem:round} and the shift map $\mathsf A$ in~\eqref{eq:tri}. By \cref{lem:trigap},
\[
 d(M,\cE_k)\le\tfrac{91}{2}\Delta(M)+\tfrac{95}{4}\mathcal L_\sigma(M)
              \le\tfrac{1599}{8}\Delta(M).
\]
If $\mathcal L_\sigma(M)>0$, integrality gives $\Delta(M)\ge2/13$. Otherwise a nonzero shift costs at least $4/91$ by the same lemma. With zero shift, any factor outside $\cE$ costs more than $1/12$ by \cref{lem:locgap}.
\end{proof}

This distance counts additions and deletions of binary dimensions. Even a single parity constraint can couple many triples (\cref{rem:rankone}). On a balanced physical cut with $c\le k$, equality $\Delta(M)=0$ permits only the $42$ nonisotropic flat three-spaces as factors. Indeed each radical has dimension at least one, and their sum is at most $c$ by~\eqref{eq:radcut}. Recovering the wire partition and decoder requires the separate argument in \cref{sec:quartets}.

\subsection{What one shift bit reveals}\label{sec:shiftbit}

The second inequality of \cref{lem:shiftgain} requires a larger constant than interpolation alone can supply. The loss in~\eqref{eq:ranktransfer} is already visible with one shift bit. Take $U_1=\langle X_1\rangle$, $U_2=U_1^\perp$ and send $X_1$ to $Z_1$ in block two. Here $r_{\mathsf A}=1$, $d_{\rm piv}=e_{\rm read}=0$. As $p\downarrow1$ at $\gamma=0$, both rows use $v=c_\rho(Z_1)=\sqrt3/2$ for $\rho=E_{U_1}(\omega)=\tau_{U_2}=(I+X_1/2)/8$. By parity the first row gives $X_1$ mass $(1-v)/2$ and the shifted second row has mass $v$. Thus even the exact sum~\eqref{sum} in~\eqref{eq:ranktransfer} gives at most $-\log(1-(1-v)^2/2)<2/91$ in the limit, using $v>6/7$ and $\ln2>2/3$.

We instead measure the information that $Q_j$ supplies about each shift bit beyond what is already known from the preceding blocks. Draw $u$ uniformly from $U_*$ in~\eqref{eq:tri} and prepare $Q_j$ in $P_{u_j+(\mathsf A u)_j}\psi$, independently across $j$ given $u$. Averaging over $u$ gives $\tau_M$.

For each retained bit $B_s$ in block $j=j(s)$ put $R_s=(B_{<s},Q_{<j})$. When its reading label is active, measure the Pauli on $Q_j$ signed to have expectation $1/2$ on $\psi$. It commutes with $P_{u_j}$, so given $u$ its expectation is $(-1)^{B_s}/2$. Coding a positive outcome as zero gives $Y_s=B_s\oplus N_s$ with error $1/4$ independent of $(B_s,R_s)$ by conditional product structure. See \cref{fig:bit}.

Write $H(B\mid R)=H(BR)-H(R)$ and $I(B:Y\mid R)=H(B\mid R)-H(B\mid YR)$. The following inequality applies to an independent classical noise bit. Hirche and Reeb~\cite[Conjecture~VII.1]{HR} consider quantum side information on both summands.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper diagram,
  bit/.style={draw=CutBlue,rounded corners=2pt,fill=CutBlue!7,
    minimum width=11mm,minimum height=7mm,inner sep=3pt},
  past/.style={bit,draw=Ink,fill=black!3}]
  \node[past] (u) at (0,0) {$u_{<j}$};
  \node[bit] (b) at (3.5,.78) {$B_s$};
  \node[past] (r) at (3.5,-.78) {$R_s=(B_{<s},Q_{<j})$};
  \draw[map] (u.east) -- (1.14,0) |- (b.west);
  \draw[map] (1.14,0) |- (r.west);
  \fill[CutBlue] (1.14,0) circle (1.2pt);
  \node[above=2pt] at (b.north) {Shift bit};
  \node[below=2pt] at (r.south) {Side information};
  \node[bit] (y) at (9.55,.78) {$Y_s$};
  \node[above=2pt] at (y.north) {Outcome on $Q_j$};
  \draw[map] (b.east) -- node[above=2pt] {Flip with probability $1/4$} (y.west);
  \draw[RuleGray,densely dashed] (r.east) -- (9.55,-.78) -- (y.south);
  \node[fill=white,text=CutBlue,inner sep=3pt] at (7.58,-.78)
       {$I(B_s:Y_s\mid R_s)$};
\end{tikzpicture}
\caption{An active Pauli reads $B_s$ with error probability $1/4$. The dashed line indicates the information supplied by this measurement beyond the earlier bits and registers in $R_s$.}
\label{fig:bit}
\end{figure}

\Needspace{6\baselineskip}
\begin{lemma}[Independent bit flips with quantum side information]\label{lem:noisy}
Let $B$ be a classical bit with finite-dimensional quantum side information $R$. Let $N$ be a bit independent of $BR$ with $\Pr(N=1)=\varepsilon\le1/2$. For $Y=B\oplus N$ we have
\[
 H(Y\mid R)\ge G_\varepsilon(H(B\mid R)),\qquad
 G_\varepsilon(s)=h_2\big(\varepsilon+(1-2\varepsilon)h_2^{-1}(s)\big),
\]
where $h_2^{-1}$ takes values in $[0,1/2]$.
\end{lemma}
\begin{proof}
We express both conditional entropies as averages over the same random bias. This will reduce the claim to convexity of the scalar function $G_\varepsilon$. Add an independent fair bit to $B,Y$ and record it in $R$. This preserves the conditional entropies and makes $B$ fair. Write $\rho\pm X$ for the states of $R$ given $B$. Given $Y$ they become $\rho\pm tX$, $t=1-2\varepsilon$. Thus $H(B\mid R)=1-\chi(1)$ and $H(Y\mid R)=1-\chi(t)$, where
\[
 \chi(t)=H(\rho)-\tfrac12 H(\rho+tX)-\tfrac12 H(\rho-tX).
\]
Put $\Phi(v)=\tr(X-v\rho)_++\tr(-X-v\rho)_+$ for $v\ge0$. By $\tr A_+=\max_{0\preceq P\preceq I}\tr(PA)$ this is convex and decreasing. Testing on the two sign spaces of $X$ gives $\Phi(v)\ge\Phi(0)-v$, while $\pm X\preceq\rho$ gives $\Phi(1)=0$. Hence $-\Phi'_+(v)$ is a right-continuous decreasing tail in $[0,1]$. Taking $\Pr(Z>v)=-\Phi'_+(v)$ and putting any remaining mass at zero gives $0\le Z\le1$ and $\Phi(v)=\E(Z-v)_+$ by integration.

For $E_s(A,B)=\tr(A-sB)_+$, Frenkel's formula~\cite{Frenkel} as in~\cite[Corollary~2.3]{HT} in natural units is
\[
 D(A\|B)=\int_1^\infty\left(\frac{E_s(A,B)}s+\frac{E_s(B,A)}{s^2}\right)ds .
\]
Average over $A=\rho\pm tX$, $B=\rho$. For $0<t<1$ substitute $v=(s-1)/t$ and $v=(s-1)/(st)$ respectively. Adding the two kernels $t^2/(2(1\pm tv))$ gives
\[
 (\ln2)\chi(t)=\int_0^1\frac{t^2\Phi(v)}{1-t^2v^2}\,dv
 =\E\int_0^Z\frac{t^2(Z-v)}{1-t^2v^2}\,dv
 =(\ln2)\E[1-h_2((1-tZ)/2)].
\]
Differentiate in $Z$ for the last identity and use continuity at the endpoints. Thus $H(B\mid R)=\E S$ and $H(Y\mid R)=\E G_\varepsilon(S)$ for $S=h_2((1-Z)/2)$.

For $s=h_2((1-x)/2)$, $0<x<1$, the power series for $G_\varepsilon'(s)=t\operatorname{arctanh}(tx)/\operatorname{arctanh}(x)$ expresses it as an average of $t^{2i+2}$ with weights proportional to $x^{2i}/(2i+1)$. Increasing $x$ favors larger $i$, so $G_\varepsilon'$ increases with $s$. Jensen's inequality now gives $\E G_{\varepsilon}(S)\ge G_{\varepsilon}(\E S)$, as claimed.
\end{proof}

To sum the bounds from \cref{lem:noisy} over bits, we use an affine lower bound. Each active pivot will leave $h_*=1-h_2(1/4)$ bits of uncertainty. For $\varepsilon=1/4$ take the tangent to $G_\varepsilon(s)-h_2(\varepsilon)$ at the nearby point $s=h_2(1/32)$. Since $H(Y\mid BR)=h_2(\varepsilon)$,
\begin{equation}\label{eq:bit}
 I(B:Y\mid R)\ge A_*+c_*(H(B\mid R)-h_*),
\end{equation}
where $c_*=\ln(47/17)/(2\ln31)$ and $A_*=h_2(17/64)-h_2(1/4)+c_*(h_*-h_2(1/32))$.
In particular
\begin{equation}\label{eq:ratios}
                    2/A_*<91,\qquad c_*(1+h_*)/A_*<8 .
\end{equation}
Indeed $0.18872<h_*<0.18873$, $0.14806<c_*<0.14808$ and $0.02207<A_*<0.02209$. Reduce logarithms to $1\le x\le2$ and truncate the series for $2\operatorname{arctanh}(u)=\ln x$, $u=(x-1)/(x+1)$, after ten terms. The error lies in $[0,2u^{21}/(21(1-u^2))]$.

\begin{proof}[Proof of the second inequality in \cref{lem:shiftgain}]
Given $u_{<j}$, the state of $Q_j$ is a translate of $\tau_{U_j}$ independent of $Q_{<j}$. The chain rule gives
\begin{equation}\label{eq:gapex}
 \Gamma_1=\sum_j I(u_{<j}:Q_j\mid Q_{<j}),\qquad
 \Delta(M)=\sum_j\delta(U_j)+2\Gamma_1 .
\end{equation}

All retained shift bits through block $j$ are functions of $u_{<j}$. Expand their mutual information with $Q_j$ in order and discard the nonnegative terms for earlier blocks. For the indices $I_j$ in block $j$, data processing gives
\[
 I(u_{<j}:Q_j\mid Q_{<j})\ge\sum_{s\in I_j} I(B_s:Q_j\mid R_s)
 \ge\sum_{\substack{s\in I_j\\\text{active}}} I(B_s:Y_s\mid R_s).
\]
The measurements in \cref{fig:bit} act on separate terms and need not be compatible. Write $H_s=H(B_s\mid R_s)$. Each omitted term of~\eqref{eq:bit} costs at most $c_*$ since $H_s\le1$ and a known bit gives $A_*\le c_*h_*$. Thus
\begin{equation}\label{eq:leak}
 \Gamma_1\ge A_*r_{\mathsf A}+c_*\Big(\sum_s H_s-h_*r_{\mathsf A}-e_{\rm read}\Big).
\end{equation}

\paragraph{Recovering the pivot bits.}
Let $\widetilde Q_j$ carry $P_{u_j}\psi$. The bits $B_{<s}$ determine all earlier shifts, so a controlled Pauli removes them in $R_s$. Conditioning further on all of $\widetilde Q$ gives
\[
 \sum_s H_s=\sum_s H(B_s\mid B_{<s},\widetilde Q_{<j(s)})
 \ge H(\mathsf A u\mid\widetilde Q).
\]
Condition further on the nonpivot inputs. Once these coordinates are known, the pivot columns form a basis of the shift image, so the shift and the pivot bits determine one another. Apply the chain rule to the pivot bits and condition each further on all other inputs. For an active pivot this leaves two equiprobable pure states of overlap $1/2$ in absolute value. Their mixture has eigenvalues $3/4,1/4$, leaving $h_*$ bits of uncertainty. Thus $\sum_s H_s\ge h_*(r_{\mathsf A}-d_{\rm piv})$ and~\eqref{eq:leak} gives $\Gamma_1\ge A_*r_{\mathsf A}-c_*(h_*d_{\rm piv}+e_{\rm read})$. Together with $\Gamma_1\ge0$ and~\eqref{eq:ratios} this proves the second line of~\eqref{rank}.
\end{proof}

\paragraph{From shift bits to distance.}
The local entropy surplus of a block must cover the cost of completing its active labels to bases, as well as its distance to $\cE$. We make this precise in~\eqref{eq:localchoices}.
\begin{lemma}[Distance to a product from the shift rank]\label{lem:trigap}
For any order $\sigma$ in~\eqref{eq:tri}, with $r_{\mathsf A}=\rk\mathsf A$,
\[
 d(M,\cE_k)\le2r_{\mathsf A}+\sum_j d(U_j,\cE)
 \le\tfrac{91}{2}\Delta(M)+\tfrac{95}{4}\mathcal L_\sigma(M).
\]
In particular, if $\mathcal L_\sigma(M)=0$ and $\mathsf A\ne0$ then $\Delta(M)\ge4/91$.
\end{lemma}
\begin{proof}
Use~\eqref{eq:graphdistance} and the triangle inequality. By~\eqref{rank},
$2r_{\mathsf A}\le91\Gamma_1+16\max(d_{\rm piv},e_{\rm read})\le91\Gamma_1+16\sum_j\max(d_j,e_j)$.
Thus by~\eqref{eq:gapex} it suffices to show for $U=U_j$ that
\begin{equation}\label{eq:localchoices}
 16\max(d_j,e_j)+d(U,\cE)\le\tfrac{91}{2}\delta(U)+\tfrac{95}{4}\eta(\dim U).
\end{equation}
Orthogonal complementation preserves both sides, so take $m=\dim U\le3$. We have $d(U,\cE)\le m+2$, improving to $m$ in the presence of an active label $(x,z)$ since it lies in the equality plane $\langle(x,z),(0,h)\rangle$ for any $h\ne0$ with $x\cdot h=0$.

For $m=0$ both bases are active and $\delta=-1$, giving equality. For $m=1$ the dual has at least twelve active labels, spanning it since a four-space has at most ten. An inactive line has $\delta=0$ and left side at most $19$. An active line has $\delta=-2h_*$ and left side one, so $h_*<1/5$ suffices.

For $m=2,3$ use \cref{lem:locgap} if both active sets span. Otherwise put $n=N(U)$. For $m=2$ we have $n\le1$, $N(U^\perp)=4+2n$ and $\max(d_j,e_j)\le2-n$, while $\delta=1-2nh_*\ge1-n/2$.

For $m=3$ both counts are $n\le3$. If $n\le1$ then $\delta\ge2-2h_*>3/2$, enough for three added directions. Otherwise each basis needs at most one. For $n=2$ we have $g(U)\le\log_2(3/2)<3/4$. For $n=3$ the deficient side has the same retained state as a full plane, so $g(U)=g(U^\perp)<1/2$. Hence $\delta>1/2$ in both cases. This proves~\eqref{eq:localchoices} and hence the second bound.
If $\mathcal L_\sigma(M)=0$ and the shift is nonzero, the left side is at least two.
\end{proof}

\begin{remark}\label{rem:rankone}
Small distance need not mean that deleting a few triples leaves a product. Take $k=2n$, $U\in\cE$, $0\ne\ell\in U^*$ and $w\notin U$. Couple the two halves by one parity bit,
\[
 M=\{(u_1,\ldots,u_n,u_{n+1}+pw,\ldots,u_{2n}+pw)
       \colon u_i\in U,\ p=\textstyle\sum_{i\le n}\ell(u_i)\}.
\]
Projection along a complement containing $w$ recovers $u_i$ in each block, so $\dim M[J]\le |J|\dim U\le\dim(M|_J)$. The resulting space $M$ is balanced and has shift rank one and distance two from $U^{\oplus k}$, giving $4/91\le\Delta(M)\le2$. After projecting away $o(k)$ blocks the surviving second half still shares a varying coset of $U$. Setting deleted blocks to zero instead either leaves this dependence or forces a parity constraint on the surviving first half.
\end{remark}

\subsection{The fidelity gap for a single missing input}

\begin{corollary}[Uniform fidelity gap]\label{cor:smallgap}
If $t<4k$, every protocol in \cref{th:main} satisfies $F\le1-3/800$.
\end{corollary}
For either circuit task, a global half diamond error strictly below $3/800$ therefore requires the full budget of $4k$ $T$ gates by \cref{th:channel}.
\begin{proof}
With too few crossing checks, the entropy exceeds the logarithm of the allowed Schmidt rank. High fidelity would force the excess into a small spectral tail. Stability bounds the number of eigenvalues available to carry that tail.

Suppose $F_K\ge1-\epsilon$ for $\epsilon=3/800$ on a pure product history. Even one output check gives $F_K\le3/4$, so $d=0$ and $r=t-3k<k$. On side $A$ of \cref{th:balancedcut} put $L=L_A$, $c=c_A$, $w=k-c\ge k-r\ge1$ and $\delta=\Delta(L)$. By~\eqref{eq:physicalentropy},
\[
 H(\rho_A)-c=(w+\delta)/2,\qquad
 \log_2\rk\rho_A-H(\rho_A)=E(L),\quad E(V)=\tfrac12(\Delta_0(V)-\Delta(V)).
\]
Choose $P\in\cE_k$ at distance $s\le200\delta$ from $L$ by \cref{th:rigidity}. Then $\dim\rad P\le c+s$ by~\eqref{eq:radcut} and~\eqref{eq:lipschitz}. Each factor $U$ satisfies $E(U)\le(\dim\rad U-1)/6$ by \cref{tab:optimal}. The flat case is immediate, the plane and its dual agree by~\eqref{dual}, and the two nonflat bounds use $6^3<2^8$ and $5^3<2^7$. Thus $E(P)\le s/6$, and~\eqref{eq:lipschitz} at order zero gives
\begin{equation}\label{eq:ranksurplus}
 \log_2\rk\rho_A-H(\rho_A)=E(L)\le E(P)+(s-\delta)/2\le797\delta/6.
\end{equation}
By~\eqref{eq:physicalmass} the tail after $2^c$ eigenvalues has mass at most $\epsilon$. The entropy of the first $2^c$ eigenvalues after renormalization is at most $c$. The normalized tail, if nonempty, has entropy at most $\log_2\rk\rho_A$. Since $\log_2\rk\rho_A\ge H(\rho_A)>c$, splitting the spectrum into these two parts and applying~\eqref{eq:ranksurplus} gives
\[
 \tfrac12(w+\delta)\le h_2(\epsilon)+\epsilon(\log_2\rk\rho_A-c)
 \le h_2(\epsilon)+\epsilon\left(\tfrac w2+\tfrac{400}3\delta\right).
\]
Hence
\begin{equation}\label{eq:tailsplit}
        (1-\epsilon)w+\big(1-\tfrac{800}{3}\epsilon\big)\delta\le2h_2(\epsilon).
\end{equation}
The choice $\epsilon=3/800$ cancels the $\delta$ term in~\eqref{eq:tailsplit}. But $2h_2(\epsilon)\le2\epsilon(\log_2(1/\epsilon)+2)<1-\epsilon$, contradicting $w\ge1$. Average over accepting histories and pure components with posterior weights.
\end{proof}

\subsection{The sharp bound for a single triple}
For $k=1$ and three prescribed inputs $h$, one can determine the loss exactly. The construction also supplies the lower bound at the start of this section for all $k$.

\begin{proposition}[Three prescribed $T$ states for one CCZ state]\label{prop:oneT}
With three copies of $h$ the maximum squared fidelity to $C_1$, with or without postselection, is
\[
               P_1(3,0)=\cos^2(\pi/8)=(2+\sqrt2)/4.
\]
\end{proposition}
\begin{proof}
Replace input four in \cref{sec:exact} by $\ket+$. Outcomes remain equiprobable and the same first-wire correction works. Half the even strings end in one, giving overlap $(1+e^{-i\pi/4})/2$ with the ideal state before and after decoding.

Conversely, pad to three inputs and fix a complete history. If $d>0$ then $F_K\le3/4$. Otherwise $r=0$ by~\eqref{eq:freedim}, so $K$ is Clifford. Absorb a local Clifford frame in $K$ so each input has expectations $1/\sqrt2$ on $X,Z$ and zero on $Y$. Each string in $\{I,X,Z\}^3$ with $j$ nonidentity positions has weight $2^{-j/2}$ in the input expansion. The $26$ nonidentity strings have total weight $(1+\sqrt2)^3-1=6+5\sqrt2$. We show that weight at least $\sqrt2$ vanishes against $K^\dagger C_1$.

Let $R$ be the symplectic map of $K$ and $Q(x,z)=x\cdot z$. By \cref{sec:transversal} a label $v$ vanishes if $Q(Rv)=1$ or $Rv$ is nonzero pure $Z$. If $Q(Re)=1$ for a single-wire $X$ or $Z$ label $e$, pair $I$ with that Pauli for each choice on the other wires. Exactly one per pair vanishes by the quadratic test since $R$ preserves the polar form of $Q$. These nine have weight at least $9\cdot2^{-3/2}>\sqrt2$.

Otherwise $Q\circ R-Q$ is linear and zero on a basis. The preimage $W$ of the pure $Z$ space has $W=W^\perp$ and $Q|_W=0$. Thus words with $Y$ have exactly two such positions. Each position has at most two $Y$'s since a surjective projection has fibers of size two and image $\langle Y\rangle$ would force the single-wire $Y$ into $W^\perp=W$. At least four nonzero words avoid $Y$, contributing $4\cdot2^{-3/2}=\sqrt2$ or more.

The surviving nonidentity expectations have modulus $1/2$. Pauli orthogonality gives $F_K\le(1+(6+5\sqrt2-\sqrt2)/2)/8=(2+\sqrt2)/4$, also after averaging on acceptance.
\end{proof}

\section{Resource budgets and extensions}\label{sec:gap}

\subsection{Local and global accuracy}

The strong converse bounds the probability of passing all $k$ tests for $C_1$. Suppose we allow a small fraction of failures. With a linear deficit of inputs, even the probability of passing all but this fraction is exponentially small (\cref{cor:localtests}). Here the joint distribution matters, as the two strategies in \cref{fig:budgets} illustrate.

\Needspace{5\baselineskip}
\begin{corollary}[Passing most individual tests]\label{cor:localtests}
For each $0<\delta\le4$ there are $\eta,\beta>0$ such that every protocol in \cref{th:main} with $t\le(4-\delta)k$ passes at least $(1-\eta)k$ individual tests onto $C_1$ with probability at most $e^{-\beta k}$ conditional on acceptance.
\end{corollary}
\begin{proof}
Discard any $u=\lfloor\eta k\rfloor$ triples with $0<\eta<\min(1/2,\delta/8)$. Then $t\le(4-\delta/2)(k-u)$, so the remaining tests all pass with probability at most $e^{-a(k-u)}$, $a=(\delta/2)^2/180$, by \cref{th:main}. Since the tests commute, at most $u$ failures means some discarded set covers them all. A union bound over $\binom{k}{u}\le 2^{kh_2(\eta)}$ choices suffices with $\beta=(1-\eta)a-h_2(\eta)\ln2>0$ for small $\eta$.
\end{proof}

\subsection{Mixed resource budgets}

By~\eqref{eq:channel} we can work with $P_k(t,q)$, charging one unit for $T$ and four for CCZ.

\Needspace{5\baselineskip}
\begin{corollary}[A mixed budget]\label{cor:mixedbudget}
For $D=4k-t-4q>0$,
\[
 (9/16)^{\lceil D/4\rceil}\le P_k(t,q)
 \le\min\left\{\sec^{2t}(\pi/8)(9/16)^{k-q},
               e^{-\max\{2^{-26}D,D^2/(180k)\}}\right\}.
\]
For $D\le0$ exact implementation is possible. Every exact implementation costs at least $4k$ almost surely on every input, hence on every record of positive probability.
\end{corollary}
The two upper bounds have different meanings under postselection. The exponential term bounds $F$ itself, whereas the first term bounds $p_{\rm acc}F$.
\begin{proof}
Prepare up to $q+\lfloor t/4\rfloor$ triples exactly and fill any shortfall with $\ket{+++}$. Conversely, replacing each CCZ state by four copies of $h$ gives the exponential bound by \cref{th:main}, even with postselection.

For the other bound follow~\cite[Theorem~13]{Seddon}. Expand $h^{\otimes t}=\sum_i c_i\phi_i$ into stabilizer states using
\[
 h=\frac{e^{i\pi/8}\ket{+}+e^{-i\pi/8}S\ket{+}}{2\cos(\pi/8)},
 \qquad \sum_i|c_i|=\sec^t(\pi/8).
\]
For accepting Kraus operators $K_j$ let $v_i=(\langle C_k|K_j(\phi_i\otimes C_q)\rangle)_j$. With $\phi_i$ free, \cref{cor:register} gives $\|v_i\|_2^2\le(9/16)^{k-q}$ since acceptance has probability at most one. Thus $p_{\rm acc}F=\|\sum_i c_iv_i\|_2^2\le\sec^{2t}(\pi/8)(9/16)^{k-q}$. Set $p_{\rm acc}=1$ for deterministic preparation.

For the last assertion let $E$ be the event that the cost of the exact circuit is less than $4k$. Run the circuit on halves of Bell pairs. If $E$ had positive probability, conditioning on it would leave the pure Choi state unchanged. Supply $4k-1$ copies of $h$, replacing each CCZ request by four copies, and reject before any request that exceeds the budget. Extracting $C_k$ on acceptance by \cref{th:channel} would contradict \cref{th:main}. Hence $E$ has probability zero on the maximally mixed input. The positive operator representing $E$ has trace zero and therefore vanishes, so $E$ has probability zero on every input.
\end{proof}

\subsection{Mean consumption}

Drop the per-run cap in \cref{th:main} and let $N$ count the single-qubit product inputs requested in a run. With no catalyst, write $\overline N_k(f)$ for the infimum of $\E[N\mid{\rm acc}]$ over protocols with $p_{\rm acc}>0$ and $F\ge f$. We condition the cost and the fidelity on the same event. Otherwise one could run the exact protocol with probability $\varepsilon$ and reject on all other runs, attaining conditional fidelity one at unconditional mean cost $4k\varepsilon$.

\Needspace{5\baselineskip}
\begin{corollary}[Mean cost]\label{cor:mean}
For $k\ge1$, $0<f\le1$ and $f_0=(9/16)^k$,
\[
 4kf-\tfrac{45}{2}\le \overline N_k(f)\le4kf,\qquad
 \overline N_k(f)=4k\,\frac{(f-f_0)_+}{1-f_0}\quad(k\ge3\,000).
\]
Both conclusions also hold with certain acceptance and unconditional mean cost. In either model the limiting cost per triple is $4f$.
\end{corollary}
\begin{proof}
Write $F_n$ for fidelity given acceptance and $N=n$ on events of positive probability. Reject before request $n+1$ and accept only on this event. The output conditioned on it is unchanged, so all postselected bounds with cap $n$ apply.

For $n\le2k$, \eqref{eq:freedim} gives $d\ge k$ and~\eqref{eq:outputtest} yields $4kF_n\le4ke^{-k/6}\le24/\mathrm e$. For $2k<n<4k$ put $D=4k-n$. By \cref{th:main} and $e^{-x}\le1/(1+x)$,
\[
 4kF_n-n\le\frac{4k}{1+D^2/(180k)}-n
 =\frac{D(45-D(1-D/(4k)))}{45+D^2/(4k)}.
\]
Since $D<2k$, this is at most $(D-D^2/90)_+\le45/2$. For $x=D^2/(180k)<1$, $1/(1+x)\le1-x/2$ even gives $D-D^2/90$ without the positive part. Thus $4kF_n-n\le45/2$ for all $n$, trivially for $n\ge4k$. Averaging over accepted runs proves the lower bound. For the upper bound prepare exactly with probability $f$ and return a free state otherwise, always accepting.

For $k\ge3\,000$ we have $4kF_n\le n$ for every $n>0$. Indeed $4ke^{-k/6}<1$. For $2k<n<4k$, $D(1-D/(4k))$ increases and exceeds $45$ for $D\ge46$. For $D\le45$ use $D/(4k)\le3/800$ and \cref{cor:smallgap}. The optimum at zero inputs is $f_0$ by \cref{cor:register}. Thus for every $n$, including zero,
\[
 F_n\le f_0+(1-f_0)\frac{n}{4k}.
\]
The right side is affine in $n$, so the same bound holds for $F$ with $n$ replaced by the conditional mean. For $f\le f_0$ the free state $\ket{+++}^{\otimes k}$ suffices. For $f>f_0$, mix this state with exact preparation, choosing the latter with probability $\lambda=(f-f_0)/(1-f_0)$. This attains the bound at every mean in $[0,4k]$ (\cref{fig:mean}).
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[paper diagram]
 \begin{scope}[x=3.6cm,y=2.45cm]
  \fill[CutBlue!6] (0,0) -- (1,0) -- (1,1) -- cycle;
  \draw[->] (0,0) -- (1.13,0);
  \draw[->] (0,0) -- (0,1.22);
  \node[left] at (-.145,.56) {$\dfrac{F-f_0}{1-f_0}$};
  \node[below] at (.54,-.22) {$\E[N\mid{\rm acc}]/(4k)$};
  \draw[densely dashed,draw=RuleGray] (0,.55) -- (.55,.55) -- (.55,0);
  \draw[densely dotted,draw=RuleGray] (0,1) -- (1,1) -- (1,0);
  \draw[draw=CutBlue,line width=1.15pt] (0,0) -- (1,1);
  \foreach \x in {0,.55,1}{\fill[CutBlue] (\x,\x) circle (2.2pt);}
  \node[below left] at (0,0) {$0$};
  \foreach \x/\tagval in {.55/\lambda,1/1}{
    \node[below] at (\x,0) {$\tagval$};
    \node[left] at (0,\x) {$\tagval$};
  }
 \end{scope}
 \node (coin) at (5.35,1.25) {Choose};
 \node[anchor=west] (full) at (7.65,2.13) {Prepare $C_k$};
 \node[anchor=west] (free) at (7.65,.37) {Return $\ket{+++}^{\otimes k}$};
 \draw[map] (coin.east) -- node[above] {$\lambda$} (full.west);
 \draw[map] (coin.east) -- node[below] {$1-\lambda$} (free.west);
 \node[anchor=west] at (10.65,2.13) {$N=4k,\ F=1$};
 \node[anchor=west] at (10.65,.37) {$N=0,\ F=f_0$};
\end{tikzpicture}
\caption{Optimal fidelity at a mean budget for $k\ge3\,000$. The straight line is attained by randomizing between the two endpoint protocols. An intermediate point need not be attainable with a cap equal to the mean.}
\label{fig:mean}
\end{figure}

\Needspace{5\baselineskip}
\begin{corollary}[Optimal circuit error at a mean budget]\label{cor:meanchannel}
Let $U$ be as in \cref{th:channel} with $k>0$. For CCZ gates alone put $B=k$. For $T$ gates alone assume $k\ge3\,000$ and put $B=4k$. At mean budget $0\le b\le B$ the least half diamond error is
\[
                    (1-b/B)\big(1-(9/16)^k\big)
\]
whether the budget holds on the maximally mixed input or uniformly over inputs.
\end{corollary}
\begin{proof}
Test on Bell pairs and extract by \cref{th:channel}. With $\alpha=9/16$, the overlap is at most $\alpha^k+(1-\alpha^k)b/B$. For $T$ gates this is \cref{cor:mean}. For CCZ gates condition on using $q$ as above and average the bound $\alpha^{(k-q)_+}\le\alpha^k+(1-\alpha^k)q/k$ from \cref{cor:register} and convexity on $[0,k]$. This gives the error lower bound. For equality prepare exactly with probability $b/B$ and use the optimal free state otherwise, then dephase and inject by \cref{th:channel}. This costs $b$ on average on every input.
\end{proof}
The threshold $k\ge3\,000$ for $T$ gates may not be sharp. The optimal mixture uses the same random choice as the first strategy in \cref{fig:budgets}, with one improvement. On the free runs we dephase and inject the free state, retaining fidelity $(9/16)^k$ with the target instead of simply omitting the layer.

\Needspace{11\baselineskip}
\subsection{Extra inputs and exact catalysts}

\begin{corollary}[An extra register and its exact return]\label{cor:extra}
Let $0<\delta\le4$ and $\gamma_\delta=\max\{2^{-26}\delta,\delta^2/180\}$. Suppose a protocol uses at most $t$ single-qubit product inputs per run in addition to an arbitrary independent $m$-qubit state. Then $F\le e^{-\gamma_\delta k}$ if
$t+m+2\lfloor m/2\rfloor\le(4-\delta)k$. If the extra state is returned exactly in product with the output on acceptance, $t\le(4-\delta)k$ suffices for every finite $m$.
\end{corollary}
\begin{proof}
Discard the extra output. Each pure component of the extra input has Schmidt rank at most $2^j$ on every cut, $j=\lfloor m/2\rfloor$. Use the proof of \cref{th:main} on $t+m$ wires with $\widehat D=4k-t-m-2j\ge\delta k$ and average on acceptance.

If the extra state $\tau$ is returned, reuse it $N$ times with fresh randomness, discarding the records and requiring every run to accept. The product hypothesis (automatic for pure $\tau$) gives success probability $p_{\rm acc}^N>0$ and accepted state $\rho_{\rm acc}^{\otimes N}\otimes\tau$ by induction. Apply the first bound to $F^N$ on $Nk$ triples with $\delta_N=\delta-(m+2j)/(Nk)>0$ for large $N$. Take $N$th roots and let $N\to\infty$.
\end{proof}

Taking $\delta=(4k-t)/k$ for any $t<4k$ recovers both exponents in \cref{th:main}, even when the deficit is fixed. Thus an independent finite catalyst returned exactly in product on acceptance leaves the $4k$ threshold and the strong converse unchanged. The classification of histories in \cref{th:exactrig} assumes no catalyst.

\Needspace{6\baselineskip}
\medskip
\textbf{Data availability.} All proofs appear in this article. No external data set is required.

\textbf{Use of AI tools.} The author used OpenAI's ChatGPT and Codex to help develop and revise mathematical arguments, check examples, identify references, prepare the figures in TikZ and edit the manuscript.

\clearpage
\appendix
\setlength{\parskip}{3.0pt plus .7pt minus .5pt}

\section{Spectra and the entropy gap on one triple}\label{sec:localforms}
The signs and spectra below determine the projection in \cref{sec:localprojection} and give the sign rule for \cref{lem:groupmom}. Appendix~\ref{sec:localrigidity} uses these spectra to prove \cref{lem:locgap}. Appendix~\ref{sec:readprojection} supplies the two moment bounds used in \cref{sec:smallcircle}.

\subsection{Signs, counts and spectra}\label{sec:localspectra}

Write $\tr_{\rm n}(B)=\tr(B)/8$, $L_R=8E_R(\omega)$ and $Q(x,z)=x\cdot z$, so $g(R)=\tr_{\rm n}(L_R\log_2 L_R)$. Translate the unique negative amplitude of $C_1$ to zero. This Pauli conjugation preserves spectra and coset power sums. Taking $v=0$ in the calculation of \cref{sec:transversal} before squaring, with $P_{x,z}=X^x Z^z$, gives
\begin{equation}\label{eq:localactive}
 2L_R=2I+T_R,\qquad
 T_R=\sum_{(x,z)\in R\cap\mathcal A}\epsilon(z)P_{x,z},
 \qquad
 \mathcal A=\{(x,z)\colon x\ne0,\ x\cdot z=0\},
\end{equation}
where $\epsilon(0)=1$ and $\epsilon(z)=-1$ otherwise. The $28$ active terms are Hermitian. Write $N=N(U)=|U\cap\mathcal A|$.

\paragraph{Signs and counts.}
With the signs in~\eqref{eq:localactive} each active term has expectation $1/2$. If $A,B$ and their label sum are active, $A,B$ commute by polarization of $Q$. The signed term at the sum is $AB$, since $\langle AB\rangle=\langle(I-A)(I-B)\rangle\ge0$ in $\psi$ and $|\langle AB\rangle|=1/2$.

Write $f(v)=|\langle\psi|P_v|\psi\rangle|^2 =\mathbf1_{\{0\}}(v)+\mathbf1_{\mathcal A}(v)/4$. Expanding $\tr(\omega P_v\omega P_v^\dagger)$ in the Pauli basis gives $\widehat f=8f$. Summing over a coset gives
\begin{equation}\label{eq:walshtranslate}
 \sum_{v\in y+R}f(v)=2^{\dim R-3}\sum_{u\in R^\perp}(-1)^{[y,u]}f(u)
 \le 1+N(R)/4.
\end{equation}
Equality holds at $y=0$, where the middle term is $2^{\dim R-3}(1+N(R^\perp)/4)$. In dimensions four, five and six the maxima of $N$ are therefore $10,16,28$.

\paragraph{No full plane.}
Suppose $\dim U\le3$ and $U$ contains no full plane. Every minimal dependence of active labels then has size four. Thus assigning one to every active label extends linearly. Representing this functional by a symplectic pairing gives a Pauli conjugating $T_U$ to $-T_U$. Since $2I+T_U\succeq0$,
\[
                -2I\preceq T_U\preceq2I,\qquad N=\tr_{\rm n}(T_U^2)\le4 .
\]
At $N=4$ the labels fill the affine plane where the functional is one and $T_U^2=4I$, giving a flat spectrum of rank four. In dimension three with $N=3$, the translation kernel is trivial. Indeed each monomial of $Q$ has even weight on three bits, so the kernel size and $N$ have the same parity. A commuting pair would complete a full plane, so $T_U^2=3I$ by pairwise anticommutation.

\paragraph{Commuting terms.}
Consider a plane with commuting active terms, or an isotropic three-space containing a full plane. Let $F$ be the span of the active labels, $d=|F|$. At most one nonzero label of $F$ is missing. Indeed on the three-space $Q$ is linear, so its zeros form either the full plane or all of $U$, and the translation kernel meets that plane trivially. Thus $N=3,6,7$ in dimension three.

For $N>0$ choose an active basis of $F$ whose sum is the missing label if present. By the sign rule the signed terms are products. Writing $J$ for the missing product or zero if none, we get $2L_U=I-J+dH_F$, $\rk H_F=8/d$. For $J=0$ the levels are $(1+d)/2,1/2$. Otherwise $J=-1$ on four dimensions. On $J=+1$ the only positive level is $d/2$ on $\operatorname{ran} H_F$, so $2H_F\psi=(I+J)\psi$ since $\psi\perp\ker L_U$.

\paragraph{Anticommuting terms.}
For a plane with two anticommuting active terms $T_U^2=2I$, giving $1\pm1/\sqrt2$ with equal multiplicities. Now let a nonisotropic three-space contain a full plane. On the other coset $Q$ is nonconstant affine with two zeros, at most one a pure phase. Take an active term $B$ there. Exactly one plane term $R$ commutes with $B$, so it spans the radical and belongs to every full plane. The second zero has the label of $RB$. For another plane term $A$ and $\epsilon=N-4\in\{0,1\}$, $T_U=R+(I+R)A+(I+\epsilon R)B$ with $AB=-BA$. On $R=+1,-1$ respectively the levels of $L_U$ are
\[
 \tfrac32\pm\tfrac12\sqrt{4+(1+\epsilon)^2},\qquad
 \tfrac12\pm\tfrac12(1-\epsilon).
\]
Each sign has multiplicity two, counting repetitions, by Pauli orthogonality. The second sector contributes just the middle positive level. Thus $2\Pi_{\rm sp}\psi=(I+R)\psi$. This is why a single active line suffices for both spectra in \cref{sec:localprojection}.

\subsection{The single-triple entropy gap}\label{sec:localrigidity}
\begin{proof}[Proof of \cref{lem:locgap}]
For $L=L_U$, Jensen with the trace masses gives $g(U)\le\log_2\tr_{\rm n}(L^2)=\log_2(1+N/4)$, with equality only for a flat spectrum.

For a plane this gives $g<3/8$ if $N\le1$. Two commuting active terms give levels $2,1,1,0$ with equal multiplicities, so $g=1/2$. For an anticommuting pair and a full plane, respectively, we have
\[
 g=\tfrac1{\sqrt2}\log_2(1+\sqrt2)-\tfrac12<9/20,\qquad
 g=\tfrac58\log_2 5-1\in(9/20,11/24)
\]
by $(1+\sqrt2)^3<16$, $5^{25}>2^{58}$ and $5^3<2^7$. A commuting active pair with inactive sum has the same translation by polarization. Its plane is generated by $(x,z),(0,h)$ with $x\ne0$, $0\ne h\in x^\circ$ and $z\in x^\circ$ modulo $\langle h\rangle$, where $x^\circ$ is the annihilator of $x$. This gives $7\cdot3\cdot2=42$ planes. Use duality in dimension four. If $N\ge2$ the dual has at least eight active labels by~\eqref{eq:walshtranslate}, so both active sets span.

In dimension three both active counts agree, giving $g\le\log_2(7/4)<7/8$ for $N\le3$ and spanning on both sides otherwise. If $U$ contains a full plane and $N=4,5$, we have the two sectors above with masses $3/4,1/4$. Jensen within each gives
\[
 g\le\tfrac34\log_2\frac{13+(1+\epsilon)^2}{6}
       +\tfrac14\log_2\frac{1+(1-\epsilon)^2}{2}
 \le\tfrac34\log_2(7/3)<15/16 .
\]
For $N=7$ we get $g=\tfrac9{16}\log_2(9/2)-\tfrac7{16}<19/20$. Thus $g=1$ precisely for $N=6$ (spectrum $4,1,1,1,1,0,0,0$) and for the flat case $N=4$.

\emph{Counting the three-dimensional equality spaces.}
In both equality cases the translation kernel is nontrivial by parity. It lies in the radical for the following reason. For $N=6$ the only nonzero inactive label is the nonzero kernel element, so addition of a kernel element preserves the active set. In the flat case the four active labels form an affine plane disjoint from the kernel. The other coset of its direction contains zero and hence is the direction itself. The kernel lies in it, so again translation by a kernel element preserves the active set. For any such element $w$ and active $v$ we have
\[
 [v,w]=Q(v+w)+Q(v)+Q(w)=0 .
\]
The active labels span $U$, proving the claim. Thus for translation image $P$ the kernel is $0\oplus P^\circ$ by dimension. The lifts $(x,z_x)$ modulo this kernel specify a bilinear form $B(x,y)=z_x(y)$ on $P$, and conversely. A nonzero $x$ has all lifts active precisely when $B(x,x)=0$.

If $\dim P=1$ only the zero form works, giving seven isotropic spaces. For $\dim P=2$ the three diagonal values at nonzero points are arbitrary with two forms per prescription. All zero gives $7\cdot2=14$ spaces with $N=6$. One nonzero value gives $7\cdot3\cdot2=42$ flat spaces. Here $B+B^{\mathsf T}$ is nonsingular, so the radical is the inactive kernel line. The two pairs of lifts commute within pairs and anticommute across pairs, so the two products have opposite signs by $T_U^2=4I$.
\end{proof}

\subsection{The two moments at radius \texorpdfstring{$3/5$}{3/5}}\label{sec:readprojection}
We use $\rho=3/5$ throughout. For each two-point law at this radius, $\ell=1$ and $W_+$ consists of two $U$-cosets. We first list the weights in convenient units and then convert to $y_v=60\rho^{-2q_U}w_\rho(v)$ for~\eqref{eq:twomoment}. In the commuting case use signed representatives on $F$ as in \cref{sec:rowproof}. On $y+F$ write $f_j=2\langle P_jP_y\psi,\psi\rangle$, $j\in F$. Since $P_jH_F=H_F$,
\begin{equation}\label{eq:meanrow}
 4w_z(y+j)=|f_j-(1-z)\bar f|^2,\qquad \bar f=|F|^{-1}\sum_{j\in F}f_j .
\end{equation}
At the center $f=(2,[1]_{N(F)},[0]_{|F|-1-N(F)})$, where $[a]_r$ denotes a list of $r$ copies of $a$. Elsewhere the nonzero entries are $\pm1$. Two agree if their labels differ by an active label, by the sign rule in Appendix~\ref{sec:localspectra}. Thus three force agreement, and opposite signs in a pair cancel. With a missing term $J$, the identity $2H_F\psi=(I+J)\psi$ gives pair sums $2\bar f$.

\paragraph{Planes.}
We need the first row of bounds in \cref{sec:smallcircle} and the second moment at $-\rho$ for $G=1$. Here $N(W_+)\ge5$. For one active label the second row is full. For two commuting labels the second row has at least three occupied sites, hence four by the pair sums. For a full plane the second row has $s=2,3$ or $4$ occupied sites. In units of $4w_z$, its two levels are $|1-(1-z)s/4|^2$ and $|(1-z)s/4|^2$, with multiplicities $s$ and $4-s$.

\Needspace{9\baselineskip}
For an anticommuting pair there are exactly three occupied sites in the second row. Four would force the polar form of $Q$ to vanish on $U$. They form a path under the two active directions. Put $q_U=(2+\sqrt2)/4$. In units of $w_z$, the central row and the other row, up to permutations, are
\[
 L(z)=\big(|1-(1-z)q_U|^2,\ [|1-(1-z)(1+\sqrt2)/2|^2/4]_2,\ 0\big),
 \qquad L(-z)/2 .
\]
Indeed the projection adds the two signed neighbors with coefficient $1/(2\sqrt2)$ to half the original amplitude. Occupied neighbors add with the same sign. At the vacancy they cancel since $(R+S)^2=2I$ and the three occupied sites already account for the squared norm.

To make the moment bounds explicit, in units of $100w_\rho$ the one-label and commuting-pair lists are $(49,4,[9]_4,0,0)$ and $(64,[9]_6,4)$. For a full plane in units of $400w_\rho$ the central row is $(225,[25]_3)$ and the other row is
\[
 ([64]_2,[4]_2),\qquad ([49]_3,9),\qquad [36]_4
\]
in order of $s$. To pass from units $cw_\rho$ to $y_v$ multiply by $60\rho^{-2q_U}/c$. Keeping the group $A$ within the central row gives $y_0\le257/4$ and $X_A\le73$ for $G=2$. The latter bound is attained for a commuting pair. Here $q_U=1/2$, so $y_v=100w_\rho(v)$, and grouping zero with either active label gives $64+9=73$. Summing the entries and their squares gives $\widetilde S_1\le130$, $M_2\le820$ and $12M_1+M_2\le1550$.

At $-\rho$ only the anticommuting pair and the full plane require a bound. For the full plane replace the central row by $(0,[100]_3)$ and, for $s=3$, the other row by $(144,[4]_3)$. This last case gives
\[
 \widetilde S_2(-\rho;W_+)
 =\bigl(3\cdot100^2+144^2+3\cdot4^2\bigr)
    (60/400)^2(5/3)^{5/2}<4098
 \qquad(G=1).
\]
The other two values of $s$ give smaller sums. For the anticommuting pair we use the rows $L(-\rho)$ and $L(\rho)/2$. In all cases we obtain $\widetilde S_2(-\rho;W_+)\le4100$ for $G=1$.

\paragraph{Three-spaces, point mass.}
For a line projection take its active generator $R$. A central pair, singleton and double give $(49,4),(16,1),(9,9)$ in units of $100w_\rho$ by~\eqref{eq:meanrow}. In $U$ the form $Q$ is constant on pairs, and there is at most one nonzero pure phase since a full plane has independent translations. Thus $N(U)\le5$ leaves an empty pair. This bounds the mass of $U$ by $89$ and that of every other row by $72$, below $200\rho^{3/2}$. The same bounds hold at $-\rho$ by translation. This settles the remaining point mass in \cref{sec:localprojection}.

\paragraph{Three-spaces, two-point laws.}
Here $H=W_+^\perp$ is a full plane. We saw in \cref{sec:localprojection} that $U$ also contains a full plane. Consider first the line projection and let $R$ be the generator fixed there. If $U$ is nonisotropic, every full plane in $U^\perp$ contains its radical line, since the quotient by that line is a symplectic plane. This line is also the radical of $U$, so $R\in H$. In the isotropic line case $N(U)=3$ and $U=U^\perp$ has just one full plane, again giving $R\in H$.

By~\eqref{eq:walshtranslate}, $W_+$ has ten active labels. The two independent translations in $H$ leave a one-dimensional space of pure phases in $H^\perp=W_+$. Since $R\in H$, $Q$ is constant on the $R$-pairs in $W_+$. Outside the central pair exactly one pair contains the nonzero pure phase, so it is a singleton. The eight remaining active labels form four doubles. A group of four inside $U$ takes two whole pairs or meets the empty pair, giving mass at most $74$.

For $F=U$ the other row has $10-N(U)$ occupied sites. Thus for $N=6,7$ the two rows in units of $100w_\rho$ are given directly by~\eqref{eq:meanrow} as
\[
 \begin{aligned}
 &(64,[9]_6,4),&&([16]_4,[1]_4),\\
 &(961,[121]_7)/16,&&([289]_3,[9]_5)/16 .
 \end{aligned}
\]
To pass from $100w_\rho(v)$ to $y_v=60\rho^{-2q_U}w_\rho(v)$, multiply by $\rho^{1-2q_U}$. Here $q_U=3/4$ for the line projection, $1/2$ for $N=6$ and $9/16$ for $N=7$. Summing as for planes gives $\widetilde S_1\le190$, $M_1\le126$, $M_2\le1580$, $y_0\le257/4$ and $X_A\le84,96$ for $G=2,4$. The only remaining negative sign is $N=7$, with rows $(1,[16]_7)$ and $([4]_3,[9]_5)$ in units of $100w_{-\rho}$. Cauchy--Schwarz within groups gives $\widetilde S_2(-\rho;W_+)\le2600G$. For the numerical bounds here one may use $1.41421<\sqrt2<1.41422$, $\rho^{-2q_U}<2.392$ for the anticommuting pair and $(5/3)^{1/8}<1.0660$.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}